\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{68fc04ba5f9e5ca4ace379be3ce851cea835825cc4b7f74399b73e7df6a21dc5}
\newcommand{\crossbatch}{B0036}
\newcommand{\crossrev}{4ef6da62dfd23a91b10998ee870c416ea6708bb89400b4028181686654d23ac1}

\newcommand{\flowbatch}{B0042}
\newcommand{\flowrev}{e94eebe0db591f806e605c908a802806d6cc821d20c23ef7fad0e3563507a199}
\newcommand{\condbatch}{B0048}
\newcommand{\condrev}{1f34b691ad7cf1afc075d33b06b2c07dbc3be4b6693fa8f716aa5bb8aad46c26}
\newcommand{\chainbatch}{B0085}
\newcommand{\chainrev}{02101c934f5ae31dda2da37369f3e91c2347c8d4e3e3a7a3380a2d46cb3f887d}
\newcommand{\lambatch}{B0098}
\newcommand{\lamrev}{47d3b06eb48b78e7cf1e2f9b975f53708363a0212a0458ce6c6a32b9489dd608}

\title{Simultaneous min-entropy smoothing of families of quantum marginals}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Simultaneous min-entropy smoothing}

\hypersetup{
  pdftitle={Simultaneous min-entropy smoothing of families of quantum marginals},
  pdfauthor={Yifeng Li},
  pdfsubject={Simultaneous min-entropy smoothing asks whether one perturbation of a multipartite quantum state can attain the individual smooth min-entropies of several marginals, with an error independent of the local dimensions. We characterise the families of subsystems for which this is possible. For subnormalised inputs and outputs, the necessary and sufficient condition is that every two sets be nested or disjoint. For pure inputs, the condition is that no two sets divide the parties into four nonempty regions. In the positive cases the targets of the trace-distance balls of radius eps are met at purified distance at most |F| sqrt(2 eps) from the input, for a family F, by one contraction applied to the input, or for pure inputs by a vector of no larger norm. The necessity follows from an exponential overlap bound for tensor powers of the Higuchi-Sudbery state under constraints on just two marginals. The same example yields an obstruction for two senders sharing quantum side information. With a common quantum conditioning system and a finite dimension-independent entropy loss, simultaneous smoothing holds exactly for chains of subsystems. We also give sufficient conditions, in terms of the entropy change along the modular flow of one marginal and the modular commutator of two marginals, under which every subnormalised state passing purity or eigenvalue tests on two marginals has exponentially small overlap with the tensor powers of a given pure state. Families of pairwise nested or disjoint sets satisfy simultaneous marginal typicality. The results are formally verified in Lean 4.},
  pdfkeywords={simultaneous smoothing, smooth min-entropy, multiparty typicality, Higuchi-Sudbery state, modular flow, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Simultaneous min-entropy smoothing asks whether one perturbation of a multipartite quantum state can
attain the individual smooth min-entropies of several marginals, with an error independent of the
local dimensions. We characterise the families of subsystems for which this is possible. For
subnormalised inputs and outputs, the necessary and sufficient condition is that every two sets be
nested or disjoint. For pure inputs, the condition is that no two sets divide the parties into four
nonempty regions. In the positive cases the targets of the trace-distance balls of radius
$\varepsilon$ are met at purified distance at most $|\mathcal F|\sqrt{2\varepsilon}$ from the input,
for a family $\mathcal F$, by one contraction applied to the input, or for pure inputs by a vector of
no larger norm. The necessity follows from an exponential overlap bound for tensor powers of the
Higuchi--Sudbery state under constraints on just two marginals. The same example yields an
obstruction for two senders sharing quantum side information. With a common quantum conditioning
system and a finite dimension-independent entropy loss, simultaneous smoothing holds exactly for
chains of subsystems. We also give sufficient conditions, in terms of the entropy change along the modular flow of one marginal and the
modular commutator of two marginals, under which every subnormalised state passing purity or
eigenvalue tests on two marginals has exponentially small overlap with the tensor powers of a given
pure state. Families of pairwise nested or disjoint sets satisfy simultaneous marginal
typicality. The results are formally verified in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $\rho$ be a subnormalised state of a system of $m$ parties, and for a set $S$ of parties let
$H^\varepsilon_{\min}(S)_\rho$ be the smooth min-entropy of the marginal $\rho_S$, the largest
min-entropy of a subnormalised state within purified distance $\varepsilon$ of $\rho_S$. Simultaneous
smoothing asks for a single state $\sigma$ close to $\rho$ whose marginals satisfy
$H_{\min}(S)_\sigma\ge H^\varepsilon_{\min}(S)_\rho$ for all sets $S$ of a given family at once, at a
distance from $\rho$ that tends to $0$ with $\varepsilon$. For unconditional smoothing we allow
subnormalised inputs and competitors. The target for each subsystem is computed in a ball about its
own marginal. The error function is uniform over dimensions and inputs for a fixed family. Drescher
and Fawzi conjectured that this is possible for the family of all nonempty sets of parties
\cite[Conjecture~III.1]{drescher2013a}, see also \cite[Conjecture~3.1]{drescher2013b}. Their
conjecture generalises the multiparty typicality conjecture of Dutil
\cite[Section~3.2.4, Conjecture~3.2.7, p.~71]{dutil2011}, which asks for purity bounds on all
marginals of a state close to $n$ copies of a given state, and which holds for two parties
\cite[Proposition~A.4.5, p.~152]{dutil2011}; the two-party case is also proved by Nötzel
\cite[Theorem~1, p.~7]{notzel2012}. Dutil formulated his conjecture for multiparty state merging
without time-sharing \cite[Section~3.2.4]{dutil2011} and showed that, if it holds, all helpers may
measure simultaneously on their typical subspaces and still achieve the known optimal assisted
distillation rate, the min-cut entanglement \cite[Section~3.3.4, Theorem~3.3.5,
pp.~85--86]{dutil2011}. Drescher and Fawzi state that the question poses significant obstacles in
quantum network information theory \cite[p.~1]{drescher2013a}, and Cheng, Gao and Berta describe the
conjecture as \enquote{a serious technical barrier} for multi-user tasks \cite[p.~2]{cheng2025}.

Drescher and Fawzi state that the conjecture holds for families of nonempty sets whose members are
pairwise nested or disjoint \cite[Theorem~VI.4]{drescher2013a}, omitting the proof for space reasons,
and for tripartite pure states \cite[Section~VI.B]{drescher2013a}. For a mixed tripartite state and
the family $\{A_1A_2,A_2A_3\}$ they write that the last theorem \enquote{also highlights the simplest
case where current techniques fail} \cite[Section~VI.C]{drescher2013a}, and Drescher's report states
that it is unknown whether a similar result holds for mixed states of three parties
\cite[Section~5.1.3, p.~32]{drescher2013b}.

Collins \cite[Theorem~2.5]{collins2026} considers the four-qubit state of Higuchi and Sudbery
\cite[Section~3]{higuchi2000}. He shows that every density operator on $n$ copies, in which each
party holds the $n$ copies of its qubit, whose three marginals on $AB$, $AC$ and $BC$ have purity at
most $e^{-n(h-\delta)}$, where $h$ is the entropy of these marginals and
$0<\delta\le\delta_0\approx5.49406\cdot10^{-5}$, has overlap at most $3\sqrt{n+1}\,e^{-rn}$ with the
$n$-th tensor power of the state, where $r\approx2.60703\cdot10^{-5}$, for all $n\ge n_0$, and that
the same holds with operator norms in place of purities. He concludes that his Conjecture 2.1, the
purity form of multiparty typicality, which by his Remark 2.2 is implied by Dutil's Conjecture 3.2.7,
and his Conjecture 2.3, the operator norm form, fail already for four qubits \cite[the text after
Theorem~2.5]{collins2026}. He obtains a mixed state of three qubits for which both conjectures fail,
with the three pair marginals constrained \cite[Corollary~2.7]{collins2026}, and the failure of
Conjecture III.1 of Drescher and Fawzi and of the conditional variant (2.1) of Colomer and Winter,
already for three parties without a conditioning system, in a form that admits a finite additive
loss and subnormalised competitors \cite[Corollary~2.8 and the text before it]{collins2026}. His proof compresses to the symmetric
singlet space and controls homogeneous polynomials by a Bernstein--Markov inequality and a
subharmonic barrier \cite[Sections~4.1 and~6]{collins2026}. The
two-marginal estimate below uses an analytic deformation in the same two-dimensional singlet space,
followed by a strip estimate and a local maximum-modulus argument.

Recent work avoids simultaneous smoothing. Colomer and Winter obtain simultaneous decoupling by local
random unitaries, with applications to multi-party state merging and to coding for the quantum
multiple access channel, \enquote{without the need to address the simultaneous smoothing conjecture,
which remains unresolved} \cite[Abstract of arXiv version~3]{colomer2024}. Cheng, Gao and Berta
characterise the communication cost of quantum broadcast channel simulation under free entanglement
assistance, with a multipartite mean-zero decomposition lemma that bypasses the simultaneous
smoothing obstacles \cite[Abstract and p.~7]{cheng2025}. Sen identifies the lack of simultaneous
smoothing theorems as a bottleneck and proves a quantum joint typicality lemma that works around it
for packing problems \cite[Abstract and p.~9]{sen2021}. Regula,
Lami and Datta obtain simultaneous operator bounds for disjoint individual parties with a common
normalisation factor $1/(1-\sum_i\varepsilon_i)$ \cite[arXiv version~5, Proposition~18,
(131)]{regula2026}; their Corollary~19 and equation~(138) give the corresponding divergence bounds for
reference states. Cheng, Lancien, Penington, Walter and Witteveen consider link states, tensor
products of pure states on the edges of a graph with vertex set $V$, and for a boundary region $A$
and a cut $\Gamma$ for $A$, a vertex set meeting the boundary exactly in $A$, give one pure
subnormalised state that smooths simultaneously $H_{\min}(\Gamma\setminus\Delta|V\setminus\Gamma)$ for
the cuts $\Delta\subsetneq\Gamma$ for $A$ and $H_{\min}(\Delta\setminus\Gamma|\Gamma)$ for the cuts
$\Delta\supsetneq\Gamma$ for $A$ \cite[arXiv version~2, Section~4.3, Lemma~4.5]{cheng2024}. Peng bounds
the largest eigenvalues of several overlapping marginals $J_j$ of one state simultaneously at the
rates $r_j\le S(J_j)$ of his (49), and notes that the full rates $S(J_j)$ would amount to simultaneous
smoothing \cite[Section~12, Proposition~22]{Peng2026}.

\subsection{Results}

We work with a finite set $\Lambda$ of parties, possibly empty. The party $i\in\Lambda$ holds the
space $\mathcal H_i=\mathbb C^{X_i}$ of a finite set $X_i$, possibly empty, and
$\mathcal H_Q=\mathbb C^{X_Q}$ with $X_Q=\prod_{i\in Q}X_i$ for $Q\subseteq\Lambda$; for
$S\subseteq\Lambda$ the marginal $\rho_S$ of an operator $\rho$ on $\mathcal H_\Lambda$ is its
partial trace over the parties outside $S$ (\cref{sec:setting}). A subnormalised state is a positive
semidefinite operator of trace at most $1$, $\mathcal S_\le(\mathcal H)$ is the set of these, and the
pure ones are the operators $\psi\psi^*$ with $\|\psi\|\le1$. We write $P$ for the purified distance
and $\Delta$ for the trace distance. For a Hermitian operator $M$, $\lambda_{\max}(M)$ is its largest
eigenvalue, and $0$ on the zero space, and $H_{\min}(M)$ is $-\log\lambda_{\max}(M)$ if
$\lambda_{\max}(M)>0$ and $+\infty$ otherwise; $H_{\min}(S)_\rho=H_{\min}(\rho_S)$, and
$H^\varepsilon_{\min}(S)_\rho$ and $H^{\varepsilon,\Delta}_{\min}(S)_\rho$ are the suprema in the
extended reals of $H_{\min}(\tau)$ over the subnormalised states $\tau$ within purified distance,
respectively trace distance, $\varepsilon$ of $\rho_S$ (\cref{def:smooth}). Logarithms are natural
(\cref{sec:conv}). The conference paper of Drescher and Fawzi defines both the set $\mathcal S(A)$ of
normalised states \cite[Section~II.A]{drescher2013a} and the set $\mathcal S_\le(A)$ of subnormalised
states \cite[Section~II.B]{drescher2013a}, states its conjecture and its constructions on
$\mathcal S_\le(A)$, and prints $\mathcal S(A)$ in the sentence on the compactness of the smoothing
ball \cite[Section~II.C]{drescher2013a}; Drescher's report takes the balls of subnormalised states
\cite[Section~2.3]{drescher2013b}. \Cref{lem:domin}(a) compares the targets of the two balls, and
\cref{cor:df} is stated for both. Two sets $S$, $T$ are nested if $S\subseteq T$ or $T\subseteq S$, a
family any two members of which are nested or disjoint is called laminar, and two subsets $S$, $T$ of
$\Lambda$ cross if $S\cap T$, $S\setminus T$, $T\setminus S$ and $\Lambda\setminus(S\cup T)$ are all
nonempty.

\begin{definition}[simultaneous smoothing for a family]\label{def:simsmooth}
Let $\Lambda$ be a finite set and $\mathcal F$ a family of subsets of $\Lambda$. Simultaneous smoothing
holds for $\mathcal F$ if there is a function $g\colon\mathbb R\to\mathbb R$ with $g(\varepsilon)\to0$ as
$\varepsilon\to0^+$ such that for every choice of finite sets $X_i$, $i\in\Lambda$, every
$\rho\in\mathcal S_\le(\mathcal H_\Lambda)$ and every real $\varepsilon>0$ there is
$\sigma\in\mathcal S_\le(\mathcal H_\Lambda)$ with $P(\rho,\sigma)\le g(\varepsilon)$ and
\[
H_{\min}(S)_\sigma\ge H^\varepsilon_{\min}(S)_\rho\qquad\text{for every }S\in\mathcal F.
\]
Simultaneous smoothing holds for $\mathcal F$ on pure states if there is such a function $g$ for which
the same holds with $\rho=\psi\psi^*$ for every $\psi\in\mathcal H_\Lambda$ with $\|\psi\|\le1$, the
competitor $\sigma$ being any element of $\mathcal S_\le(\mathcal H_\Lambda)$.
\end{definition}
% Lean: Statements.SimultaneousSmoothing, Statements.SimultaneousSmoothingPure, Statements.Laminar, Statements.Crossing (B0098/Statements/Main.lean)

Conjecture III.1 of Drescher and Fawzi, read with the balls of subnormalised states of Drescher's
report, is the case of the family of all nonempty subsets.

\begin{theorem}\label{thm:all}
Let $\Lambda$ be a finite set and $\mathcal F$ a family of subsets of $\Lambda$.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal F$ is laminar if and only if simultaneous smoothing holds for $\mathcal F$.
\item If $\mathcal F$ is laminar, then for every choice of the finite sets $X_i$, every
$\rho\in\mathcal S_\le(\mathcal H_\Lambda)$ and every $\varepsilon>0$ there is an operator $N$ on $\mathcal H_\Lambda$
with $N^*N\le I$ such that $P(\rho,N\rho N^*)\le|\mathcal F|\sqrt{2\varepsilon}$ and
$H_{\min}(S)_{N\rho N^*}\ge H^{\varepsilon,\Delta}_{\min}(S)_\rho$ for every $S\in\mathcal F$.
\end{enumerate}
\end{theorem}
% Lean: R0227 (B0098/Verify.lean), Statements.SmoothingLaminarFamilies, Statements.SimultaneousSmoothing, Statements.Laminar, Statements.smoothMinEntropyTrace, Statements.marginal (B0098/Statements/Main.lean), laminar_iff_smoothing (B0098/Classification/Necessity.lean), laminar_smoothing_bound (B0098/Parties/Filtering.lean), thm_all, thm_all_iff, thm_all_filter (P0009Marginal/Theorems.lean)

\begin{theorem}\label{thm:pure}
Let $\Lambda$ be a finite set and $\mathcal F$ a family of subsets of $\Lambda$.
\begin{enumerate}[label=(\alph*)]
\item No two members of $\mathcal F$ cross if and only if simultaneous smoothing holds for $\mathcal F$ on pure states.
\item If no two members of $\mathcal F$ cross, then for every choice of the finite sets $X_i$, every
$\psi\in\mathcal H_\Lambda$ with $\|\psi\|\le1$ and every $\varepsilon>0$ there is $\varphi\in\mathcal H_\Lambda$ with
$\|\varphi\|\le\|\psi\|$, $P(\psi\psi^*,\varphi\varphi^*)\le|\mathcal F|\sqrt{2\varepsilon}$ and
$H_{\min}(S)_{\varphi\varphi^*}\ge H^{\varepsilon,\Delta}_{\min}(S)_{\psi\psi^*}$ for every $S\in\mathcal F$.
\end{enumerate}
\end{theorem}
% Lean: R0228 (B0098/Verify.lean), Statements.SmoothingPureStates, Statements.SimultaneousSmoothingPure, Statements.Crossing (B0098/Statements/Main.lean), crossFree_iff_pure_smoothing (B0098/Classification/PureStates.lean), pure_smoothing_bound (B0098/Parties/Complement.lean), thm_pure, thm_pure_iff, thm_pure_vector (P0009Marginal/Theorems.lean)

For every family $\mathcal F$, every $\rho\in\mathcal S_\le(\mathcal H_\Lambda)$, every
$\psi\in\mathcal H_\Lambda$ with $\|\psi\|\le1$ and every real $\varepsilon$ with
$|\mathcal F|\sqrt{2\varepsilon}\ge1$, the conditions of (b) hold with $N=0$ in \cref{thm:all} and with
$\varphi=0$ in \cref{thm:pure}; if $\mathcal F$ is empty, they hold for every real $\varepsilon$ with
$N=I$ and with $\varphi=\psi$.
% Lean: thm_all_filter_trivial, thm_pure_vector_trivial (P0009Marginal/Trivial.lean)

For $|\Lambda|\le2$ the family of all nonempty subsets of $\Lambda$ is laminar. For $|\Lambda|\ge3$
it contains two sets that are neither nested nor disjoint, so simultaneous smoothing does not hold for
it by \cref{thm:all}; this is the failure of Conjecture III.1 for every number $m\ge3$ of parties.
% Lean: AllSubsetsSmoothingCard (B0098/Classification/Basic.lean), allSubsets_smoothing_card (B0098/Classification/Corollaries.lean)
Collins's Corollary 2.8 gives this failure already for three parties
\cite[Corollary~2.8]{collins2026}, and for every number $m\ge4$ of parties he gives pure states that
violate his Conjectures 2.1 and 2.3 \cite[Remark~2.10 and Corollary~7.2]{collins2026}. Drescher proved the
laminar case for a family $\mathcal K$, with targets of the trace-distance ball and $P(\rho,\sigma)\le|\mathcal K|\sqrt{2\varepsilon}$
\cite[Theorem~5.4, pp.~30--31]{drescher2013b}, its version for pure states and complements
\cite[Corollary~5.5]{drescher2013b}, and a second construction from filters of the original state
\cite[Section~5.1.3, pp.~32--33, (59)--(63)]{drescher2013b}. We prove the laminar sufficiency by
marginal domination with one contraction $N$ (\cref{prop:laminar}), make the conventions on
contractions and complements explicit (\cref{lem:compl}), and prove the necessity.

We also condition on a quantum system. Let $\Lambda$ be a finite set, possibly empty, let $E$ have the
space $\mathbb C^{d_E}$ and the party $i\in\Lambda$ the space $\mathcal H_i=\mathbb C^{d_i}$, with
$d_E,d_i\in\mathbb N$, and for $S\subseteq\Lambda$ write $A_S$ for the system with space $\mathcal H_S$
and $\rho_{EA_S}$ for the partial trace of an operator $\rho$ on $E\otimes\mathcal H_\Lambda$ over
$A_{\Lambda\setminus S}$. A state has trace one. For $b\in\{\le,1\}$, $H_{\min}(A_S|E)_\rho$ is the
conditional min-entropy of $\rho_{EA_S}$ and $H^{\varepsilon,b}_{\min}(A_S|E)_\rho$ its smoothing over
the purified distance ball of radius $\varepsilon$ around $\rho_{EA_S}$ of subnormalised states, for
$b={\le}$, or of states, for $b=1$ (\cref{def:condent}); both are suprema in the extended reals. A
finite family $\mathcal F$ of subsets of $\Lambda$ admits conditional smoothing with finite loss for
$b$ if there are functions $g,L\colon\mathbb R\to\mathbb R$ with $g(\varepsilon)\to0$ as
$\varepsilon\to0^+$ such that for every $\varepsilon$ with $0<\varepsilon<1$, all $d_E,d_i\in\mathbb N$
and every state $\rho$ on $E\otimes\mathcal H_\Lambda$ there is a state $\sigma$ on the same space with
$P(\rho,\sigma)\le g(\varepsilon)$ and
$H_{\min}(A_S|E)_\sigma\ge H^{\varepsilon,b}_{\min}(A_S|E)_\rho-L(\varepsilon)$ for every $S\in\mathcal F$.

\begin{theorem}\label{thm:chain}
Let $\Lambda$ be a finite set, $\mathcal F$ a finite family of subsets of $\Lambda$ and $b\in\{\le,1\}$.
The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item Any two members of $\mathcal F$ are nested.
\item $\mathcal F$ admits conditional smoothing with finite loss for $b$.
\item There are real numbers $\varepsilon$, $\gamma$, $L$ with $0<\varepsilon<1$ and $\gamma<1$ such that
for all $d_E,d_i\in\mathbb N$ and every state $\rho$ on $E\otimes\mathcal H_\Lambda$ there is a state
$\sigma$ on the same space with $P(\rho,\sigma)\le\gamma$ and
$H_{\min}(A_S|E)_\sigma\ge H^{\varepsilon,b}_{\min}(A_S|E)_\rho-L$ for every $S\in\mathcal F$.
\end{enumerate}
\end{theorem}
% Lean: R0191 (B0085/Verify.lean), Statements.ChainClassification, Statements.SimultaneousSmoothing, Statements.WeakSimultaneousSmoothing (B0085/Statements/Main.lean), chain_classification, simultaneousSmoothing_of_isChain, weak_of_simultaneous, isChain_of_weak, chainLevel, antitone_chainLevel, chainLevel_eq, chainDistance, chainLoss, tendsto_chainDistance, continuous_chainSlack, chainSlack_zero, conditioningMarginal, posSemidef_conditioningMarginal, trace_conditioningMarginal, marginalOn_kronecker_one, card_idx_eq (B0085/Classify.lean), thm_chain, thm_chain_strong, thm_chain_weak (P0009Chain/Theorems.lean)

Here both the input and the competitor have trace one. The two conventions concern the states over
which the individual targets are optimised. The loss is finite at each radius and may depend on the
radius and the family. The sufficiency rests on \cref{thm:chain-smoothing} and the necessity on
\cref{thm:cond-fidelity}. Without a conditioning system the classification is \cref{thm:all}, with
laminar families in place of families of pairwise nested sets.

The necessity in \cref{thm:all,thm:pure} rests on a theorem on the vector $\Omega$ of four qubits $A$,
$B$, $C$, $D$ with the entries $\Omega(0011)=\Omega(1100)=1/\sqrt6$,
$\Omega(0101)=\Omega(1010)=\omega/\sqrt6$ and $\Omega(0110)=\Omega(1001)=\omega^2/\sqrt6$, where
$\omega=e^{2\pi i/3}$, and $\Omega(x)=0$ for the other ten words (\cref{sec:setting}); Collins's vector
is $-i\,\Omega$. Its marginals on $AB$ and on $AC$ have the eigenvalues $\frac12,\frac16,\frac16,\frac16$
and the entropy $h=\log2+\frac12\log3$ (\cref{rem:spectra}), and we put $R=h-\frac1{1000}$. For
$n\in\mathbb N$ the basis of $n$ copies of the four qubits, with the $n$ copies of each qubit merged
into one party holding a space of dimension $2^n$, is indexed by the set $\mathsf W_n$ of maps from
$[n]=\{0,\dots,n-1\}$ to $\{0,1\}^4$; $\Omega_n$ is the $n$-th tensor power of $\Omega$, and for a
matrix $\sigma$ on $\mathsf W_n$ the matrices $\sigma_{AB}$ and $\sigma_{AC}$ are its partial traces
over the parties $C,D$ and over $B,D$ (\cref{sec:setting}).

\begin{theorem}\label{thm:main}
Let $n\in\mathbb N$ and let $\sigma$ be a positive semidefinite matrix on $\mathsf W_n$ with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$. Suppose that
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{Re}\operatorname{Tr}(\sigma_{AB}\sigma_{AB})\le e^{-nR}$ and
$\operatorname{Re}\operatorname{Tr}(\sigma_{AC}\sigma_{AC})\le e^{-nR}$, or
\item $e^{-nR}I-\sigma_{AB}$ and $e^{-nR}I-\sigma_{AC}$ are positive semidefinite.
\end{enumerate}
Then the overlap $\langle\Omega_n,\sigma\Omega_n\rangle$ is a real number and
$0\le\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-n/2000000}$.
\end{theorem}
% Lean: R0072 (B0031/Verify.lean), Statements.NoSimultaneousSmoothing (B0031/Statements/Main.lean), no_simultaneous_smoothing (B0031/Main.lean), thm_main (P0009/Theorems.lean)

For $n=0$ the conclusion holds for every positive semidefinite $\sigma$ on $\mathsf W_0$ with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$, without (i) or (ii).
% Lean: thm_main_zero (P0009/Corollaries.lean)
Condition (ii) says that the largest eigenvalues of $\sigma_{AB}$ and $\sigma_{AC}$ are at most
$e^{-nR}$ (\cref{lem:domin}(b)). \Cref{thm:crossing} in \cref{sec:crossing} transfers \cref{thm:main} to any two sets of
qubit parties that cross on four distinguished parties, by a local isometric embedding of the copies of
$\Omega$.

With a common conditioning system, \cref{thm:cond} in \cref{sec:common} is the form of
\cref{thm:main} in which $\sigma_{AB}$ and $\sigma_{AC}$ are dominated by $e^{-nR'}\tau\otimes I$ and
$e^{-nR'}\tau'\otimes I$ for subnormalised states $\tau$, $\tau'$ on the $n$ copies of $A$, with
$R'=\frac12\log3-\frac1{1000}$. From it, \cref{thm:cond-fidelity} shows that for the states
$\tau_n=\operatorname{Tr}_D\Omega_n\Omega_n^*$, with the $n$ copies of $A$ as the conditioning
system and those of $B$ and of $C$ as two senders, no subnormalised competitor of fidelity above
$e^{-n/4000000}$ with $\tau_n$ meets both smooth conditional targets of a radius
$0<\varepsilon<1$ up to a loss $L$ with $2000L\le n$ for the ball of subnormalised states, or
$2000(L+\log2)\le n$ for the ball of states, for $n$ large in terms of $\varepsilon$. \Cref{sec:chain} proves the smoothing along chains of nested sets,
\cref{thm:chain-smoothing}. \Cref{sec:given} turns from families to a given unit vector $\psi$ of
finitely many parties of finite dimensions and two sets $X$, $Y$ of parties: if the modular flow of
the marginal on $X$ lowers the entropy of the marginal on $Y$ at some time, or if the modular
commutator of the two marginals is nonzero (\cref{def:given}), every positive semidefinite operator
of trace at most one on $n$ copies whose marginals on the copies of $X$ and of $Y$ pass the purity
or eigenvalue tests at rates slightly below their entropies has overlap at most $e^{-cn}$ with
$\psi^{\otimes n}$, with explicit constants (\cref{thm:flow,thm:commutator,def:gconst}).

\subsection{Consequences}

For $n\ge n_0(\varepsilon)$, with an explicit $n_0$, every subnormalised state on four parties, each
holding the $n$ copies of its qubit, whose $AB$ and $AC$ marginals have min-entropies at least the
smooth min-entropies of the marginals of $\Omega_n\Omega_n^*$ has squared fidelity at most
$e^{-n/2000000}$ with $\Omega_n\Omega_n^*$, for the balls of normalised and of subnormalised states,
and for the states $\operatorname{Tr}_D\Omega_n\Omega_n^*$ of three parties and the family
$\{A_1A_2,A_2A_3\}$ of \cite[Section~VI.C]{drescher2013a} the fidelity is at most $e^{-n/4000000}$
(\cref{cor:df}). By \cref{cor:dutil}, every positive semidefinite $\Psi$ of trace one on four parties
whose marginals on $AB=\{1,2\}$ and $AC=\{1,3\}$ satisfy the purity bounds of Dutil's conjecture for
$\Omega\Omega^*$, with a factor $(1-\mu)^{-2}$, $\mu<1$, and a slack $\delta$, has
$\|\Psi-(\Omega\Omega^*)^{\otimes n}\|_1\ge2(1-e^{-n/2000000})$ for every $n$ with
$2\log(1/(1-\mu))\le n(\frac1{1000}-\delta\log2)$; the family $\{\{1,2\},\{1,3\}\}$ is not laminar.

\Cref{thm:laminar-typicality}, a consequence of \cref{thm:all}(b) and of the asymptotics of a
single marginal, gives simultaneous typicality for laminar families: for every state $\rho$ of trace
one, every laminar family $\mathcal L$ and all $\varepsilon,\delta>0$, for all large $n$ some
positive semidefinite $\Psi$ of trace one on the $n$ copies has $\|\Psi-\rho^{\otimes n}\|_1\le\varepsilon$
and $\operatorname{Tr}[(\Psi_T)^2]\le2^{-n(S(T)_\rho-\delta)}$ for every $T\in\mathcal L$, where
$S(T)_\rho$ is the entropy of $\rho_T$ in bits. Dutil's Conjecture 3.2.7 asks for this for all
nonempty sets of parties at once, with a distance $\nu(\varepsilon)$ and a factor
$(1-\mu(\varepsilon))^{-2}$ in the purity bounds.

Relative to Collins's paper, the proof of \cref{thm:main} works in the same singlet space, and
\cref{thm:main} constrains only the two marginals on $AB$ and $AC$. The obstruction in Collins's Theorem 2.5 uses all three pair
constraints. \Cref{thm:main} holds for every $n$, with the slack $\frac1{1000}$ in the exponent and
the decay rate $\frac1{2000000}$, and for subnormalised operators; his theorem is stated for density
operators, for $n\ge n_0$ and with a slack at most $\delta_0$, for the explicit value
$\delta_0\approx5.5\cdot10^{-5}$, and has the faster decay rate $r\approx2.6\cdot10^{-5}$. For the
classification, the necessity passes from three two-party marginals to an arbitrary pair of sets
that are neither nested nor disjoint, and on pure states to an arbitrary pair of crossing sets.

Barez determines the asymptotic optimum at a common spectral threshold governed by the least
subsystem entropy, for normalised competitors, squared fidelity and thresholds
$nh+\sqrt n\,z+o(\sqrt n)$ for which no active cut variable $G_A$ has an atom at $z$
\cite[Section~17, Theorem~6, p.~18]{barez2026cuts}. We require each specified marginal to approach
its own entropy rate.

\subsection{The formulation of Colomer and Winter}\label{sec:cw}

Drescher and Fawzi note that a simultaneous decoding conjecture they cite would follow from an
analogue of their conjecture with conditional entropies \cite[Section~III, p.~2]{drescher2013a}.
Colomer and Winter \cite[arXiv version~3, Section~2, pp.~3--4, equation~(2.1)]{colomer2024} ask for
functions $g_m(\varepsilon)$ and $h_m(\varepsilon)$, with $g_m(\varepsilon)\to0$ as $\varepsilon\to0$
and $h_m(\varepsilon)$ finite for every $\varepsilon>0$, such that for every state $\rho$ on
$A_1\cdots A_mE$, with a conditioning system $E$ (written $B$ there), there is a state $\sigma$ with
$P(\rho,\sigma)\le g_m(\varepsilon)$ and
$H_{\min}(A_I|E)_\sigma\ge H^\varepsilon_{\min}(A_I|E)_\rho-h_m(\varepsilon)$ for every nonempty
$I\subseteq\{1,\dots,m\}$; there the states and the conditioning references are normalised, the
smoothing is over normalised states in purified distance, their displayed fidelity is the squared
one, and the logarithm has base $2$. They note that it was stated as a conjecture, without the term
$h_m(\varepsilon)$, by Drescher and Fawzi among others, and Collins \cite[Corollary~2.8]{collins2026}
shows that it is false. By \cref{sec:conv}, for a nonempty conditioning system the requirement of (2.1) for one set $I$
with the loss $h_m(\varepsilon)$ is the inequality
$H_{\min}(A_I|E)_\sigma\ge H^{\varepsilon,1}_{\min}(A_I|E)_\rho-h_m(\varepsilon)\log2$. Hence, for $0<\varepsilon<1$ and with
$L(\varepsilon)=h_m(\varepsilon)\log2$, these are the inequalities of condition (ii) of \cref{thm:chain}
for $b=1$; for $\varepsilon\ge1$, \cref{thm:chain-smoothing}(e) meets every target with no loss; and by
\cref{thm:chain}, condition (ii) holds for the family of all nonempty subsets of $\{1,\dots,m\}$
exactly when $m\le1$ (\cref{sec:chain-proof}). With the
conditioning system $A^n$ and the two senders $B^n$, $C^n$ of the states $\tau_n$,
\cref{thm:cond-fidelity}(c) shows, for the ball of states, every $0<\varepsilon<1$ and every
$\gamma<1$, that if $2000(L_n+\log2)\le n$ for infinitely many $n$, then for infinitely many such $n$ no
$\sigma\in\mathcal S_\le$ with $P(\tau_n,\sigma)\le\gamma$ meets both targets of radius $\varepsilon$
with the loss $L_n$, in nats. With a trivial
conditioning system, the four parties $A,B,C,D$ and the sets $AB$ and $AC$, let $0<\varepsilon<1$,
$\gamma<1$ and $l<\frac1{1000}$, and let $(L_n)_{n\in\mathbb N}$ be real numbers with $L_n\le ln$ for
infinitely many $n$; then there are infinitely many $n$ with $L_n\le ln$ for which no positive
semidefinite $\sigma$ on $\mathsf W_n$ with $\operatorname{Re}\operatorname{Tr}\sigma\le1$ and
$P(\Omega_n\Omega_n^*,\sigma)\le\gamma$ satisfies
$H_{\min}(\mathsf P_n|E)_{\sigma_X}\ge H^{\varepsilon,1}_{\min}(\mathsf P_n|E)_{(\Omega_n\Omega_n^*)_X}-L_n$
for both $X=AB$ and $X=AC$, where $E$ is a one-point set and the marginals $\sigma_X$ of
\cref{sec:setting} are read as matrices on $E\times\mathsf P_n$.
% Lean: cor_binary_requirement (P0009Chain/Corollaries.lean), thm_chain, cor_chain_all, isChain_nonempty_iff, thm_cond_fidelity, cor_two_senders (P0009Chain/Theorems.lean), cor_trivial_conditioning (P0009Chain/Trivial.lean), product_state_bounds (P0009Chain/Exact.lean)

\subsection{Outline of the proofs}

The proof of \cref{thm:main} considers the overlap $F_\sigma(z)=\langle\Omega_n,\sigma\psi_n(z)\rangle$
with the tensor powers $\psi_n(z)$ of a single-copy analytic family $\psi(z)$ of vectors of four
qubits, entire in $z$, with $\psi(0)=\Omega$. Hölder's inequality along the cut $AB$ bounds $F_\sigma$
on the line $\operatorname{Re}z=\frac14$ by the test on $\sigma_{AB}$, and Hölder's inequality along
the cut $AC$ bounds $F_\sigma$ on a segment of the imaginary axis by the test on $\sigma_{AC}$. A
three-lines estimate on the strip $0\le\operatorname{Re}z\le\frac14$, with a Möbius map in the
weight, and the maximum modulus principle on the disc of radius $\frac1{500}$ with a quadratic
majorant then bound $F_\sigma(0)$. The proofs in \cref{sec:given} use the same scheme with the flow
of $\rho_X$ in place of the family $\psi(z)$, Hölder's inequality along the cuts $X$ and $Y$, a
three-lines estimate on a strip with a Möbius map, and the disc; for \cref{thm:commutator} a
first-order bound of the cross entropy along the flow and a bound on the mass entering the kernel of
$\rho_Y$ give the drop of a measured entropy.

\Cref{thm:crossing} follows from \cref{thm:main} by embedding $n$ copies of $\Omega$ in the parties
$a$, $b$, $c$, $d$ and compressing $\sigma$ to the configurations in which every other party has the
label $0$. For \cref{thm:all}, a family with two members that are neither nested nor disjoint fails
by \cref{thm:crossing} after a party holding $n$ qubits is adjoined and a competitor is extended to
it; the smooth targets of the two marginals are bounded below by truncating the spectrum of
$\Omega_n\Omega_n^*$, and the identity $F(\varphi\varphi^*,\sigma)^2=\langle\varphi,\sigma\varphi\rangle$
for the generalised fidelity $F$ and a unit vector $\varphi$ turns the overlap bound into a distance
bound. For a laminar family the competitor is $N\rho N^*$, where $N$ is obtained by induction on the
family, a member of maximum cardinality first, with a filter built from a marginal of $\rho$ at each
step; the distance is controlled in the Frobenius norm of the factor $\sqrt\rho$ together with a
coordinate for the missing trace. For pure states the family is first made laminar by complements.
\Cref{thm:laminar-typicality} applies \cref{thm:all}(b) to $\rho^{\otimes n}$ with a radius chosen
from a tail bound for the product spectrum of each marginal, and normalises.

The proof of \cref{thm:cond} averages $\sigma$ over the $4^n$ operators that flip all four qubits of
chosen copies and multiply by the parity phases of chosen copies; $\Omega_n$, the trace and the
overlap are invariant, the conditioning operators average to multiples of the identity, and the
averaged $\sigma$ passes the operator tests of \cref{thm:main}(ii). The proof of
\cref{thm:cond-fidelity} bounds the two smooth conditional values of $\tau_n$ from below by truncating
the spectrum of their common marginal, extends a competitor to four parties and applies
\cref{thm:cond}. The proof of \cref{thm:chain-smoothing} applies to $S_1\supseteq\cdots\supseteq S_k$
in turn the filter $\sqrt D\,M^{-1/2}$, the inverse taken on the support of $M$, with
$D=e^{-h_j}W\otimes I$, where $W$ is the sum of the conditioning operators chosen for the individual
sets, and $M=D+(\tau-D)_+$ for the current operator $\tau$. With the common reference $W$ the
operator bounds already obtained on the larger sets persist, and the accumulated defect is bounded in
Frobenius norm. For \cref{thm:chain}, a chain is handled by \cref{thm:chain-smoothing} or, for a
large radius, by a product state, and two members that are not nested are excluded by placing
$\tau_n$ on one party of each difference, with dimension one on all other parties.

Every numbered statement is formalised in Lean~4, version 4.36.0,
with Mathlib at revision \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}: in batches
\texttt{B0031} (commit \href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\texttt{\crossbatch} (commit
\href{https://github.com/clareLab/math/tree/\crossrev}{\texttt{\StrLeft{\crossrev}{8}}}),
\texttt{\flowbatch} (commit
\href{https://github.com/clareLab/math/tree/\flowrev}{\texttt{\StrLeft{\flowrev}{8}}}),
\texttt{\condbatch} (commit
\href{https://github.com/clareLab/math/tree/\condrev}{\texttt{\StrLeft{\condrev}{8}}}),
\texttt{\chainbatch} (commit
\href{https://github.com/clareLab/math/tree/\chainrev}{\texttt{\StrLeft{\chainrev}{8}}}) and
\texttt{\lambatch} (commit \href{https://github.com/clareLab/math/tree/\lamrev}{\texttt{\StrLeft{\lamrev}{8}}})
of the repository \cite{clarelab2026math}, published by the author, where
\cref{thm:main,thm:crossing,thm:cond,thm:flow,thm:commutator} are the results \texttt{R0072},
\texttt{R0081}, \texttt{R0106}, \texttt{R0095} and \texttt{R0096}, \cref{thm:cond-fidelity}(a) and
\cref{thm:chain} are \texttt{R0189} and \texttt{R0191}, \cref{thm:chain-smoothing}(a) with
$\sqrt{2e_k-e_k^2}$ in place of $e_k$ is \texttt{R0190}, and \cref{thm:all,thm:pure} and \cref{thm:laminar-typicality}(b) are \texttt{R0227},
\texttt{R0228} and \texttt{R0229}; and in the Lake projects \texttt{papers/P0009/lean},
\texttt{papers/P0009/lean-crossing}, \texttt{papers/P0009/lean-flow},
\texttt{papers/P0009/lean-conditional}, \texttt{papers/P0009/lean-chain} and
\texttt{papers/P0009/lean-marginal} of \cite{li2026math}, which require these six batches in this
order, each one batch at one commit and no other batch, and which restate these results and prove
the other statements. \Cref{app:lean} lists the declarations of every numbered
statement.

\section{Setting and conventions}\label{sec:setting}

\subsection{Conventions}\label{sec:conv}

All entropies and rates are in nats unless a base is specified. In scalar formulas involving the real
logarithm we put $\log x=\log|x|$ for $x\ne0$ and $\log0=0$. A quotient with denominator $0$ is $0$. In entropy expressions we put $0\log0=0$,
and the min-entropy of the zero operator is $+\infty$. Negative arguments of the real square root have
value zero, and $0^{-2}=0$. For a finite set $T$ and $u,v\in\mathbb C^T$ we write
$\langle u,v\rangle=\sum_{t\in T}\overline{u(t)}\,v(t)$, conjugate linear in the first argument, and
$\|u\|=\langle u,u\rangle^{1/2}$. A matrix on $T$ is a map $M\colon T\times T\to\mathbb C$, with
$(Mu)(t)=\sum_sM(t,s)u(s)$, $\operatorname{Tr}M=\sum_tM(t,t)$, $M^*(s,t)=\overline{M(t,s)}$ and the
usual product; the same formulas define adjoints and products of rectangular matrices, whose rows and
columns are indexed by two finite sets. A matrix $M$ is Hermitian if $M^*=M$, and positive
semidefinite if it is Hermitian and $\langle u,Mu\rangle$ is a real number $\ge0$ for every $u$; we
write $A\le B$ if $B-A$ is positive semidefinite. The identity matrix is $I$. For $y\ge0$ and real
$s\ge0$, $y^s=e^{s\log y}$ if $y>0$, $0^s=0$ if $s>0$ and $0^0=1$. For $z\in\mathbb C$ we write
$x=\operatorname{Re}z$ and $y=\operatorname{Im}z$ when no confusion arises; $\arg w\in(-\pi,\pi]$ is the
principal argument and $\operatorname{Log}w=\log|w|+i\arg w$ for $w\ne0$. A function is entire if it
is complex differentiable on all of $\mathbb C$.

The conditional min-entropies of \cref{def:condent} below change only by the factor $\log2$ in base
$2$. For finite sets $E\ne\emptyset$ and $X$ and a matrix $M$ on $E\times X$ let $H_2(X|E)_M$ be the
supremum in the extended reals of the real $\ell$ such that $2^{-\ell}\mu\otimes I_X-M$ is positive
semidefinite for some positive semidefinite $\mu$ on $E$ with $\operatorname{Tr}\mu=1$, and for positive
semidefinite $M$ let $H^\varepsilon_2(X|E)_M$ be the supremum of $H_2(X|E)_N$ over
$N\in\mathcal B^{P,1}_\varepsilon(M)$. With $(\log2)(\pm\infty)=\pm\infty$ we have
$H_{\min}(X|E)_M=(\log2)H_2(X|E)_M$ and $H^{\varepsilon,1}_{\min}(X|E)_M=(\log2)H^\varepsilon_2(X|E)_M$, so for
real $h$ the bound $H_2(X|E)_\sigma\ge H^\varepsilon_2(X|E)_\rho-h$ is the bound
$H_{\min}(X|E)_\sigma\ge H^{\varepsilon,1}_{\min}(X|E)_\rho-h\log2$: a witness $\mu$ of trace less than one is
replaced by $\mu+cI_E$ with $c=(1-\operatorname{Tr}\mu)/|E|$, and $x\mapsto(\log2)x$ is an order
isomorphism of the extended reals.
% Lean: binaryCondMinEntropy, binarySmoothMinEntropy, scaleEReal, scaleEReal_coe, scaleEReal_sub, mem_minEntropyFeasible_iff_normalized, binaryCondMinEntropy_scale, binarySmoothMinEntropy_scale, cor_binary_requirement (P0009Chain/Corollaries.lean)

\subsection{Four qubits and their copies}

Let $\mathsf W=\{0,1\}^4$, whose elements are the words $x=x_Ax_Bx_Cx_D$ indexing the basis of four
qubits $A$, $B$, $C$, $D$, and let $\mathsf P=\{0,1\}^2$, with elements $p=p(0)p(1)$. The two cuts are
the bijections $e_{AB},e_{AC}\colon\mathsf P\times\mathsf P\to\mathsf W$,
\[
e_{AB}(a,c)=a(0)\,a(1)\,c(0)\,c(1),\qquad e_{AC}(a,c)=a(0)\,c(0)\,a(1)\,c(1);
\]
in $e_{AB}(a,c)$ the pair $a$ carries the qubits $A,B$, and in $e_{AC}(a,c)$ it carries $A,C$. Let
$\omega=-\frac12+i\frac{\sqrt3}2$, and let $\Omega\in\mathbb C^{\mathsf W}$ have the entries
\[
\Omega(0011)=\Omega(1100)=\tfrac1{\sqrt6},\qquad
\Omega(0101)=\Omega(1010)=\tfrac{\omega}{\sqrt6},\qquad
\Omega(0110)=\Omega(1001)=\tfrac{\omega^2}{\sqrt6},
\]
and $\Omega(x)=0$ for the other ten words. This is the state $|M_4\rangle$ of Higuchi and Sudbery
\cite[Section~3]{higuchi2000}, whose equation (3.1) gives its marginals on $AB$, $AC$ and $AD$; its
marginals on $AB$ and on $AC$ have the eigenvalues $\frac12,\frac16,\frac16,\frac16$
(\cref{rem:spectra}). Let
\[
h=\log2+\tfrac12\log3,\qquad R=h-\tfrac1{1000}.
\]

Let $n\in\mathbb N$, $n=0$ included, $[n]=\{0,\dots,n-1\}$, $\mathsf W_n$ the set of maps
$[n]\to\mathsf W$, $\mathsf P_n$ the set of maps $[n]\to\mathsf P$ and $\mathsf J_n$ the set of maps
$[n]\to\{0,1,2,3\}$. The copies of each qubit are merged into one party: the basis of $n$ copies of
the four qubits is indexed by $\mathsf W_n$, $x\in\mathsf W_n$ has the word $x_i$ in copy $i$, and
$\Omega_n(x)=\prod_{i\in[n]}\Omega(x_i)$. For $X\in\{AB,AC\}$ let
$e^n_X\colon\mathsf P_n\times\mathsf P_n\to\mathsf W_n$ be the bijection $e^n_X(a,c)_i=e_X(a_i,c_i)$.
More generally, for finite sets $V$, $T_1$, $T_2$, a bijection $e\colon T_1\times T_2\to V$ and a matrix
$\sigma$ on $V$, the marginal of $\sigma$ along $e$ is the matrix $M_e(\sigma)$ on $T_1$ with
$M_e(\sigma)(a,a')=\sum_{c\in T_2}\sigma(e(a,c),e(a',c))$, and for $u\in\mathbb C^{T_1}$, $w\in\mathbb C^{T_2}$
the vector $u\otimes_ew\in\mathbb C^V$ is $(u\otimes_ew)(e(a,c))=u(a)w(c)$. For a matrix $\sigma$ on
$\mathsf W_n$ its marginal on $X$ is $\sigma_X=M_{e^n_X}(\sigma)$, a matrix on $\mathsf P_n$; so $\sigma_{AB}$
is the partial trace over the parties $C,D$ and $\sigma_{AC}$ the partial trace over $B,D$.
% Lean: Statements.Word, Statements.Pair, Statements.cutAB, Statements.cutAC, Statements.cubeRoot, Statements.state, Statements.rate, Statements.marginal, Statements.statePow (B0031/Statements/Main.lean), eAB, eAC, cutEquiv (B0031/Data.lean), margOf, tensorOf (B0031/PSD.lean), marginal_cutAB, marginal_cutAC (B0031/Bounds.lean)

The purity tests on a matrix $\sigma$ on $\mathsf W_n$ are
$\operatorname{Re}\operatorname{Tr}(\sigma_{AB}\sigma_{AB})\le e^{-nR}$ and
$\operatorname{Re}\operatorname{Tr}(\sigma_{AC}\sigma_{AC})\le e^{-nR}$, and the operator tests require
$e^{-nR}I-\sigma_{AB}$ and $e^{-nR}I-\sigma_{AC}$ to be positive semidefinite. For positive semidefinite
$\sigma$ these traces are real (\cref{sec:psd}); the real parts are written to match the formal
statements. In these terms \cref{thm:main} states that every positive semidefinite $\sigma$ on
$\mathsf W_n$ with $\operatorname{Re}\operatorname{Tr}\sigma\le1$ that passes the purity tests or the
operator tests has $\langle\Omega_n,\sigma\Omega_n\rangle$ real and
$0\le\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-n/2000000}$. The number $h$ is the von Neumann entropy
of the $AB$ and of the $AC$ marginal of $\Omega\Omega^*$ (\cref{rem:spectra}(d)).

\subsection{Positive semidefinite matrices and marginals}\label{sec:psd}

Let $V$, $T_1$, $T_2$ be finite sets, $e\colon T_1\times T_2\to V$ a bijection, $\sigma$ a positive
semidefinite matrix on $V$ and $x,y\in\mathbb C^V$. The spectral theorem gives a matrix $G$ with
$\sigma=G^*G$, so $\langle x,\sigma y\rangle=\langle Gx,Gy\rangle$ and $\operatorname{Tr}\sigma=\sum_{k,v}|G(k,v)|^2$.
Hence $\langle x,\sigma x\rangle$ and $\operatorname{Tr}\sigma$ are real and $\ge0$, and the Cauchy--Schwarz
inequality, once for $\langle Gx,Gy\rangle$ and once for each entry of $Gy$, gives
\begin{equation}\label{eq:cs}
|\langle x,\sigma y\rangle|\le\sqrt{\operatorname{Re}\langle x,\sigma x\rangle}\sqrt{\operatorname{Re}\langle y,\sigma y\rangle},
\qquad\operatorname{Re}\langle y,\sigma y\rangle\le\operatorname{Re}\operatorname{Tr}\sigma\cdot\operatorname{Re}\langle y,y\rangle .
\end{equation}
The marginal $M=M_e(\sigma)$ is $H^*H$ with $H((k,c),a)=G(k,e(a,c))$, so it is positive semidefinite;
$\operatorname{Tr}M_e(\sigma)=\operatorname{Tr}\sigma$ for every matrix $\sigma$, since $e$ is a bijection; and
for $u\in\mathbb C^{T_1}$ and $w\in\mathbb C^{T_2}$ with $\langle w,w\rangle=1$ the Cauchy--Schwarz inequality
in the variable $c$ gives $|(G(u\otimes_ew))(k)|^2\le\sum_c|(Hu)(k,c)|^2$, hence
\begin{equation}\label{eq:margtest}
\operatorname{Re}\langle u\otimes_ew,\sigma(u\otimes_ew)\rangle\le\operatorname{Re}\langle u,Mu\rangle .
\end{equation}
For a matrix $N$ on a finite set $T$: if $N$ is Hermitian, then
$\operatorname{Re}\operatorname{Tr}(NN)=\sum_{a,a'}|N(a,a')|^2$; for every family $(b_J)$ in $\mathbb C^T$
with $\langle b_J,b_K\rangle=1$ for $J=K$ and $0$ otherwise, Bessel's inequality applied to the rows
of $N$ and the Cauchy--Schwarz inequality give $\sum_J|\langle b_J,Nb_J\rangle|^2\le\sum_{a,a'}|N(a,a')|^2$;
and if $N$ and $lI-N$ are positive semidefinite for a real $l$, then, writing $N=G^*G$,
$l\operatorname{Tr}N-\operatorname{Tr}(NN)=\operatorname{Tr}(G(lI-N)G^*)\ge0$, that is,
\begin{equation}\label{eq:purity}
\operatorname{Re}\operatorname{Tr}(NN)\le l\operatorname{Re}\operatorname{Tr}N .
\end{equation}
With $N=\sigma_X$ and $\operatorname{Re}\operatorname{Tr}\sigma\le1$, \eqref{eq:purity} shows that a
positive semidefinite $\sigma$ on $\mathsf W_n$ that passes the operator tests passes the purity tests.
% Lean: quad_real, trace_real, psd_cauchy_schwarz, quad_le_trace, margOf_posSemidef, trace_margOf, quad_tensor_le, purity_eq, sum_diag_sq_le, purity_le (B0031/PSD.lean), purity_le_bound (private), no_simultaneous_smoothing (B0031/Main.lean), lem_marg_psd, lem_marg_trace, lem_purity (P0009/Theorems.lean)

\subsection{Distances and smooth min-entropies}

The parties form a finite set $\Lambda$, possibly empty, party $i$ has a finite set $X_i$, possibly
empty, and $\mathcal H_Q=\mathbb C^{X_Q}$ with $X_Q=\prod_{i\in Q}X_i$ for $Q\subseteq\Lambda$, with the
conventions for the empty product and the zero space recorded before \cref{thm:all}. An operator on
$\mathbb C^Y$, $Y$ finite, is identified with its matrix on $Y$. For $S\subseteq\Lambda$, $u\in X_S$ and
$v\in X_{\Lambda\setminus S}$, $u\sqcup v\in X_\Lambda$ agrees with $u$ on $S$ and with $v$ off $S$, and the
marginal of a matrix $M$ on $X_\Lambda$ on $S$ is the matrix $M_S$ on $X_S$ with
$M_S(u,u')=\sum_{v\in X_{\Lambda\setminus S}}M(u\sqcup v,u'\sqcup v)$, the partial trace over the parties
outside $S$; $M_\Lambda=M$, and $M_\emptyset$ is the $1\times1$ matrix $\operatorname{Tr}M$. For a Hermitian
matrix $M$ on $Y$ we fix a unitary $U$ and real $x_k$ with $M=U\operatorname{diag}(x)U^*$, and for
$f\colon\mathbb R\to\mathbb R$ we put $f(M)=U\operatorname{diag}(f(x_k))U^*$; in particular $\sqrt M$ for positive
semidefinite $M$, $M_+=f(M)$ for $f(x)=x_+=\max\{x,0\}$, and $M_-=M_+-M$. Traces of Hermitian matrices
are real and are written without real parts.

\begin{definition}[states, distances and smooth min-entropies]\label{def:smooth}
Let $Y$ be a finite set and $\mathcal H=\mathbb C^Y$.
\begin{enumerate}[label=(\alph*)]
\item The set of subnormalised states is
$\mathcal S_\le(\mathcal H)=\{\rho:\rho\text{ positive semidefinite},\ \operatorname{Tr}\rho\le1\}$, and
$\rho$ is normalised if $\operatorname{Tr}\rho=1$. A pure state is a matrix $\psi\psi^*$ with
$\psi\in\mathcal H$ and $\|\psi\|\le1$.
\item The trace norm of a rectangular matrix $Z$ is $\|Z\|_1=\operatorname{Tr}\sqrt{Z^*Z}$. For
$\rho,\sigma\in\mathcal S_\le(\mathcal H)$ the trace distance, the generalised fidelity and the purified
distance are
\begin{gather*}
\Delta(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1+\tfrac12|\operatorname{Tr}\rho-\operatorname{Tr}\sigma|,\\
F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1+\sqrt{(1-\operatorname{Tr}\rho)(1-\operatorname{Tr}\sigma)},\qquad
P(\rho,\sigma)=\sqrt{1-F(\rho,\sigma)^2}.
\end{gather*}
\item For a Hermitian matrix $M$ on $Y$, $\lambda_{\max}(M)$ is its largest eigenvalue if $Y$ is
nonempty and $0$ if $Y$ is empty, and $H_{\min}(M)=-\log\lambda_{\max}(M)$ if $\lambda_{\max}(M)>0$
and $H_{\min}(M)=+\infty$ otherwise. For $\rho\in\mathcal S_\le(\mathcal H)$, a real $\varepsilon$ and
$X\in\{\Delta,P\}$, the ball is $\mathcal B^X_\varepsilon(\rho)=\{\tau\in\mathcal S_\le(\mathcal H):X(\rho,\tau)\le\varepsilon\}$,
the smooth min-entropy is the supremum in the extended real line
$H^{\varepsilon,X}_{\min}(\rho)=\sup_{\tau\in\mathcal B^X_\varepsilon(\rho)}H_{\min}(\tau)$,
$H^\varepsilon_{\min}=H^{\varepsilon,P}_{\min}$, and $H^{\varepsilon,1}_{\min}(\rho)$ is the supremum of
$H_{\min}(\tau)$ over the normalised $\tau\in\mathcal B^P_\varepsilon(\rho)$.
\item For $\rho\in\mathcal S_\le(\mathcal H_\Lambda)$ and $S\subseteq\Lambda$,
$H_{\min}(S)_\rho=H_{\min}(\rho_S)$, $H^{\varepsilon,X}_{\min}(S)_\rho=H^{\varepsilon,X}_{\min}(\rho_S)$ and
$H^{\varepsilon,1}_{\min}(S)_\rho=H^{\varepsilon,1}_{\min}(\rho_S)$; the ball is the ball around the marginal of
the given state.
\item For a Hermitian matrix $M$ with eigenvalues $\mu_j$, counted with multiplicity,
$H(M)=\sum_j\eta(\mu_j)$, where $\eta(0)=0$ and $\eta(x)=-x\log|x|$ otherwise; for a state this is its
von Neumann entropy. For $T\subseteq\Lambda$, $S(T)_\rho=H(\rho_T)/\log2$ is the entropy of $\rho_T$ in bits.
\item For $n\in\mathbb N$ and a matrix $\rho$ on $X_\Lambda$, $\rho^{\otimes n}$ is the matrix on
$\prod_{i\in\Lambda}X_i^{[n]}$, in which party $i$ holds the $n$ copies $X_i^{[n]}$ of $X_i$, with
$\rho^{\otimes n}(x,y)=\prod_{k\in[n]}\rho\bigl((x_i(k))_{i\in\Lambda},(y_i(k))_{i\in\Lambda}\bigr)$.
\end{enumerate}
\end{definition}
% Lean: Statements.Subnormalised, Statements.traceNorm, Statements.fidelity, Statements.purifiedDistance, Statements.traceDistance, Statements.lamMax, Statements.minEntropy, Statements.smoothMinEntropy, Statements.smoothMinEntropyTrace, Statements.entropyOf, Statements.Cfg, Statements.CfgIn, Statements.CfgOut, Statements.join, Statements.marginal, Statements.tensorPow (B0098/Statements/Main.lean), smoothMinEntropyNormalised (B0098/Basic.lean)

The letter $F$ denotes the generalised fidelity from here on; it is unrelated to the function
$F_\sigma$ of \cref{sec:copies}. Tomamichel, Colbeck and Renner show that $F(\rho,\sigma)$ is the
fidelity of the normalised states $\rho\oplus(1-\operatorname{Tr}\rho)$ and
$\sigma\oplus(1-\operatorname{Tr}\sigma)$ \cite[Lemma~3]{tomamichel2010}. Drescher and Fawzi write $D$ for
$\Delta$, and the ball conventions of their paper and of Drescher's report are recalled before
\cref{thm:all}. The
smoothing lemma \cite[Lemma~IV.1]{drescher2013a} writes $2^{-H_{\min}}$, so its logarithm has base $2$;
by \cref{lem:domin}(c) the comparison of a min-entropy with a smooth target is the same in every base
$b>1$.

For positive semidefinite $R$, $S$ on a finite set $T$ we also write
$f(R,S)=\operatorname{Tr}\sqrt{\sqrt R\,S\sqrt R}$, $F(R,S)=f(R,S)+\sqrt{(1-\operatorname{Tr}R)(1-\operatorname{Tr}S)}$
and $P(R,S)=\sqrt{1-F(R,S)^2}$; by \cref{lem:spec}(l), $f(R,S)=\|\sqrt R\sqrt S\|_1$, so for $R,S\in\mathcal S_\le$
these are the quantities of \cref{def:smooth}(b), and $F(R,S)=f(R,S)$ if $\operatorname{Tr}R=1$. The
Frobenius norm of a rectangular matrix $A$ is $\|A\|_F=(\sum_{s,t}|A(s,t)|^2)^{1/2}$, and a contraction
is a matrix $C$ with $C^*C\le I$.

\begin{lemma}[standard matrix facts]\label{lem:spec}
Let $Y$, $Y'$, $T$, $K$, $D$ be finite sets, $M$ a Hermitian matrix on $Y$ with eigenvalues $x_k$, and
$f,g\colon\mathbb R\to\mathbb R$. Let $\theta_+(x)=1$ for $x>0$ and $\theta_+(x)=0$ otherwise. Matrices $A$, $B$, $C$,
$X$, $Z$ below are rectangular of sizes for which the products are defined.
\begin{enumerate}[label=(\alph*)]
\item $f(M)=p(M)$ for every real polynomial $p$ with $p(x_k)=f(x_k)$ for all $k$, and such $p$ exist.
$f(M)$ is Hermitian, $f(M)g(M)=(fg)(M)$, $(f-g)(M)=f(M)-g(M)$, $\operatorname{Tr}f(M)=\sum_kf(x_k)$, and
$f(M)$ is positive semidefinite if and only if $f(x_k)\ge0$ for every $k$. If $M$ is positive
semidefinite, then $\sqrt M$ is positive semidefinite and $\sqrt M\sqrt M=M$.
\item If $V$ has rows indexed by $Y$, $V^*V=I$, $d\in\mathbb R^K$, $f(0)=0$ and $V\operatorname{diag}(d)V^*$ is
Hermitian, then $f(V\operatorname{diag}(d)V^*)=V\operatorname{diag}(f(d_k))V^*$.
\item If $f(0)=0$, then $\sum_kf(\lambda_k(AA^*))=\sum_kf(\lambda_k(A^*A))$, over the eigenvalues counted
with multiplicity.
\item If $A$ has rows indexed by $Y$, $N=AA^*$, $g(x)=x^{-1/2}$ for $x>0$ and $g(x)=0$ otherwise, and
$G=g(N)A$, then $\sqrt NG=A$ and $GG^*\le I$.
\item $|\operatorname{Tr}(AB)|\le\|A\|_F\|B\|_F$. If $C^*C\le I$, then $\|CA\|_F\le\|A\|_F$ and $CC^*\le I$;
if $CC^*\le I$, then $\|AC\|_F\le\|A\|_F$. For positive semidefinite $A$, $B$ on one set,
$\operatorname{Re}\operatorname{Tr}(AB)\ge0$, and if $I-A$ and $B$ are positive semidefinite, then
$\operatorname{Re}\operatorname{Tr}(AB)\le\operatorname{Tr}B$.
\item There is $W$ with $WW^*\le I$, $W^*\sqrt{X^*X}=X$ and $\operatorname{Tr}(XW)=\|X\|_1$. For every $V$
with $VV^*\le I$, $|\operatorname{Tr}(XV)|\le\|X\|_1$; and $\|X+Z\|_1\le\|X\|_1+\|Z\|_1$ for $X$, $Z$ of
the same size.
\item $\|M\|_1=\sum_k|x_k|$, and if $0\le Q\le I$, then $\operatorname{Re}\operatorname{Tr}(QM)\le\sum_k(x_k)_+=\operatorname{Tr}M_+$,
with equality for $Q=\theta_+(M)$.
\item For $A,B\in\mathcal S_\le(\mathbb C^Y)$, $\Delta(A,B)=\max\{\operatorname{Tr}(A-B)_+,\operatorname{Tr}(A-B)_-\}$.
\item Let $A$, $B$ be positive semidefinite on $Y$ and $A_1$, $B_1$ matrices with rows indexed by $Y$ and
columns by $K$, with $A_1A_1^*=A$ and $B_1B_1^*=B$. Then $|\operatorname{Tr}(A_1^*B_1)|\le\|\sqrt A\sqrt B\|_1$,
and there are such $A_1$, $B_1$ with $K=Y\sqcup Y$, $A_1=[\sqrt A,0]$ and
$\operatorname{Tr}(A_1^*B_1)=\|\sqrt A\sqrt B\|_1$.
\item For $A,B\in\mathcal S_\le(\mathbb C^Y)$, $0\le F(A,B)\le1$,
\begin{equation}\label{eq:DP}
\Delta(A,B)\le P(A,B)\le\sqrt{2\Delta(A,B)}
\end{equation}
and
\begin{equation}\label{eq:DF}
1-F(A,B)\le\Delta(A,B).
\end{equation}
\item Let $(K_m)_{m\in\mathcal M}$ be a finite family of matrices with rows indexed by $Y'$ and columns by
$Y$ with $\sum_mK_m^*K_m\le I$, and $\mathcal E(A)=\sum_mK_mAK_m^*$. For $A,B\in\mathcal S_\le(\mathbb C^Y)$,
$\mathcal E(A)\in\mathcal S_\le(\mathbb C^{Y'})$, $F(A,B)\le F(\mathcal E(A),\mathcal E(B))$ and
\begin{equation}\label{eq:mono}
\Delta(\mathcal E(A),\mathcal E(B))\le\Delta(A,B),\qquad P(\mathcal E(A),\mathcal E(B))\le P(A,B).
\end{equation}
The two inequalities \eqref{eq:mono} hold for every complex linear map $\mathcal E$ from the matrices
on $Y$ to the matrices on $Y'$ that is completely positive (for every $k\in\mathbb N$ it maps positive
semidefinite block matrices $(Z_{pq})_{p,q\in[k]}$ to positive semidefinite block matrices
$(\mathcal E(Z_{pq}))_{p,q}$) and satisfies $\operatorname{Re}\operatorname{Tr}\mathcal E(Z)\le\operatorname{Tr}Z$ for every
positive semidefinite $Z$.
\item For positive semidefinite $R$, $S$ on $T$, $f(R,S)\ge0$ and $f(R,S)=\operatorname{Tr}\sqrt{\sqrt S\,R\sqrt S}$.
\item If $A$ and $B$ have rows indexed by $T$ and columns by $K$, $AA^*=R$ and $BB^*=S$, then
$|\operatorname{Tr}A^*B|\le f(R,S)$.
\item For every matrix $N$ with rows indexed by $T$ and columns by $D$ there is a matrix $V$ of the
same shape with $(\sqrt SV)(\sqrt SV)^*\le S$ and $\operatorname{Tr}(N^*\sqrt SV)=f(NN^*,S)$.
\item $f(R,S)^2\le\operatorname{Tr}R\operatorname{Tr}S$ and $\operatorname{Tr}R\le f(R,R)$.
\item If $R\le S$, then $\sqrt R\le\sqrt S$.
\end{enumerate}
\end{lemma}
% Lean: cfc_eq_conj, exists_polynomial_eval_eq, cfc_eq_aeval, isHermitian_cfc, cfc_mul_cfc, cfc_sub, trace_cfc, posSemidef_cfc, pseudoInverseSqrt, sum_eigenvalues_mul_conjTranspose (B0098/Matrix/Functional.lean), nonneg_of_posSemidef_cfc (B0098/Matrix/Smoothing.lean), posSemidef_cfc_sqrt, cfc_sqrt_mul_self, factor_through_sqrt (B0098/Matrix/Support.lean), cfc_isometry (B0098/Matrix/Isometry.lean), sqrt_eq_cfc, re_trace_mul_nonneg, re_trace_mul_le, exists_polar, norm_trace_mul_le_traceNorm, traceNorm_add_le, traceNorm_of_isHermitian, re_trace_mul_le_sum_max, sum_max_eq_re_trace, traceDistance_eq_max (B0098/Matrix/TraceNorm.lean), frobeniusNorm, norm_trace_mul_le, frobeniusNorm_mul_le_left, frobeniusNorm_mul_le_right (B0098/Matrix/Frobenius.lean), posSemidef_one_sub_mul_conjTranspose_of_contraction (B0098/Matrix/Conjugation.lean), norm_trace_le_traceNorm_sqrt, exists_trace_eq_traceNorm, kraus_monotonicity, subnormalised_kraus (B0098/Matrix/Kraus.lean), fidelity_le_sqrt, fidelity_nonneg, fidelity_le_one (B0098/Matrix/Fidelity.lean), re_trace_sub_sqrt_sq_le, distance_comparison, fidelity_bounds (B0098/Matrix/Distance.lean), exists_kraus, cp_monotonicity (B0098/Matrix/Choi.lean), exists_trace_eq_traceNorm_fromCols (B0098/Matrix/Attained.lean), FidelityBounds, DistanceComparison, KrausMonotonicity, CPMonotonicity, ampliationMap (B0098/Basic.lean), fidelity_nonneg, fidelity_eq_swap, norm_trace_le_fidelity, exists_trace_eq_fidelity, fidelity_sq_le, trace_le_fidelity_self (B0085/Fidelity.lean), posSemidef_cfc_sqrt_sub (B0085/Matrix/Monotone.lean)

\begin{proof}
(a) Lagrange interpolation gives $p$; since $M^j=U\operatorname{diag}(x_k^j)U^*$, $p(M)=f(M)$, and the
other claims follow from $U^*U=UU^*=I$ and $\langle u,f(M)u\rangle=\sum_kf(x_k)|(U^*u)(k)|^2$.
(b), (c) Take a polynomial $p=Xq$ that agrees with $f$ at $0$ and on all eigenvalues involved. Then
$(VDV^*)^j=VD^jV^*$ for $j\ge1$ gives (b), and $(AA^*)^jA=A(A^*A)^j$ gives
$\operatorname{Tr}p(AA^*)=\operatorname{Tr}(A^*A\,q(A^*A))=\operatorname{Tr}p(A^*A)$, which is (c) by (a).
(d) With $E=\theta_+(N)$, (a) gives $\sqrt Ng(N)=E=g(N)Ng(N)$; since $(I-E)N(I-E)=0$, the rows of $(I-E)A$
vanish, so $EA=A$, $\sqrt NG=A$ and $GG^*=E\le I$.
(e) The first inequality is the Cauchy--Schwarz inequality for $\sum_{s,t}A(s,t)B(t,s)$. If $C^*C\le I$,
then $\|A\|_F^2-\|CA\|_F^2=\operatorname{Tr}(A^*(I-C^*C)A)\ge0$, and $CC^*-(CC^*)^2=C(I-C^*C)C^*\ge0$ bounds the
eigenvalues of $CC^*$ by $1$; the right multiplication is the left one for the adjoints. For positive
semidefinite $A$, $B$, $\operatorname{Tr}(AB)=\operatorname{Tr}(\sqrt AB\sqrt A)\ge0$, and this applied to $I-A$ and
$B$ gives the last claim.
(f) With $D=\sqrt{X^*X}$, (d) for $X^*$ gives $W=g(X^*X)X^*$ with $DW=X^*$ and $WW^*=\theta_+(X^*X)$, so
$\operatorname{Tr}(XW)=\operatorname{Tr}(DWW^*)=\operatorname{Tr}D$. For $VV^*\le I$, (e) gives
$|\operatorname{Tr}(XV)|=|\operatorname{Tr}((W^*\sqrt D)(\sqrt DV))|\le\|\sqrt D\|_F^2=\|X\|_1$, and the triangle
inequality follows with $W$ chosen for $X+Z$.
(g), (h) In an eigenbasis of $M$, $\sqrt{M^*M}=U\operatorname{diag}(|x_k|)U^*$ and
$\operatorname{Tr}(QM)=\sum_kx_k\langle U\delta_k,QU\delta_k\rangle$ with weights in $[0,1]$. For (h) apply (g)
to $A-B$: $\|A-B\|_1=\operatorname{Tr}(A-B)_++\operatorname{Tr}(A-B)_-$ and $\operatorname{Tr}(A-B)$ is their
difference.
(i) By (d), $A_1=\sqrt AG$ and $B_1=\sqrt BH$ with $GG^*\le I$ and $HH^*\le I$, so
$\operatorname{Tr}(A_1^*B_1)=\operatorname{Tr}(\sqrt A\sqrt B\,HG^*)$ and (e), (f) apply. For the equality
take $W$ of (f) for $\sqrt A\sqrt B$ and $B_1=[\sqrt BW,\ (\sqrt B(I-WW^*)\sqrt B)^{1/2}]$.
(j) Let $a=\operatorname{Tr}A$, $b=\operatorname{Tr}B$, $Q$ a projection, $p=\operatorname{Tr}(QA)$ and
$q=\operatorname{Tr}(QB)$. Splitting $\operatorname{Tr}(A_1^*B_1)$ of (i) along $Q$ and $I-Q$ and using (e),
the Cauchy--Schwarz inequality in $\mathbb R^2$ gives $F(A,B)\le\sqrt{pq}+\sqrt{(1-p)(1-q)}\le\sqrt{1-(p-q)^2}$.
With $Q=0$ this is $F\le1$, and with $Q=\theta_+(\pm(A-B))$ and (h) it is $F^2\le1-\Delta^2$, the first
inequality of \eqref{eq:DP}. For \eqref{eq:DF} let $u=\sqrt A$, $v=\sqrt B$ and $J=\theta_+(u-v)-\theta_+(v-u)$; then
$\operatorname{Tr}(J(A-B))=\operatorname{Tr}(|u-v|(u+v))\ge\operatorname{Tr}(u-v)^2=a+b-2\operatorname{Re}\operatorname{Tr}(uv)$
by (e), and $\operatorname{Tr}(J(A-B))\le\|A-B\|_1$, $\operatorname{Re}\operatorname{Tr}(uv)\le\|uv\|_1$ by (f) and
$\sqrt{(1-a)(1-b)}\ge1-\max\{a,b\}$ give $F\ge1-\Delta$. Finally $P^2=(1-F)(1+F)\le2\Delta$.
(k) For $\Delta$, with $D=A-B$ and $Q=\theta_+(\mathcal E(D))$, (g) gives
$\operatorname{Tr}\mathcal E(D)_+=\operatorname{Tr}(Q'D)\le\operatorname{Tr}D_+$ for $Q'=\sum_mK_m^*QK_m\in[0,I]$, and
likewise for $D_-$. For $F$, the blocks $K_mA_1$ and $K_mB_1$ of the factors of (i) factor $\mathcal E(A)$ and
$\mathcal E(B)$; with $G=\sum_mK_m^*K_m$ the loss $\operatorname{Re}\operatorname{Tr}(A_1^*(I-G)B_1)$ is at most
$\sqrt{(a-a')(b-b')}$ by (e), $a'=\operatorname{Tr}\mathcal E(A)$, $b'=\operatorname{Tr}\mathcal E(B)$, and the
Cauchy--Schwarz inequality in $\mathbb R^2$ absorbs it into the second term of $F$. A completely positive
$\mathcal E$ with $\operatorname{Re}\operatorname{Tr}\mathcal E(Z)\le\operatorname{Tr}Z$ has such $K_m$, read off a
factorisation of the positive semidefinite matrix $(\mathcal E(\delta_p\delta_q^*))_{p,q\in Y}$.
(l) is (c) for $\sqrt R\sqrt S$ and the square root; (m) is (i) with (l); (n) takes $V=H^{-1/2}X^*$ for
$X=N^*\sqrt S$ and $H=X^*X$, as in (d); (o) is (n) with $N=\sqrt R$ and (e), and (m) with $A=B=\sqrt R$.
(p) If $(\sqrt S-\sqrt R)v=\lambda v$ with $\|v\|=1$ and $\lambda<0$, then
$0\le\langle v,(S-R)v\rangle=\lambda\langle v,(\sqrt S+\sqrt R)v\rangle$ forces $\sqrt Sv=\sqrt Rv=0$, which
contradicts $\lambda\ne0$.
\end{proof}

The inequalities \eqref{eq:DP} are equation~(1) of \cite[Section~II.B]{drescher2013a}, and \eqref{eq:mono}
is their equation~(2), contractivity under trace non-increasing completely positive maps; see also
\cite[Lemmas~6 and~7]{tomamichel2010}. For a finite set $T$ we write $\mathcal S_\le(T)$ for
$\mathcal S_\le(\mathbb C^T)$.

\begin{definition}[conditional min-entropies and smoothing]\label{def:condent}
Let $E$ and $X$ be finite sets. For a matrix $\mu$ on $E$, $\mu\otimes I_X$ is the matrix on $E\times X$
with $(\mu\otimes I_X)((e,x),(e',x'))=\mu(e,e')$ if $x=x'$ and $0$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item For a matrix $M$ on $E\times X$, the set of feasible levels is
\[
\mathcal L(M)=\bigl\{\ell\in\mathbb R:\ e^{-\ell}\,\mu\otimes I_X-M\text{ is positive semidefinite for
some }\mu\in\mathcal S_\le(E)\bigr\},
\]
and the conditional min-entropy is $H_{\min}(X|E)_M=\sup\mathcal L(M)$, the supremum in the extended
reals $[-\infty,+\infty]$, with $\sup\varnothing=-\infty$.
\item Let $b\in\{\le,1\}$, $\varepsilon\in\mathbb R$ and $M$ a positive semidefinite matrix on
$E\times X$. The ball $\mathcal B^{P,b}_\varepsilon(M)$ is the set of positive semidefinite matrices $N$
on $E\times X$ with $P(M,N)\le\varepsilon$ and $\operatorname{Tr}N\le1$ if $b={\le}$, $\operatorname{Tr}N=1$
if $b=1$. The smooth conditional min-entropy is
\[
H^{\varepsilon,b}_{\min}(X|E)_M=\sup\bigl\{H_{\min}(X|E)_N:N\in\mathcal B^{P,b}_\varepsilon(M)\bigr\},
\]
the supremum in the extended reals. We put $a_\le=0$ and $a_1=\log2$.
\item Let $\Lambda$ be a finite set, $d\colon\Lambda\to\mathbb N$ and $d_E\in\mathbb N$. For
$S\subseteq\Lambda$ let $\mathsf C_S$ be the set of maps $u$ on $S$ with $u(i)\in[d_i]$ for every
$i\in S$ (a single element if $S=\varnothing$), and for $u\in\mathsf C_S$ and $v\in\mathsf C_{\Lambda\setminus S}$
let $u\sqcup v\in\mathsf C_\Lambda$ agree with $u$ on $S$ and with $v$ off $S$. For a matrix $K$ on
$[d_E]\times\mathsf C_\Lambda$, its marginal $K_{EA_S}$ is the matrix on $[d_E]\times\mathsf C_S$ with
\[
K_{EA_S}\bigl((e,u),(e',u')\bigr)=\sum_{v\in\mathsf C_{\Lambda\setminus S}}K\bigl((e,u\sqcup v),(e',u'\sqcup v)\bigr),
\]
and $H_{\min}(A_S|E)_K=H_{\min}(\mathsf C_S|[d_E])_{K_{EA_S}}$ and, when $K_{EA_S}$ is positive semidefinite,
$H^{\varepsilon,b}_{\min}(A_S|E)_K=H^{\varepsilon,b}_{\min}(\mathsf C_S|[d_E])_{K_{EA_S}}$.
\item Let $n\in\mathbb N$ and $\mathsf B_n$ the set of maps $[n]\to\{0,1\}$. For
$a,b,c,d\in\mathsf B_n$ the word sequence $w(a,b,c,d)\in\mathsf W_n$ has the word $a_ib_ic_id_i$ in
copy $i$. Let $M_n$ be the matrix with rows indexed by $\mathsf B_n^3$ and columns by $\mathsf B_n$,
$M_n((a,b,c),d)=\Omega_n(w(a,b,c,d))$, and $\tau_n=M_nM_n^*$, the matrix on $\mathsf B_n^3$ with
\[
\tau_n\bigl((a,b,c),(a',b',c')\bigr)=\sum_{d\in\mathsf B_n}\Omega_n(w(a,b,c,d))\,\overline{\Omega_n(w(a',b',c',d))}.
\]
For a matrix $\sigma$ on $\mathsf B_n^3$ its marginals on $A^nB^n$ and on $A^nC^n$ are the matrices on
$\mathsf B_n\times\mathsf B_n$
\begin{gather*}
\sigma_{A^nB^n}\bigl((a,b),(a',b')\bigr)=\sum_{c\in\mathsf B_n}\sigma\bigl((a,b,c),(a',b',c)\bigr),\\
\sigma_{A^nC^n}\bigl((a,c),(a',c')\bigr)=\sum_{b\in\mathsf B_n}\sigma\bigl((a,b,c),(a',b,c')\bigr),
\end{gather*}
and with $E=X=\mathsf B_n$ we write $H_{\min}(B^n|A^n)_\sigma=H_{\min}(X|E)_{\sigma_{A^nB^n}}$,
$H_{\min}(C^n|A^n)_\sigma=H_{\min}(X|E)_{\sigma_{A^nC^n}}$, and likewise for the smooth values when the marginal is positive semidefinite.
\end{enumerate}
\end{definition}
% Lean: Statements.fidelity, Statements.purifiedDistance, Statements.condMinEntropy, Statements.SmoothingBall, Statements.smoothMinEntropy, Statements.Idx, Statements.IdxIn, Statements.IdxOut, Statements.join, Statements.marginalOn, Statements.Bits, Statements.BitTriple, Statements.word, Statements.rhoPow, Statements.marginalAB, Statements.marginalAC (B0085/Statements/Main.lean), minEntropyFeasible, condMinEntropy_eq (B0085/Entropy.lean), wordEquiv, stateMatrix, rhoPow_eq (B0085/Extension.lean)

The map $(a,b,c,d)\mapsto w(a,b,c,d)$ is a bijection $\mathsf B_n^4\to\mathsf W_n$; in $\tau_n$ the first,
second and third string label the copies of $A$, $B$ and $C$. In (d), the matrix $M_n$ indexes the
copies of $D$ by its columns. For $a,b\in\mathsf B_n$ let $\pi_n(a,b)\in\mathsf P_n$ be the sequence of
pairs $i\mapsto a_ib_i$; this is a bijection $\mathsf B_n\times\mathsf B_n\to\mathsf P_n$, inverse to
$a\mapsto(a^{(0)},a^{(1)})$ of \cref{sec:cond}. In (c), $\mathcal H_i=\mathbb C^{[d_i]}$,
$E=\mathbb C^{[d_E]}$ and $\mathcal H_S=\mathbb C^{\mathsf C_S}$, which is the notation of the
introduction.
For $b>1$ and a Hermitian $M$ let $H_{\min,b}(M)=-\log_b\lambda_{\max}(M)$ if $\lambda_{\max}(M)>0$ and
$+\infty$ otherwise, and let $H^\varepsilon_{\min,b}$ be the supremum of $H_{\min,b}$ over the $P$-ball, as
in \cref{def:smooth}(c).

\begin{lemma}\label{lem:domin}
Let $Y$ be a finite set, $\mathcal H=\mathbb C^Y$, $\rho\in\mathcal S_\le(\mathcal H)$ and $\varepsilon\in\mathbb R$.
\begin{enumerate}[label=(\alph*)]
\item $H^{\varepsilon,1}_{\min}(\rho)\le H^\varepsilon_{\min}(\rho)\le H^{\varepsilon,\Delta}_{\min}(\rho)$.
\item Let $M$ and $N$ be Hermitian matrices on $Y$ and $x,l\in\mathbb R$. Then $x\le H_{\min}(M)$ if and
only if $\lambda_{\max}(M)\le e^{-x}$. If $Y$ is nonempty, $\lambda_{\max}(M)\le l$ if and only if $lI-M$
is positive semidefinite. If $M$ is positive semidefinite, $H_{\min}(M)\le H_{\min}(N)$ if and only if
$\lambda_{\max}(N)\le\lambda_{\max}(M)$.
\item Let $\sigma$ be Hermitian on $Y$ and $\mathcal B$ a set of positive semidefinite matrices on $Y$.
Then $\sup_{\tau\in\mathcal B}H_{\min}(\tau)\le H_{\min}(\sigma)$ if and only if
$\lambda_{\max}(\sigma)\le\lambda_{\max}(\tau)$ for every $\tau\in\mathcal B$. If $\sigma$ is positive
semidefinite, then $H^\varepsilon_{\min}(\rho)\le H_{\min}(\sigma)$ if and only if for every
$\tau\in\mathcal B^P_\varepsilon(\rho)$ and every $c\in\mathbb R$ with $cI-\tau$ positive semidefinite,
$cI-\sigma$ is positive semidefinite. For every $b>1$, $H^\varepsilon_{\min,b}(\rho)\le H_{\min,b}(\sigma)$
if and only if $H^\varepsilon_{\min}(\rho)\le H_{\min}(\sigma)$.
\item If $\varepsilon\ge0$, there is $\tau\in\mathcal B^P_\varepsilon(\rho)$ with
$H^\varepsilon_{\min}(\rho)=H_{\min}(\tau)$.
\end{enumerate}
\end{lemma}
% Lean: smoothing_ball_inclusion, iSup_minEntropy_le_iff, minEntropy_le_iff, smoothing_operator_form, lamMax_le_iff, lam_max_loewner, base_independence (B0098/Matrix/Smoothing.lean), smoothing_attained (B0098/Matrix/Attained.lean), SmoothingBallInclusion, SmoothingOperatorForm, LamMaxLoewner, BaseIndependence, SmoothingAttained, minEntropyBase, smoothMinEntropyBase (B0098/Basic.lean), le_minEntropy_of_lamMax_le, lamMax_le_of_le_minEntropy (B0098/Classification/Consequences.lean), smoothMinEntropyNormalised_le (P0009Marginal/Corollaries.lean)

\begin{proof}
(a) The normalised members of $\mathcal B^P_\varepsilon(\rho)$ form a subset of it, and
$\mathcal B^P_\varepsilon(\rho)\subseteq\mathcal B^\Delta_\varepsilon(\rho)$ by \eqref{eq:DP}; a supremum over a
subset is not larger.

(b) If $\lambda_{\max}(M)\le0$, both sides of the first equivalence hold. Otherwise
$x\le-\log\lambda_{\max}(M)$ if and only if $\lambda_{\max}(M)\le e^{-x}$. For the second,
$lI-M=U\operatorname{diag}(l-x_k)U^*$ is positive semidefinite if and only if $x_k\le l$ for all $k$
(\cref{lem:spec}(a)), that is, $\lambda_{\max}(M)\le l$ when $Y$ is nonempty. For the third,
$\lambda_{\max}(M)\ge0$; if $\lambda_{\max}(M)=0$, then $H_{\min}(M)=+\infty$ and both sides say
$\lambda_{\max}(N)\le0$, and if $\lambda_{\max}(M)>0$ the claim follows because $-\log$ reverses the order
on $(0,\infty)$ and $H_{\min}(N)=+\infty$ exactly when $\lambda_{\max}(N)\le0$.

(c) The supremum is at most $H_{\min}(\sigma)$ if and only if every term is, which by the third part
of (b) is the first claim. For the second, take $\mathcal B=\mathcal B^P_\varepsilon(\rho)$. If $Y$ is empty,
all matrices on $Y$ are $0$, every $\lambda_{\max}$ is $0$ and every $cI-\sigma$ is positive
semidefinite. If $Y$ is nonempty, $\lambda_{\max}(\sigma)\le\lambda_{\max}(\tau)$ holds if and only if
every $c$ with $cI-\tau\ge0$ has $cI-\sigma\ge0$, by the second part of (b) applied to $\tau$ with
$l=c$ and to $\sigma$, and conversely with $c=\lambda_{\max}(\tau)$. For the base, $-\log_bt=-\log t/\log b$
with $\log b>0$, so for real $s,t$ the comparison of the two values, each $+\infty$ at a nonpositive
argument, is the same in both bases; apply it term by term to the two suprema.

(d) If $Y$ is empty, take $\tau=\rho$. Let $Y$ be nonempty, $A_1=[\sqrt\rho,0]$ with columns indexed by
$Y\sqcup Y$, and let $\mathcal Z$ be the set of matrices $Z$ of the same size with $t(Z)=\operatorname{Tr}ZZ^*\le1$,
$\beta(Z)=\operatorname{Re}\operatorname{Tr}(A_1^*Z)+\sqrt{(1-\operatorname{Tr}\rho)(1-t(Z))}\ge0$ and
$1-\beta(Z)^2\le\varepsilon^2$. By \cref{lem:spec}(i), $\beta(Z)\le F(\rho,ZZ^*)$, so $ZZ^*\in\mathcal B^P_\varepsilon(\rho)$
for $Z\in\mathcal Z$; conversely, for $\tau\in\mathcal B^P_\varepsilon(\rho)$, \cref{lem:spec}(i) gives $B_1$ with $B_1B_1^*=\tau$ and $\operatorname{Tr}(A_1^*B_1)=\|\sqrt\rho\sqrt\tau\|_1$, so $\beta(B_1)=F(\rho,\tau)\ge0$, $1-\beta(B_1)^2=P(\rho,\tau)^2\le\varepsilon^2$ and $B_1\in\mathcal Z$. So $\{ZZ^*:Z\in\mathcal Z\}=\mathcal B^P_\varepsilon(\rho)$, and
$\mathcal Z$ contains $[\sqrt\rho,0]$ because $\varepsilon\ge0$. The set $\mathcal Z$ is closed and bounded, since
$t(Z)\le1$ bounds every entry. Let $l$ be the infimum of $\lambda_{\max}(ZZ^*)$ over $\mathcal Z$. The sets
$\mathcal Z_j=\{Z\in\mathcal Z:(l+\frac1{j+1})I-ZZ^*\ge0\}$, $j\in\mathbb N$, are closed, nonempty by (b) and
decreasing, so by compactness they have a common point $Z$; then $lI-ZZ^*\ge0$, so $\tau=ZZ^*$ has
$\lambda_{\max}(\tau)=l$, and by (c) $H^\varepsilon_{\min}(\rho)=H_{\min}(\tau)$.
\end{proof}

Let $p_0=\frac12$, $p_1=p_2=p_3=\frac16$, and for $n\in\mathbb N$ and $J\in\mathsf J_n$ let
$p_J=\prod_{i\in[n]}p_{J_i}$; all $p_J$ are positive and $\sum_Jp_J=(\frac12+3\cdot\frac16)^n=1$ by the
distributive law. Let $b_n(\theta)=\exp(-2n\theta^2/(\log3)^2)$ and $\rho_n=\Omega_n\Omega_n^*$ on $\mathsf W_n$.

\begin{lemma}\label{lem:trunc}
\begin{enumerate}[label=(\alph*)]
\item For $n\in\mathbb N$ and $\theta\ge0$,
$\sum_{J\in\mathsf J_n:\,p_J>e^{-n(h-\theta)}}p_J\le b_n(\theta)$.
\item Let $Y$, $K$ be finite sets, $U$ a matrix with rows indexed by $Y$ and columns by $K$ with
$U^*U=I$, $\mu\in[0,\infty)^K$ with $\sum_k\mu_k\le1$, $M=U\operatorname{diag}(\mu)U^*$, $c\ge0$ and
$\vartheta=\sum_{k:\,\mu_k>c}\mu_k$. Then there is $\Gamma_0\in\mathcal S_\le(\mathbb C^Y)$ with $cI-\Gamma_0$
positive semidefinite and $\Delta(M,\Gamma_0)\le\vartheta$. If $\varepsilon>0$ and $2\vartheta\le\varepsilon^2$, then every
positive semidefinite $\sigma$ on $Y$ with $H^\varepsilon_{\min}(M)\le H_{\min}(\sigma)$ has $cI-\sigma$ positive
semidefinite. If $\sum_k\mu_k=1$, $\vartheta<1$ and $Y$ is nonempty, there is a positive semidefinite $\Gamma$
on $Y$ with $\operatorname{Tr}\Gamma=1$, $\lambda_{\max}(\Gamma)\le c/(1-\vartheta)$, $P(M,\Gamma)=\sqrt\vartheta$ and
$\Delta(M,\Gamma)=\vartheta$.
\item Let $\varepsilon>0$ and
\begin{equation}\label{eq:n0}
n_0(\varepsilon)=\Bigl\lceil2\cdot10^6(\log3)^2\max\bigl\{2\log(1/\varepsilon),\log2\bigr\}\Bigr\rceil .
\end{equation}
For $n\ge n_0(\varepsilon)$ there is a positive semidefinite $\Gamma$ on $\mathsf P_n$ with
$\operatorname{Tr}\Gamma=1$, $P((\rho_n)_{AB},\Gamma)\le\varepsilon$, $\Delta((\rho_n)_{AB},\Gamma)\le\varepsilon$ and
$\lambda_{\max}(\Gamma)\le e^{-nR}$; and for $X\in\{AB,AC\}$ each of
$H^{\varepsilon,1}_{\min}(X)_{\rho_n}$, $H^\varepsilon_{\min}(X)_{\rho_n}$ and $H^{\varepsilon,\Delta}_{\min}(X)_{\rho_n}$ is at
least $nR$.
\end{enumerate}
\end{lemma}
% Lean: typical_weight (B0098/Classification/Weight.lean), TypicalWeight, threshold, WitnessSmoothEntropy (B0098/Classification/Basic.lean), exists_truncation, posSemidef_smul_one_sub_of_smoothMinEntropy_le (B0098/Matrix/Truncation.lean), exists_normalised_truncation (B0098/Matrix/Isometry.lean), exists_flat_approximant, witness_smooth_entropy, le_threshold (B0098/Classification/Entropy.lean), exists_normalised_truncation_eq (P0009Marginal/Truncation.lean)

\begin{proof}
(a) With $K(J)=|\{i:J_i=0\}|$, $p_J=\exp(-n\log6+K(J)\log3)$ and $\log6=h+\frac12\log3$, so
$p_J>e^{-n(h-\theta)}$ if and only if $K(J)>\frac n2+u$ with $u=n\theta/\log3$. For $n=0$ the unique
product weight is $1$, the strict upper tail is empty, and the inequality reads $0\le1$. For $n>0$ and
$s\ge0$, bounding the indicator by $e^{s(K(J)-n/2-u)}$ and summing by the distributive law gives the tail
bound $e^{-su}\cosh(s/2)^n\le\exp(-su+ns^2/8)$, since $\cosh y\le e^{y^2/2}$; take $s=4u/n$.

(b) Let $d_k=\mu_k$ if $\mu_k\le c$ and $d_k=0$ otherwise, and $\Gamma_0=U\operatorname{diag}(d)U^*$. Then
$cI-\Gamma_0=c(I-UU^*)+U\operatorname{diag}(c-d_k)U^*\ge0$, and $M-\Gamma_0=U\operatorname{diag}(\mu_k-d_k)U^*$ is
positive semidefinite of trace $\vartheta$, so $\Delta(M,\Gamma_0)=\vartheta$ by \cref{lem:spec}(g). If
$2\vartheta\le\varepsilon^2$, then $\Gamma_0\in\mathcal B^P_\varepsilon(M)$ by \eqref{eq:DP}, and \cref{lem:domin}(c) gives
the second claim. Under the hypotheses of the third claim let $\Gamma=\Gamma_0/(1-\vartheta)$. Then
$\lambda_{\max}(\Gamma)\le c/(1-\vartheta)$, and by \cref{lem:spec}(b), since $\mu_kd_k=d_k^2$,
$\sqrt M\sqrt\Gamma=U\operatorname{diag}(d_k/\sqrt{1-\vartheta})U^*$ has trace norm $\sqrt{1-\vartheta}$, so
$F(M,\Gamma)=\sqrt{1-\vartheta}$ and $P(M,\Gamma)=\sqrt\vartheta$. Finally $M-\Gamma=U\operatorname{diag}(e_k)U^*$ with
$e_k=\mu_k$ if $\mu_k>c$ and $e_k=-\mu_k\vartheta/(1-\vartheta)$ otherwise, so $\|M-\Gamma\|_1=2\vartheta$ by
\cref{lem:spec}(b),(g) and $\Delta(M,\Gamma)=\vartheta$.

(c) By \cref{lem:spectral}(d), $(\rho_n)_{AB}=(\rho_n)_{AC}=U_n\operatorname{diag}(p_J)U_n^*$ with $U_n^*U_n=I$, and
$\mathsf P_n$ is nonempty. Let $c=e^{-n(h-1/2000)}$ and $\vartheta=\sum_{p_J>c}p_J$. For $n\ge n_0(\varepsilon)$,
(a) gives $\vartheta\le\min\{\varepsilon^2,\frac12\}$, and the third claim of (b) gives a normalised $\Gamma$ with
$P\le\sqrt\vartheta\le\varepsilon$, hence $\Delta\le\varepsilon$ by \eqref{eq:DP}, and $\lambda_{\max}(\Gamma)\le2c\le e^{-nR}$,
since $n\ge2000\log2$. By \cref{lem:domin}(b), $H_{\min}(\Gamma)\ge nR$, and $\Gamma$ lies in the three balls.
\end{proof}

The conjecture of Drescher and Fawzi smooths the marginal, so (c) is the bound it needs. The
asymptotic equipartition property \cite[Theorem~9]{tomamichel2009} gives lower bounds of the same kind
for all sufficiently large $n$, for the ball of subnormalised states.

\begin{lemma}\label{lem:pure}
Let $Y$ be a finite set, $\psi\in\mathbb C^Y$ with $\|\psi\|=1$, $\rho=\psi\psi^*$, $\sigma\in\mathcal S_\le(\mathbb C^Y)$
and $O=\langle\psi,\sigma\psi\rangle$.
\begin{enumerate}[label=(\alph*)]
\item $F(\rho,\sigma)^2=O$ and $P(\rho,\sigma)^2=1-O$.
\item $\Delta(\rho,\sigma)\ge1-O$.
\item For every positive semidefinite $\Psi$ on $Y$, of any trace,
$\|\Psi-\rho\|_1\ge1-\langle\psi,\Psi\psi\rangle$ and $\|\Psi-\rho\|_1\ge|\operatorname{Tr}\Psi-1|$.
\end{enumerate}
\end{lemma}
% Lean: rank_one_fidelity (B0098/Matrix/RankOne.lean), RankOneFidelity (B0098/Classification/Basic.lean)

\begin{proof}
(a) By \cref{lem:spec}(b), $\sqrt\rho=\rho$, so
$\|\sqrt\rho\sqrt\sigma\|_1=\|\psi(\sqrt\sigma\psi)^*\|_1=\|\sqrt\sigma\psi\|=O^{1/2}$, and the second term of
$F$ vanishes because $\operatorname{Tr}\rho=1$. (b) With $X=\rho-\sigma$ and the self-adjoint unitary
$V=2\rho-I$, \cref{lem:spec}(f) gives $\|\rho-\sigma\|_1\ge\operatorname{Tr}(XV)=2(1-O)-(1-\operatorname{Tr}\sigma)$, and
adding $\frac12(1-\operatorname{Tr}\sigma)$ gives $\Delta\ge1-O$. (c) \Cref{lem:spec}(f) with $X=\rho-\Psi$ and
$V=\rho$, respectively $V=I$.
\end{proof}

Part (a) is the identity for the generalised fidelity with a normalised pure state; see
\cite[Lemma~3]{tomamichel2010} for the formula of the generalised fidelity, and
\cite[Definitions~3.7 and~3.8]{tomamichel2016}, where the generalised fidelity is squared by definition
and the purified distance is the square root of one minus it.

\section{The Higuchi--Sudbery state and two tests}\label{sec:hs}

\subsection{The single copy}\label{sec:single}

Let $\ell=\frac12\log3$, and let $\mathbf t,\mathbf s\in\mathbb Z^{\mathsf W}$ be the integer vectors with
$\mathbf t=2$ at $0011,1100$, $\mathbf t=-1$ at $0101,1010,0110,1001$, $\mathbf s=1$ at $0101,1010$,
$\mathbf s=-1$ at $0110,1001$, both vanishing elsewhere. Put $\mathbf a=\mathbf t/(2\sqrt6)$,
$\mathbf b=\mathbf s/(2\sqrt2)$ and, for $z\in\mathbb C$,
\[
\psi(z)=e^{-\ell z}\,\mathbf a+i\,e^{\ell z}\,\mathbf b\in\mathbb C^{\mathsf W}.
\]
List the elements of $\mathsf P$ as $00,01,10,11$, and let $\chi_0=(0,1,-1,0)$, $\chi_1=(1,0,0,0)$,
$\chi_2=(0,0,0,1)$, $\chi_3=(0,1,1,0)$ in $\mathbb Z^{\mathsf P}$, $u_0=\chi_0/\sqrt2$, $u_1=\chi_1$,
$u_2=\chi_2$, $u_3=\chi_3/\sqrt2$, and $v_0=u_0$, $v_1=u_2$, $v_2=u_1$, $v_3=-u_3$. For $z\in\mathbb C$,
$t\in\mathbb R$ and $0\le q\le1$ let
\[
\lambda_0(z)=\frac{i\,e^{\ell z}}{\sqrt2},\quad\lambda_j(z)=\frac{e^{-\ell z}}{\sqrt6},\quad
\kappa_0(t)=\frac{3e^{-i\ell t}}{2\sqrt6}+\frac{ie^{i\ell t}}{2\sqrt2},\quad
\kappa_j(t)=-\frac{e^{-i\ell t}}{2\sqrt6}+\frac{ie^{i\ell t}}{2\sqrt2}\quad(j=1,2,3),
\]
\[
p(t)=\frac12-\frac{\sqrt3}4\sin(t\log3),\qquad\Phi(q)=q^{2/3}+3\Bigl(\frac{1-q}3\Bigr)^{2/3}.
\]
For $n\in\mathbb N$, $J\in\mathsf J_n$, $x\in\mathsf W_n$ and $a,c\in\mathsf P_n$ let
$\psi_n(z)(x)=\prod_i\psi(z)(x_i)$, $u_J(a)=\prod_iu_{J_i}(a_i)$, $v_J(c)=\prod_iv_{J_i}(c_i)$,
$\lambda_J(z)=\prod_i\lambda_{J_i}(z)$ and $\kappa_J(t)=\prod_i\kappa_{J_i}(t)$, products over $i\in[n]$, and let
$U_n$ be the matrix with rows indexed by $\mathsf P_n$ and the columns $u_J$, $J\in\mathsf J_n$. Products
are expanded by the distributive law
\begin{equation}\label{eq:distr}
\prod_{i\in[n]}\sum_{j\in T}f_i(j)=\sum_{J\colon[n]\to T}\prod_{i\in[n]}f_i(J_i),
\end{equation}
for a finite set $T$ and $f_i\colon T\to\mathbb C$. Applied to the single-copy identities of
\cref{lem:spectral}(a) below, it gives the tensor identities
$\psi_n(z)(e^n_{AB}(a,c))=\sum_J\lambda_J(z)u_J(a)v_J(c)$,
$\psi_n(it)(e^n_{AC}(a,c))=\sum_J\kappa_J(t)u_J(a)v_J(c)$, $\langle u_J,u_K\rangle=1$ for $J=K$ and $0$
otherwise (so $U_n^*U_n=I$), $\langle v_J,v_J\rangle=1$, $\psi_n(0)=\Omega_n$ and
$\operatorname{Re}\langle\psi_n(z),\psi_n(z)\rangle=\cosh(\operatorname{Re}z\log3)^n$.
% Lean: dvecPow, uJ, vJ, lamJ, kapJ (B0031/Data.lean), dvecPow_cutAB, dvecPow_cutAC, uJ_orthonormal, vJ_normalised, dvecPow_zero, re_normSq_dvecPow (B0031/Products.lean)

\begin{lemma}[spectral calculation]\label{lem:spectral}
Let $z\in\mathbb C$, $t,y\in\mathbb R$ and $n\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $\Omega=\mathbf a+i\mathbf b$, so $\psi(0)=\Omega$, and
$\sum_{x\in\mathsf W}|\psi(z)(x)|^2=\cosh(\operatorname{Re}z\,\log3)$. The families $(u_j)$ and $(v_j)$ are
orthonormal, and for all $a,c\in\mathsf P$
\[
\psi(z)(e_{AB}(a,c))=\sum_{j=0}^3\lambda_j(z)\,u_j(a)\,v_j(c),\qquad
\psi(it)(e_{AC}(a,c))=\sum_{j=0}^3\kappa_j(t)\,u_j(a)\,v_j(c).
\]
Moreover $|\lambda_0(z)|=e^{\ell\operatorname{Re}z}/\sqrt2$, $|\lambda_j(z)|=e^{-\ell\operatorname{Re}z}/\sqrt6$,
$|\kappa_0(t)|^2=p(t)$ and $|\kappa_j(t)|^2=(1-p(t))/3$ for $j=1,2,3$.
\item $\bigl(\sum_{J\in\mathsf J_n}|\lambda_J(\tfrac14+iy)|^{4/3}\bigr)^{3/4}=(2\sqrt3)^{n/4}$ and
$\sum_{J\in\mathsf J_n}|\kappa_J(t)|^{4/3}=\Phi(p(t))^n$.
\item $\langle v_J,v_K\rangle=1$ if $J=K$ and $0$ otherwise, for $J,K\in\mathsf J_n$.
\item $(\rho_n)_{AB}=(\rho_n)_{AC}=\sum_{J\in\mathsf J_n}p_Ju_Ju_J^*=U_n\operatorname{diag}(p_J)U_n^*$.
\item $\operatorname{Tr}\rho_n=\|\Omega_n\|^2=1$.
\end{enumerate}
\end{lemma}
% Lean: cst, avec, bvec, dvec, shape, scale, uvec, vvec, lam, kap, pval, phi (B0031/Data.lean), state_eq, dvec_zero, sum_normSq_dvec, uvec_orthonormal, dvec_cutAB, dvec_cutAC, norm_lam, normSq_kap (B0031/SingleCopy.lean), lamJ_rpow_sum, kapJ_rpow_sum (B0031/Products.lean), vvec_orthonormal, marginal_spectra, vJ_orthonormal (B0098/Classification/Spectra.lean), MarginalSpectra, rhoPow, pairMarginal (B0098/Classification/Basic.lean), pairMarginal_rhoPow_eq, witnessBasis, conjTranspose_witnessBasis_mul (B0098/Classification/Decomposition.lean), trace_rhoPow, statePow_unit, pairMarginal_cutAC_eq_cutAB (B0098/Classification/Entropy.lean)

\begin{proof}
(a) Since $\sqrt6=\sqrt2\sqrt3$, $\omega/\sqrt6=-\frac1{2\sqrt6}+\frac i{2\sqrt2}$ and
$\omega^2/\sqrt6=-\frac1{2\sqrt6}-\frac i{2\sqrt2}$, which gives $\Omega=\mathbf a+i\mathbf b$ word by word.
From $\sum\mathbf t^2=12$, $\sum\mathbf s^2=4$ and $\sum\mathbf t\mathbf s=0$ we get $\sum\mathbf a^2=\sum\mathbf b^2=\frac12$
and $\sum\mathbf a\mathbf b=0$, so $\sum_x|\psi(z)(x)|^2=\frac12(e^{-\operatorname{Re}z\log3}+e^{\operatorname{Re}z\log3})$.
The integer Gram matrix of $\chi_0,\dots,\chi_3$ is $\operatorname{diag}(2,1,1,2)$, which gives the
orthonormality of $(u_j)$, and $v_j=\epsilon_ju_{\pi(j)}$ with signs $\epsilon_j$ and the permutation $\pi$
exchanging $1$ and $2$. Since $u_0(a)v_0(c)=\frac12\chi_0(a)\chi_0(c)$, $u_1(a)v_1(c)=\chi_1(a)\chi_2(c)$,
$u_2(a)v_2(c)=\chi_2(a)\chi_1(c)$ and $u_3(a)v_3(c)=-\frac12\chi_3(a)\chi_3(c)$, the two expansions are
equivalent to the integer identities, with $\chi_j\chi_k$ standing for $\chi_j(a)\chi_k(c)$,
\[
\begin{gathered}
\mathbf t(e_{AB}(a,c))=2\chi_1\chi_2+2\chi_2\chi_1-\chi_3\chi_3,\qquad\mathbf s(e_{AB}(a,c))=\chi_0\chi_0,\\
2\mathbf t(e_{AC}(a,c))=3\chi_0\chi_0-2\chi_1\chi_2-2\chi_2\chi_1+\chi_3\chi_3,\qquad
2\mathbf s(e_{AC}(a,c))=\chi_0\chi_0+2\chi_1\chi_2+2\chi_2\chi_1-\chi_3\chi_3 .
\end{gathered}
\]
Both sides vanish unless $(a,c)$ is one of $(00,11)$, $(11,00)$, $(01,01)$, $(01,10)$, $(10,01)$, $(10,10)$,
whose images under $e_{AB}$, and under $e_{AC}$, are the six words of the supports, and at these six
pairs the identities are checked directly. The moduli of $\lambda_j$ follow from $|e^w|=e^{\operatorname{Re}w}$,
and those of $\kappa_j$ from $|\alpha e^{-i\theta}+i\beta e^{i\theta}|^2=\alpha^2+\beta^2-2\alpha\beta\sin2\theta$
for real $\alpha,\beta,\theta$, with $\theta=\ell t$, $\beta=\frac1{2\sqrt2}$ and $\alpha=\frac3{2\sqrt6}$ or
$-\frac1{2\sqrt6}$.

(b) By \eqref{eq:distr}, $\sum_J|\prod_ig(J_i)|^{4/3}=(\sum_j|g(j)|^{4/3})^n$ for $g\colon\{0,\dots,3\}\to\mathbb C$. At
$z=\frac14+iy$, (a) gives $|\lambda_0(z)|=A$ and $|\lambda_j(z)|=B$ for $j\ne0$ with
$A^4=e^{\ell}/4=\frac{\sqrt3}4=27B^4$, so $A^{4/3}=3B^{4/3}$, the sum $S=2A^{4/3}$ has $S^3=2\sqrt3$, and
$(S^n)^{3/4}=(2\sqrt3)^{n/4}$. For $\kappa$, $|\kappa_j(t)|^{4/3}=(|\kappa_j(t)|^2)^{2/3}$ sums to $\Phi(p(t))$ by (a).

(c) By \eqref{eq:distr}, $\langle v_J,v_K\rangle=\prod_i\langle v_{J_i},v_{K_i}\rangle$, and (a) applies.

(d) By the tensor identities at $z=0$ and $t=0$, $\Omega_n(e^n_{AB}(a,c))=\sum_J\lambda_J(0)u_J(a)v_J(c)$ and
$\Omega_n(e^n_{AC}(a,c))=\sum_J\kappa_J(0)u_J(a)v_J(c)$. Summing over $c$ with (c),
$(\rho_n)_{AB}=\sum_J|\lambda_J(0)|^2u_Ju_J^*$ and $(\rho_n)_{AC}=\sum_J|\kappa_J(0)|^2u_Ju_J^*$, and
$|\lambda_j(0)|^2=|\kappa_j(0)|^2=p_j$ by (a), since $p(0)=\frac12$.

(e) $\operatorname{Tr}\rho_n=\|\Omega_n\|^2$, which equals $\operatorname{Tr}(\rho_n)_{AB}=\sum_Jp_J=1$ by (d).
\end{proof}

For a vector $\phi$ we write $\phi\phi^*$ for the matrix $(x,y)\mapsto\phi(x)\overline{\phi(y)}$.

\begin{remark}[the marginals of the family]\label{rem:spectra}
\begin{enumerate}[label=(\alph*)]
\item For every $z\in\mathbb C$,
\[
M_{e_{AB}}(\psi(z)\psi(z)^*)=\sum_{j=0}^3|\lambda_j(z)|^2u_ju_j^*.
\]
\item For every $t\in\mathbb R$,
$M_{e_{AC}}(\psi(it)\psi(it)^*)=p(t)\,u_0u_0^*+\frac{1-p(t)}3\sum_{j=1}^3u_ju_j^*$.
\item $M_{e_{AB}}(\Omega\Omega^*)=M_{e_{AC}}(\Omega\Omega^*)=\frac12P_0+\frac16(I-P_0)$ for the matrix
$P_0$ of \cref{lem:taumarg}, which satisfies $P_0^2=P_0$ and $\operatorname{Tr}P_0=1$.
\item For every $n\in\mathbb N$, $(\Omega_n\Omega_n^*)_{AC}=(\Omega_n\Omega_n^*)_{AB}$, and
$H\bigl((\Omega_1\Omega_1^*)_{AB}\bigr)=h$.
\end{enumerate}
\end{remark}
% Lean: rem_spectra_AB, rem_spectra_AC, vvec_mul_star_sum (P0009Marginal/Spectra.lean), uMatrix, uMatrix_isometry, marginalAB_eq, marginalAC_eq (P0009Marginal/Schmidt.lean), dvec_cutAB, dvec_cutAC, normSq_kap (B0031/SingleCopy.lean), marginal_entropy, pairMarginal_cutAC_eq_cutAB (B0098/Classification/Entropy.lean), vonNeumannEntropy (B0098/Classification/Basic.lean), singleMarginal_cutAB, singleMarginal_cutAC, singletProjection_mul_self, trace_singletProjection (B0085/Marginal.lean)

\begin{proof}
(a), (b) By the expansions of \cref{lem:spectral}(a), the entry of the marginal at $(a,a')$ is
$\sum_{j,k}c_j\overline{c_k}u_j(a)\overline{u_k(a')}\sum_cv_j(c)\overline{v_k(c)}=\sum_j|c_j|^2u_j(a)\overline{u_j(a')}$
by the orthonormality of $(v_j)$, with $c_j=\lambda_j(z)$, respectively $c_j=\kappa_j(t)$ and the moduli of
\cref{lem:spectral}(a). (c) The entries $\sum_q\Omega(e(p,q))\overline{\Omega(e(p',q))}$ are those of
\cref{lem:taumarg}(a). (d) The first claim is \cref{lem:spectral}(d). For $n=1$ the marginal is
$V\operatorname{diag}(p_j)V^*$ with the square matrix $V$ of columns $u_j$ and $V^*V=VV^*=I$, so its
eigenvalues are $\frac12,\frac16,\frac16,\frac16$ and
$H=\eta(\frac12)+3\eta(\frac16)=\frac12\log2+\frac12(\log2+\log3)=h$.
\end{proof}

\subsection{\texorpdfstring{$n$}{n} copies}\label{sec:copies}

For a matrix $\sigma$ on $\mathsf W_n$ let $F_\sigma(z)=\langle\Omega_n,\sigma\,\psi_n(z)\rangle$, $z\in\mathbb C$.
% Lean: ovl (B0031/Data.lean)

The two tests enter through one inequality. Along the cut $AB$ the deformation $\psi(z)$ multiplies the
Schmidt coefficient of $\Omega$ of modulus $\frac1{\sqrt2}$ by $e^{\ell z}$ and the three of modulus
$\frac1{\sqrt6}$ by $e^{-\ell z}$. On the line $\operatorname{Re}z=\frac14$ the moduli $A$ and $B$ of
\cref{lem:spectral}(b) satisfy $A^{4/3}=3B^{4/3}$, and the $\frac34$-th power of the $\frac43$-power sum of
the coefficients is $(2\sqrt3)^{1/4}=e^{h/4}$ per copy, where $h$ is the von Neumann entropy of the marginal
of $\Omega$ (\cref{rem:spectra}(d)). Hölder's inequality with the exponents $4$ and $\frac43$ pairs this
factor with the fourth root $e^{-nR/4}$ of the bound of a purity test, so a test at the rate $R$ just below
$h$ gives a bound on $|F_\sigma|$ that grows only like $e^{n/4000}$ on this line. On the imaginary axis the
same inequality along $AC$ involves the weights $p(t)$ and $\frac{1-p(t)}3$. Where $p(t)\ge0.6015$, the
cube of their $\frac23$-power sum $\Phi(p(t))$ is at most $2\sqrt3\,e^{-37/1000}=e^{h-37/1000}$
(\cref{lem:window}), and this gives a bound that decays exponentially.

\begin{lemma}[Hölder's inequality along a cut]\label{lem:holder}
Let $T_1$, $T_2$, $W$, $\mathcal I$ be finite sets, $e\colon T_1\times T_2\to W$ a bijection and $\sigma$ a
positive semidefinite matrix on $W$. Let $(b_J)_{J\in\mathcal I}$ be vectors in $\mathbb C^{T_1}$ with
$\langle b_J,b_K\rangle$ equal to $1$ for $J=K$ and $0$ otherwise, $(w_J)_{J\in\mathcal I}$ vectors in
$\mathbb C^{T_2}$ with $\langle w_J,w_J\rangle=1$, $c\in\mathbb C^{\mathcal I}$ and $\varphi\in\mathbb C^W$ with
$\varphi(e(a,v))=\sum_Jc_Jb_J(a)w_J(v)$ for all $a,v$, let $x\in\mathbb C^W$ and $M=M_e(\sigma)$. If
$\operatorname{Re}\operatorname{Tr}\sigma\le1$ and $0<s\le\frac14$, then
\[
|\langle x,\sigma\varphi\rangle|\le\sqrt{\operatorname{Re}\langle x,\sigma x\rangle}\,
\bigl(\operatorname{Re}\operatorname{Tr}(MM)\bigr)^s\Bigl(\sum_J|c_J|^{2/(1+2s)}\Bigr)^{(1+2s)/2}.
\]
For $s=\frac14$ this holds without the condition on $\operatorname{Re}\operatorname{Tr}\sigma$.
\end{lemma}
% Lean: holder_bipartite, sum_quad_le_trace, sum_rpow_interp (B0042/Bounds.lean), lem_gholder (P0009Flow/Theorems.lean), cut_holder (B0031/CutHolder.lean)

\begin{proof}
Let $U_J=b_J\otimes_ew_J$, so that $\varphi=\sum_Jc_JU_J$, and put
$q_J=\operatorname{Re}\langle U_J,\sigma U_J\rangle$ and $P=\operatorname{Re}\operatorname{Tr}(MM)$. By
\cref{sec:psd}, $q_J\ge0$, \eqref{eq:cs} gives
$|\langle x,\sigma\varphi\rangle|\le\sqrt{\operatorname{Re}\langle x,\sigma x\rangle}\sum_J|c_J|\sqrt{q_J}$,
\eqref{eq:margtest} gives $q_J\le\operatorname{Re}\langle b_J,Mb_J\rangle$, and the Hilbert--Schmidt identity
and Bessel's inequality give $\sum_Jq_J^2\le\sum_J|\langle b_J,Mb_J\rangle|^2\le P$. For $s=\frac14$,
Hölder's inequality with the exponents $4$ and $\frac43$ gives
$\sum_J|c_J|\sqrt{q_J}\le(\sum_Jq_J^2)^{1/4}(\sum_J|c_J|^{4/3})^{3/4}$, which proves the bound without a
condition on the trace. For general $s$ let $\varrho=1/(1-2s)\in(1,2]$. Bessel's inequality also gives
$\sum_Jq_J\le\sum_J\operatorname{Re}\langle b_J,Mb_J\rangle\le\operatorname{Re}\operatorname{Tr}M=\operatorname{Re}\operatorname{Tr}\sigma\le1$,
and for $\varrho<2$ Hölder's inequality with the exponents $\frac1{2-\varrho}$ and $\frac1{\varrho-1}$
gives $\sum_Jq_J^\varrho\le(\sum_Jq_J)^{2-\varrho}(\sum_Jq_J^2)^{\varrho-1}\le P^{\varrho-1}$, which for
$\varrho=2$ is $\sum_Jq_J^2\le P$. Hölder's inequality
with the exponents $\frac2{1-2s}$ and $\frac2{1+2s}$ now gives
$\sum_J|c_J|\sqrt{q_J}\le(\sum_Jq_J^\varrho)^{(1-2s)/2}(\sum_J|c_J|^{2/(1+2s)})^{(1+2s)/2}$, and
$(\varrho-1)(1-2s)/2=s$.
\end{proof}

For the rest of this subsection fix $n\in\mathbb N$ and a positive semidefinite matrix $\sigma$ on
$\mathsf W_n$, and write $F=F_\sigma$.

\begin{lemma}\label{lem:Fbasic}
\begin{enumerate}[label=(\alph*)]
\item $F$ is entire and $F(0)=\langle\Omega_n,\sigma\Omega_n\rangle$.
\item If $\operatorname{Re}\operatorname{Tr}\sigma\le1$, then
$|F(z)|\le\sqrt{\operatorname{Re}F(0)}\,\exp\bigl(n\frac{(\log3)^2}4(\operatorname{Re}z)^2\bigr)$ for every
$z\in\mathbb C$.
\item If $\operatorname{Re}\operatorname{Tr}(\sigma_{AB}\sigma_{AB})\le e^{-nR}$, then
$|F(\frac14+iy)|\le\sqrt{\operatorname{Re}F(0)}\,e^{n/4000}$ for every $y\in\mathbb R$.
\end{enumerate}
\end{lemma}
% Lean: ovl_differentiable, ovl_zero, norm_ovl_le_growth, norm_ovl_quarter_le (B0031/Bounds.lean), exp_entropy (B0031/Numerics.lean), cut_holder (B0031/CutHolder.lean), lem_growth, lem_quarter (P0009/Theorems.lean)

\begin{proof}
(a) Each $z\mapsto\psi(z)(w)$ is entire, and $F$ is a finite sum of products of such functions;
$\psi_n(0)=\Omega_n$. (b) Let $u=\operatorname{Re}z\log3$. By \eqref{eq:cs} and (a),
$|F(z)|\le\sqrt{\operatorname{Re}F(0)}\sqrt{\operatorname{Re}\langle\psi_n(z),\sigma\psi_n(z)\rangle}$, and by
\eqref{eq:cs} and the tensor identities of \cref{sec:single} the last factor is at most
$\cosh(u)^{n/2}\le e^{nu^2/4}$, since $\cosh u\le e^{u^2/2}$. (c) Apply the case $s=\frac14$ of
\cref{lem:holder} with $e=e^n_{AB}$, $M=\sigma_{AB}$, $b_J=u_J$, $w_J=v_J$, $c_J=\lambda_J(\frac14+iy)$,
$\varphi=\psi_n(\frac14+iy)$ and $x=\Omega_n$; the hypotheses are the tensor identities. By
\cref{lem:spectral}(b) the bound is $\sqrt{\operatorname{Re}F(0)}\,e^{-nR/4}(2\sqrt3)^{n/4}$, and
$2\sqrt3=e^h$ gives the exponent $-\frac n4(h-\frac1{1000})+\frac n4h=\frac n{4000}$.
\end{proof}

\begin{lemma}[the window on the imaginary axis]\label{lem:window}
Let $t\in\mathbb R$ with $15\le e^{-4\pi t}\le65537$. Then
\begin{enumerate}[label=(\alph*)]
\item $0.6015\le p(t)\le1$;
\item $\Phi(p(t))^3\le2\sqrt3\,e^{-37/1000}$.
\end{enumerate}
\end{lemma}
% Lean: pval_window, phi_cube_le, phi_anti (B0031/Numerics.lean)

\begin{proof}
(a) Let $v=-t\log3$, so $p(t)=\frac12+\frac{\sqrt3}4\sin v$. The window gives
$\log15\le-4\pi t\le17\log2$, so $\frac{\log3\log15}{4\pi}\le v\le\frac{17\log2\log3}{4\pi}<\frac\pi2$.
The sine is increasing on $[0,\frac\pi2]$ and $\sin u\ge u-\frac{u^3}6$ for $u\ge0$, so
$p(t)\ge\frac12+\frac{\sqrt3}4\sin\frac{\log3\log15}{4\pi}\ge0.6015$ by rational enclosures of $\pi$,
$\log2$, $\log3$, $\log5$ and $\sqrt3$. Moreover $p(t)\le\frac12+\frac{\sqrt3}4<1$.

(b) $\Phi$ is concave on $[0,1]$, as a sum of the concave functions $q\mapsto q^{2/3}$ and
$q\mapsto3((1-q)/3)^{2/3}$, and concavity of $s\mapsto s^{2/3}$ with the weights $\frac14,\frac34$ gives
$\Phi(q)\le\Phi(\frac14)$. If $\frac14\le q'\le q\le1$, then $q'$ is a convex combination of $\frac14$ and
$q$, so $\Phi(q')\ge\min\{\Phi(\frac14),\Phi(q)\}=\Phi(q)$. Hence by (a) $\Phi(p(t))\le\Phi(0.6015)$, and
$\Phi(0.6015)^3\le2\sqrt3\,e^{-37/1000}$ by rational enclosures of the two $\frac23$-powers and of $\sqrt3$.
\end{proof}

\begin{lemma}[the $AC$ test on the imaginary axis]\label{lem:axis}
If $\operatorname{Re}\operatorname{Tr}(\sigma_{AC}\sigma_{AC})\le e^{-nR}$, then for every $t\in\mathbb R$
with $15\le e^{-4\pi t}\le65537$
\[
|F(it)|\le\sqrt{\operatorname{Re}F(0)}\,e^{-9n/1000}.
\]
\end{lemma}
% Lean: norm_ovl_axis_le (B0031/Bounds.lean), cut_holder (B0031/CutHolder.lean), lem_axis (P0009/Theorems.lean)

\begin{proof}
The case $s=\frac14$ of \cref{lem:holder} with $e=e^n_{AC}$, $c_J=\kappa_J(t)$ and $\varphi=\psi_n(it)$, and
\cref{lem:spectral}(b), give
$|F(it)|\le\sqrt{\operatorname{Re}F(0)}\,e^{-nR/4}(\Phi(p(t))^3)^{n/4}$. By \cref{lem:window}(b) the last factor
is at most $e^{(h-37/1000)n/4}$, and the exponents add up to $-\frac{36n}{4000}=-\frac{9n}{1000}$.
\end{proof}

\subsection{The analytic lemma}\label{sec:analytic}

\begin{theorem}\label{thm:analytic}
Let $n\in\mathbb N$ and let $f\colon\mathbb C\to\mathbb C$ be entire with
\begin{align}
|f(z)|&\le\exp\Bigl(n\,\frac{(\log3)^2}4(\operatorname{Re}z)^2\Bigr)&&\text{for all }z\in\mathbb C,\label{eq:G}\\
|f(\tfrac14+iy)|&\le e^{n/4000}&&\text{for all }y\in\mathbb R,\label{eq:Q}\\
|f(it)|&\le e^{-9n/1000}&&\text{for all }t\in\mathbb R\text{ with }15\le e^{-4\pi t}\le65537.\label{eq:A}
\end{align}
Then $|f(0)|\le e^{-n/4000000}$.
\end{theorem}
% Lean: analytic_core (B0031/Analytic/Core.lean), lem_analytic (P0009/Theorems.lean)

Throughout this subsection $f$ is as in \cref{thm:analytic}, $C=\frac{(\log3)^2}4$ and
$\varepsilon=\frac9{1000}\cdot\frac1{1000000}\cdot\frac1\pi=\frac9{10^9\pi}$. We use the maximum modulus
principle: if $G\subset\mathbb C$ is a nonempty bounded open set and $g$ is continuous on $\overline G$,
complex differentiable on $G$ and bounded by $C_0$ on $\overline G\setminus G$, then $|g|\le C_0$ on
$\overline G$. We also use that $\operatorname{Log}$ is complex differentiable at every $w$ with
$\operatorname{Re}w>0$ or $\operatorname{Im}w\ne0$, $\operatorname{Im}\operatorname{Log}w=\arg w$,
$|e^w|=e^{\operatorname{Re}w}$, and, for $w\ne0$, $|w|\sin(\arg w)=\operatorname{Im}w$, $\arg w\ge0$ if and
only if $\operatorname{Im}w\ge0$, $|\arg w|<\frac\pi2$ if and only if $\operatorname{Re}w>0$, and then
$\arg w\le\tan(\arg w)=\operatorname{Im}w/\operatorname{Re}w$ if $\arg w\ge0$.

\begin{lemma}[bounded functions on a vertical strip]\label{lem:pl}
Let $g\colon\mathbb C\to\mathbb C$ be complex differentiable at every $z$ with
$0\le\operatorname{Re}z\le\frac14$, and let $M_0,C_0\in\mathbb R$. If $|g(z)|\le M_0$ whenever
$0<\operatorname{Re}z<\frac14$ and $|g(z)|\le C_0$ whenever $\operatorname{Re}z=0$ or
$\operatorname{Re}z=\frac14$, then $|g(z)|\le C_0$ for every $z$ with $0\le\operatorname{Re}z\le\frac14$.
\end{lemma}
% Lean: strip_max (private), strip_bound (B0031/Analytic/Strip.lean)

\begin{proof}
This is the Phragmén--Lindelöf principle for a vertical strip, applied to a function that is bounded
on the strip.
\end{proof}

\begin{lemma}[the Möbius map]\label{lem:mobius}
For $z\in\mathbb C$ let $\zeta(z)=e^{4\pi iz}$, $w(z)=\zeta(z)+10^{-6}\,i$, $U=\{z:\operatorname{Im}w(z)>0\}$,
and $Q(z)=\frac{w(z)-65536}{w(z)-16}$ for $z\in U$. Let $z=x+iy\in\mathbb C$ and
$t,y'\in\mathbb R$.
\begin{enumerate}[label=(\alph*)]
\item $\operatorname{Re}w(z)=\operatorname{Re}\zeta(z)$ and $\operatorname{Im}w(z)=\operatorname{Im}\zeta(z)+10^{-6}$.
\item $\operatorname{Im}\zeta(z)=e^{-4\pi y}\sin(4\pi x)$.
\item $\zeta(it)=e^{-4\pi t}$, a positive real number, and $\zeta(\frac14+iy')=-e^{-4\pi y'}$.
\item If $0\le x\le\frac14$, then $\operatorname{Im}w(z)\ge10^{-6}$.
\end{enumerate}
In (e) to (h), $w$ is a complex number with $\operatorname{Im}w>0$, $s_1<s_2$ are real,
$Q=\frac{w-s_2}{w-s_1}$ and $\theta=\arg Q$; for $w=w(z)$, $s_1=16$ and $s_2=65536$ this is $Q(z)$.
\begin{enumerate}[label=(\alph*),resume]
\item $w-s_1\ne0$, $w-s_2\ne0$, $\operatorname{Im}Q>0$, and
\begin{equation}\label{eq:mobformulas}
\operatorname{Im}Q\,|w-s_1|^2=(s_2-s_1)\operatorname{Im}w,\quad|Q|\,|w-s_1|=|w-s_2|,\quad
\operatorname{Re}Q\,|w-s_1|^2=(\operatorname{Re}w-s_1)(\operatorname{Re}w-s_2)+(\operatorname{Im}w)^2.
\end{equation}
\item $\theta\ge\dfrac{(s_2-s_1)\operatorname{Im}w}{|w-s_1|\,|w-s_2|}$.
\item If $D:=(\operatorname{Re}w-s_1)(\operatorname{Re}w-s_2)+(\operatorname{Im}w)^2>0$, then
$\theta\le\dfrac{(s_2-s_1)\operatorname{Im}w}{D}$.
\item If $\operatorname{Im}w=10^{-6}$ and $(\operatorname{Re}w-16)(\operatorname{Re}w-65536)\ge65521$, then
$\arg\frac{w-65536}{w-16}\le10^{-6}$.
\end{enumerate}
\end{lemma}
% Lean: zq, wq, mob, mob_eq, re_wq, im_wq, im_zq, zq_left, zq_right, im_wq_ge, sub_real_ne_zero, mob_im_mul (private), mob_re_mul (private), mob_norm_mul (private), im_moebius_pos, arg_moebius_ge, arg_moebius_le (B0031/Analytic/Moebius.lean), arg_moebius_le_offset (private), strip_bound (B0031/Analytic/Strip.lean)

\begin{proof}
(a) is the definition, (b) follows from $4\pi iz=-4\pi y+4\pi ix$, (c) from $e^{\pi i}=-1$, and (d) from (a),
(b) and $\sin(4\pi x)\ge0$ for $0\le4\pi x\le\pi$. (e) $\operatorname{Im}(w-s_k)=\operatorname{Im}w>0$, and
$Q|w-s_1|^2=(w-s_2)\overline{(w-s_1)}$ has the displayed real and imaginary parts. (f) By (e),
$(s_2-s_1)\operatorname{Im}w=\sin\theta\,|w-s_1||w-s_2|$, and $\sin\theta\le\theta$ for $\theta\ge0$. (g) By (e),
$\operatorname{Re}Q>0$, so $0\le\theta<\frac\pi2$ and $\theta\le\tan\theta=\operatorname{Im}Q/\operatorname{Re}Q$.
(h) Here $D\ge65521$, and (g) gives $\theta\le\frac{65520}{65521}10^{-6}$.
\end{proof}

By \cref{lem:mobius}(b),(c), $\zeta$ maps the closed strip $0\le\operatorname{Re}z\le\frac14$ into the
closed upper half-plane, the line $\operatorname{Re}z=0$ into the positive and the line
$\operatorname{Re}z=\frac14$ into the negative real axis, and the offset $10^{-6}$ keeps $w(z)$ off the
real axis (\cref{lem:mobius}(d)). In the next proof the factor $\exp(\frac{9n}{1000\pi}\arg Q(z))$ is at
most $e^{9n/1000}$ on the window of \eqref{eq:A}, where it compensates the decay \eqref{eq:A}, and at most
$e^{n\varepsilon}$ on the rest of the boundary of the strip (\cref{lem:mobius}(h)); on the line
$\operatorname{Re}z=\frac14$ the factor $e^{-n\operatorname{Re}z/1000}$ cancels the growth \eqref{eq:Q}.
At $0$ the strip estimate gives no decay; \cref{prop:disc} combines it for $\operatorname{Re}z\ge0$
(\cref{lem:angle}) with \eqref{eq:G} for $\operatorname{Re}z<0$ through a quadratic majorant.

\begin{proposition}[three-lines estimate on the strip]\label{prop:strip}
For every $z$ with $0\le\operatorname{Re}z\le\frac14$, which lies in $U$ by \cref{lem:mobius}(d),
\[
|f(z)|\le\exp\Bigl(n\Bigl(\frac{\operatorname{Re}z}{1000}-\frac9{1000\pi}\arg Q(z)+\varepsilon\Bigr)\Bigr).
\]
\end{proposition}
% Lean: strip_bound (B0031/Analytic/Strip.lean), lem_strip (P0009/Theorems.lean)

\begin{proof}
For $z\in U$, $Q$ is complex differentiable at $z$ and $\operatorname{Im}Q(z)>0$ by \cref{lem:mobius}(e), so
\[
E(z)=n\Bigl(-\frac z{1000}+\frac9{1000\pi}\bigl(-i\operatorname{Log}Q(z)\bigr)\Bigr),\qquad W(z)=f(z)\,e^{E(z)},
\]
are complex differentiable at every point of $U$, which contains the closed strip, and
\begin{equation}\label{eq:Wmod}
|W(z)|=|f(z)|\exp\Bigl(n\Bigl(-\frac{\operatorname{Re}z}{1000}+\frac9{1000\pi}\arg Q(z)\Bigr)\Bigr).
\end{equation}
On the open strip, \eqref{eq:G} and $\arg\le\pi$ give $|W(z)|\le e^{nC}e^{9n/1000}$. On the line
$\operatorname{Re}z=0$ let $z=it$ and $\xi=e^{-4\pi t}$, so $w(it)=\xi+10^{-6}i$. If $15\le\xi\le65537$,
\eqref{eq:A} gives $|W(it)|\le1$. Otherwise
$(\xi-16)(\xi-65536)=65521+(15-\xi)(65537-\xi)>65521$, \cref{lem:mobius}(h) gives $\arg Q(it)\le10^{-6}$,
and \eqref{eq:G} gives $|f(it)|\le1$, so $|W(it)|\le e^{n\varepsilon}$. On the line $\operatorname{Re}z=\frac14$,
$w(z)=-A+10^{-6}i$ with $A>0$, $(-A-16)(-A-65536)\ge65521$, so $\arg Q(z)\le10^{-6}$ by
\cref{lem:mobius}(h), and \eqref{eq:Q} gives $|W(z)|\le e^{n/4000}e^{-n/4000+n\varepsilon}=e^{n\varepsilon}$.
\Cref{lem:pl} with $C_0=e^{n\varepsilon}$ gives $|W|\le e^{n\varepsilon}$ on the closed strip, and
\eqref{eq:Wmod} gives the claim.
\end{proof}

\begin{lemma}[the angle on the right half of the circle]\label{lem:angle}
Let $r=\frac1{500}$, $|z|=r$ and $x=\operatorname{Re}z\ge0$. Then
$\frac9{4000}\,x\le\frac9{1000\pi}\arg Q(z)$.
\end{lemma}
% Lean: arg_mob_lower, norm_zq_sub_one_le (private), norm_wq_sub_le (private) (B0031/Analytic/Disc.lean), arg_mob_slope_ge (B0031/Analytic/Constants.lean), num_slope (P0009/Theorems.lean)

\begin{proof}
Write $z=x+iy$ and $\rho=\frac{4\pi}{500}$, so $0\le x\le\frac14$, $|y|\le r$ and $\operatorname{Im}w(z)>0$.
Since $e^{-4\pi y}\ge1-4\pi y\ge1-\rho$ and $\sin u\ge u-\frac{u^3}6\ge u(1-\rho^2/6)$ for
$0\le u=4\pi x\le\rho$, \cref{lem:mobius}(a),(b) give
$\operatorname{Im}w(z)\ge(1-\rho)\,4\pi x\,(1-\rho^2/6)$. Since $|4\pi iz|=\rho\le1$ and $|e^u-1|\le(e-1)|u|$ for
$|u|\le1$, $|\zeta(z)-1|\le2\rho$, so $|w(z)-s|\le s-1+2\rho+10^{-6}$ for $s\ge1$, and
$|w(z)-16||w(z)-65536|\le D_0=(15+2\rho+10^{-6})(65535+2\rho+10^{-6})$. By \cref{lem:mobius}(f),
$65520\operatorname{Im}w(z)\le\arg Q(z)\,D_0$. The numerical inequality
$\frac9{4000}D_0\le4\cdot\frac9{1000}\cdot65520\,(1-\rho)(1-\rho^2/6)$, multiplied by $\pi x\ge0$, then gives
$\frac9{4000}\pi x\,D_0\le\frac9{1000}\cdot65520\operatorname{Im}w(z)\le\frac9{1000}\arg Q(z)\,D_0$, and we
divide by $\pi D_0>0$.
\end{proof}

\begin{proposition}[maximum modulus with a quadratic majorant]\label{prop:disc}
Let $n\in\mathbb N$ and let $f\colon\mathbb C\to\mathbb C$ be entire with \eqref{eq:G} and with the bound
of \cref{prop:strip} for every $z$ with $0\le\operatorname{Re}z\le\frac14$. Then
$|f(0)|\le\exp\bigl(n\bigl(-\frac{63}{200000000}+\varepsilon\bigr)\bigr)$.
\end{proposition}
% Lean: disc_bound, disc_max (private) (B0031/Analytic/Disc.lean), log3_sq_le (B0031/Analytic/Constants.lean), num_log3 (P0009/Theorems.lean), lem_disc (P0009/Theorems.lean)

\begin{proof}
Let $r=\frac1{500}$ and $P(z)=-\frac{187}{200000}z-\frac{63}{800}(\frac1{250000}+z^2)+\varepsilon$; the function
$W_2=fe^{-nP}$ is entire. For $|z|=r$, $z=x+iy$, we have $\frac1{250000}+x^2-y^2=2x^2$, so
$\operatorname{Re}P(z)=-\frac{187}{200000}x-\frac{63}{400}x^2+\varepsilon$. If $x\ge0$, \cref{prop:strip} and
\cref{lem:angle} give $|f(z)|\le\exp(n(-\frac{250x}{200000}+\varepsilon))$, and
$\operatorname{Re}P(z)+\frac{250x}{200000}-\varepsilon=\frac{63}{400}x(\frac1{500}-x)\ge0$. If $x<0$, \eqref{eq:G}
and $C\le\frac{31}{100}$ give $|f(z)|\le e^{n\frac{31}{100}x^2}$, and
$\operatorname{Re}P(z)-\frac{31}{100}x^2=\frac{187}{400}(-x)(x+\frac1{500})+\varepsilon\ge0$. So $|W_2|\le1$ on the
circle, and the maximum modulus principle on the disc $|z|<r$ gives $|f(0)|\le e^{nP(0)}$ with
$P(0)=-\frac{63}{200000000}+\varepsilon$.
\end{proof}

\begin{proof}[Proof of \cref{thm:analytic}]
By \cref{prop:strip,prop:disc} it suffices that $\frac1{4000000}\le\frac{63}{200000000}-\varepsilon$, which holds
because $\varepsilon<3\cdot10^{-9}$, that is, $\pi>3$.
% Lean: eps_lt, disc_exponent_ge (B0031/Analytic/Constants.lean), num_eps, num_disc_exponent (P0009/Theorems.lean), analytic_core (B0031/Analytic/Core.lean)
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{the main theorem}}\label{sec:proof}

\begin{proof}[Proof of \cref{thm:main}]
Under (ii), \eqref{eq:purity} gives (i) (\cref{sec:psd}); so we may assume (i). Let $F=F_\sigma$ and
$O=\operatorname{Re}F(0)$. By \cref{lem:Fbasic}(a) and \cref{sec:psd}, $F(0)=\langle\Omega_n,\sigma\Omega_n\rangle$
is real and $O\ge0$. If $O=0$, the claim holds. Let $O>0$ and $f=O^{-1/2}F$. Then $f$ is entire, and
dividing the bounds of \cref{lem:Fbasic}(b),(c) and \cref{lem:axis} by $\sqrt O$ gives \eqref{eq:G},
\eqref{eq:Q} and \eqref{eq:A}. Since $|f(0)|=\sqrt O$, \cref{thm:analytic} gives $\sqrt O\le e^{-n/4000000}$,
and squaring gives $\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-n/2000000}$.
% Lean: overlap_bound (B0031/Main.lean), lem_overlap (P0009/Theorems.lean)
\end{proof}

The proof gives the exponent of \cref{prop:disc} for the overlap.

\begin{corollary}\label{cor:beta}
Let $\beta=2\bigl(\frac{63}{200000000}-\varepsilon\bigr)$ with $\varepsilon=\frac9{10^9\pi}$ of
\cref{sec:analytic}. Then $\beta>0$, and the following hold.
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\mathbb N$, $s\ge0$ and let $\sigma$ be a positive semidefinite matrix on $\mathsf W_n$ with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$ that satisfies (i) or (ii) of \cref{thm:main} with
$e^{-n(R-s)}$ in place of $e^{-nR}$. Then $\langle\Omega_n,\sigma\Omega_n\rangle$ is a real number and
$0\le\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-n(\beta-s/2)}$.
\item Let $l<\frac1{1000}+2\beta$ and $c=\beta-\max\{0,l-\frac1{1000}\}/2$. Then $c>0$, and for every
$n\in\mathbb N$ every positive semidefinite matrix $\sigma$ on $\mathsf W_n$ with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$ that satisfies (i) or (ii) of \cref{thm:main} with
$e^{-n(h-l)}$ in place of $e^{-nR}$ has $\langle\Omega_n,\sigma\Omega_n\rangle$ real and
$0\le\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-nc}$.
\end{enumerate}
\end{corollary}
% Lean: beta_pos, overlap_beta, overlap_beta_relaxed, overlap_loss_wide, purity_le_of_threshold, threshold_mono, purity_pair_of_or, marginal_real_smul, purity_real_smul, quad_real_smul, scaled_norm_le_of_le, scaled_norm_eq_sqrt (P0009/Corollaries.lean), disc_bound (B0031/Analytic/Disc.lean), strip_bound (B0031/Analytic/Strip.lean)

\begin{proof}
$\beta>0$ because $\frac{63}{200000000}-\varepsilon\ge\frac1{4000000}$ (proof of \cref{thm:analytic}).

(a) Under (ii), \eqref{eq:purity} with $l=e^{-n(R-s)}$ gives (i) with this threshold. Let
$\sigma'=e^{-ns/2}\sigma$. It is positive semidefinite with $\operatorname{Re}\operatorname{Tr}\sigma'\le1$, its
marginals are $e^{-ns/2}\sigma_X$, and it passes the purity tests. The overlap is real and nonnegative
(\cref{sec:psd}). Let $O=\operatorname{Re}F_{\sigma'}(0)$; if $O>0$, the proof of \cref{thm:main} with
\cref{prop:strip,prop:disc} in place of \cref{thm:analytic} gives
$\sqrt O\le\exp(-n(\frac{63}{200000000}-\varepsilon))$, so $O\le e^{-n\beta}$, and this holds also if $O=0$.
Hence $\langle\Omega_n,\sigma\Omega_n\rangle=e^{ns/2}O\le e^{-n(\beta-s/2)}$.

(b) Let $s=\max\{0,l-\frac1{1000}\}$, so $c=\beta-s/2$. Then $s<2\beta$, so $c>0$, and $h-l\ge R-s$, so
$e^{-n(h-l)}\le e^{-n(R-s)}$; (a) gives the claim.
\end{proof}

\section{Embeddings and the classifications}\label{sec:embed}

\subsection{Two crossing sets of parties}\label{sec:crossing}

Let $\Lambda$ be a finite set of parties, each holding one qubit. For $Q\subseteq\Lambda$ let
$\mathsf C_Q=\{0,1\}^Q$ and let $\mathsf C_{Q,n}$ be the set of maps $[n]\to\mathsf C_Q$, so that
$u\in\mathsf C_{Q,n}$ has the configuration $u_k$ in copy $k$. For $S\subseteq\Lambda$, $u\in\mathsf C_{S,n}$
and $v\in\mathsf C_{\Lambda\setminus S,n}$, $u\sqcup v\in\mathsf C_{\Lambda,n}$ agrees with $u$ on $S$ and with
$v$ off $S$ in every copy; this is a bijection
$\mathsf C_{S,n}\times\mathsf C_{\Lambda\setminus S,n}\to\mathsf C_{\Lambda,n}$. The marginal of a matrix $\sigma$
on $\mathsf C_{\Lambda,n}$ on $S$ is the matrix $\sigma_S=M_e(\sigma)$ on $\mathsf C_{S,n}$ for
$e(u,v)=u\sqcup v$, the partial trace over the parties outside $S$; it is positive semidefinite with
the trace of $\sigma$ if $\sigma$ is positive semidefinite (\cref{sec:psd}). The space
$\mathbb C^{\mathsf C_{\Lambda,n}}$ is the tensor product over $i\in\Lambda$ of spaces of dimension $2^n$, in
which the $n$ copies of the qubit of $i$ form one party. For parties $a,b,c,d\in\Lambda$ let
$\widehat\Omega\in\mathbb C^{\mathsf C_\Lambda}$ be $\widehat\Omega(x)=\Omega(x(a)x(b)x(c)x(d))$ if $x(i)=0$ for
every $i\notin\{a,b,c,d\}$ and $\widehat\Omega(x)=0$ otherwise, and
$\widehat\Omega_n(x)=\prod_{k\in[n]}\widehat\Omega(x_k)$. If $a$, $b$, $c$, $d$ are pairwise distinct,
$\widehat\Omega$ is the image of $\Omega$ under the local isometric embedding that places the qubits $A$,
$B$, $C$, $D$ at $a$, $b$, $c$, $d$ and the basis vector $e_0$ at every other party, and $\widehat\Omega_n$
is its $n$-th tensor power. For $\Lambda=\{A,B,C,D\}$, $(a,b,c,d)=(A,B,C,D)$, $S=\{A,B\}$ and $T=\{A,C\}$
one has $\widehat\Omega_n=\Omega_n$, $\sigma_S=\sigma_{AB}$ and $\sigma_T=\sigma_{AC}$, and the following
theorem is \cref{thm:main}.
% Lean: Statements.Config, Statements.glue, Statements.marginalOn, Statements.embedded, Statements.embeddedPow (B0036/Statements/Main.lean), marginalOn_posSemidef (B0036/Marginal.lean), specialises (B0036/Specialise.lean), lem_marginal_psd, thm_specialises (P0009Crossing/Theorems.lean)

\begin{theorem}\label{thm:crossing}
Let $a,b,c,d\in\Lambda$ and $S,T\subseteq\Lambda$ with $a\in S$, $a\in T$, $b\in S$, $b\notin T$, $c\in T$,
$c\notin S$, $d\notin S$ and $d\notin T$. Let $n\in\mathbb N$ and let $\sigma$ be a positive semidefinite
matrix on $\mathsf C_{\Lambda,n}$ with $\operatorname{Re}\operatorname{Tr}\sigma\le1$. Suppose that
\begin{enumerate}[label=(\roman*)]
\item $\operatorname{Re}\operatorname{Tr}(\sigma_S\sigma_S)\le e^{-nR}$ and
$\operatorname{Re}\operatorname{Tr}(\sigma_T\sigma_T)\le e^{-nR}$, or
\item $e^{-nR}I-\sigma_S$ and $e^{-nR}I-\sigma_T$ are positive semidefinite.
\end{enumerate}
Then the overlap $\langle\widehat\Omega_n,\sigma\widehat\Omega_n\rangle$ is a real number and
$0\le\langle\widehat\Omega_n,\sigma\widehat\Omega_n\rangle\le e^{-n/2000000}$.
\end{theorem}
% Lean: R0081 (B0036/Verify.lean), Statements.CrossingMarginals (B0036/Statements/Main.lean), crossing_marginals (B0036/Main.lean), thm_crossing (P0009Crossing/Theorems.lean)

Condition (ii) says that the largest eigenvalues of $\sigma_S$ and $\sigma_T$ are at most $e^{-nR}$ (\cref{lem:domin}(b)).

For finite sets $V$, $V'$, an injective map $f\colon V'\to V$ and a matrix $\sigma$ on $V$ let
$\sigma^f(s,s')=\sigma(f(s),f(s'))$; this is $E_f^*\sigma E_f$ for the isometry $E_f$ with
$E_f(f(s),s)=1$ and all other entries $0$. Under the hypotheses of \cref{thm:crossing} the parties $a$,
$b$, $c$, $d$ are pairwise distinct ($a\in T\not\ni b$, $a,b\in S\not\ni c,d$, $c\in T\not\ni d$). Let
$\iota\colon\mathsf W\to\mathsf C_\Lambda$ place the letters of $w=w_Aw_Bw_Cw_D$ at $a$, $b$, $c$, $d$ and
$0$ at every other party, and $\iota_n(w)_k=\iota(w_k)$; these maps are injective, and
$\widehat\Omega_n=E_{\iota_n}\Omega_n$. Let $\alpha_S\colon\mathsf P\to\mathsf C_S$ put $p(0),p(1)$ at $a,b$ and
$\beta_S\colon\mathsf P\to\mathsf C_{\Lambda\setminus S}$ put $q(0),q(1)$ at $c,d$, with $0$ at the other parties,
and let $\alpha_T$, $\beta_T$ put $p(0),p(1)$ at $a,c$ and $q(0),q(1)$ at $b,d$; let
$\alpha_{S,n},\beta_{S,n},\alpha_{T,n},\beta_{T,n}$ act copy by copy. They are injective.
% Lean: Distinct, place, placeN, placeN_injective, readN_placeN, overlap_eq (B0036/Embed.lean), twoBits, inN, outN, inN_injective (B0036/Marginal.lean), lem_place_injective, lem_overlap_eq (P0009Crossing/Theorems.lean)

\begin{lemma}\label{lem:cutmarg}
Let $\sigma$ be a positive semidefinite matrix on $\mathsf C_{\Lambda,n}$ and $\sigma'=\sigma^{\iota_n}$.
\begin{enumerate}[label=(\alph*)]
\item $\iota(e_{AB}(p,q))=\alpha_S(p)\sqcup\beta_S(q)$ and $\iota(e_{AC}(p,q))=\alpha_T(p)\sqcup\beta_T(q)$ for
all $p,q\in\mathsf P$.
\item $0\le\sigma'_{AB}\le(\sigma_S)^{\alpha_{S,n}}$ and $0\le\sigma'_{AC}\le(\sigma_T)^{\alpha_{T,n}}$; in
operator form, $(E_{\iota_n}^*\sigma E_{\iota_n})_{AB}\le E_{\alpha_{S,n}}^*\sigma_SE_{\alpha_{S,n}}$ and its $AC$ counterpart.
\end{enumerate}
\end{lemma}
% Lean: marginalOn_posSemidef, cut_facts, place_cutAB, place_cutAC (B0036/Marginal.lean), sub_partial_posSemidef (B0036/Order.lean), lem_marginal_psd, lem_cut_facts, lem_place_cutAB, lem_place_cutAC, lem_partial_psd (P0009Crossing/Theorems.lean)

\begin{proof}
(a) Both sides take the values $p(0),p(1),q(0),q(1)$ at $a,b,c,d$, respectively at $a,c,b,d$, and $0$
elsewhere. (b) For $v\in\mathsf C_{\Lambda\setminus S,n}$ let $f_v(p)=\alpha_{S,n}(p)\sqcup v$, an injective map,
and $G_v=\sigma^{f_v}\ge0$. By the definition of the marginal,
$(\sigma_S)^{\alpha_{S,n}}=\sum_{v\in\mathsf C_{\Lambda\setminus S,n}}G_v$, while by (a) in every copy
$\sigma'_{AB}=\sum_{q\in\mathsf P_n}G_{\beta_{S,n}(q)}$: the marginal of the compression keeps only the
configurations $v$ outside $S$ that carry $0$ at every party other than $c$ and $d$, and the compression
of the marginal keeps all of them. The difference is the sum of the omitted terms $G_v$,
$v\notin\beta_{S,n}(\mathsf P_n)$, each a compression of $\sigma$ and hence positive semidefinite. The
same argument with $T$, $\alpha_T$, $\beta_T$ and $e_{AC}$ gives the second claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:crossing}]
Let $\sigma'=\sigma^{\iota_n}$ and $l=e^{-nR}$. Then $\sigma'$ is positive semidefinite, and
$\operatorname{Re}\operatorname{Tr}\sigma'\le\operatorname{Re}\operatorname{Tr}\sigma\le1$, because its diagonal is a
part of the nonnegative diagonal of $\sigma$. Under (ii), $lI-(\sigma_S)^{\alpha_{S,n}}=(lI-\sigma_S)^{\alpha_{S,n}}$
is positive semidefinite, and by \cref{lem:cutmarg}(b) so is
$lI-\sigma'_{AB}=(lI-(\sigma_S)^{\alpha_{S,n}})+((\sigma_S)^{\alpha_{S,n}}-\sigma'_{AB})$; likewise for $AC$. Under
(i), for $0\le M\le N$, $\operatorname{Tr}(NN)-\operatorname{Tr}(MM)=\operatorname{Tr}((N-M)N)+\operatorname{Tr}(M(N-M))$ has
nonnegative real part by \cref{lem:spec}(e), and the Hilbert--Schmidt identity of \cref{sec:psd} shows that
a principal submatrix of a Hermitian matrix has no larger purity; so
$\operatorname{Re}\operatorname{Tr}(\sigma'_{AB}\sigma'_{AB})\le\operatorname{Re}\operatorname{Tr}(\sigma_S\sigma_S)\le l$, and
likewise for $AC$. In both cases \cref{thm:main} applies to $\sigma'$, and
$\langle\widehat\Omega_n,\sigma\widehat\Omega_n\rangle=\langle\Omega_n,\sigma'\Omega_n\rangle$ because
$\widehat\Omega_n=E_{\iota_n}\Omega_n$.
% Lean: trace_submatrix_le, purity_pass, operator_pass, purity_mono (private), purity_submatrix_le (private), submatrix_smul_one_sub (private) (B0036/Order.lean), overlap_eq (B0036/Embed.lean), crossing_marginals (B0036/Main.lean), lem_trace_submatrix, lem_purity_pass, lem_operator_pass (P0009Crossing/Theorems.lean)
\end{proof}

\subsection{From the tests to smooth min-entropies}\label{sec:smoothing}

This subsection constructs the positive witnesses: extensions to a prescribed space, complementary
marginals of a pure state, and the filtering construction for laminar families.

The following is a form of Uhlmann's theorem; compare \cite[Corollary~9]{tomamichel2010} and the
fidelity-preserving extension of \cite[Corollary~3.1]{tomamichel2016} (numbering of the published
version, arXiv version 3). Here the extension lives on a prescribed space $\mathbb C^{Y\times Z}$ that may
be too small to hold a purification of $\sigma$. For a matrix $M$ on $Y\times Z$, $\operatorname{Tr}_ZM$ is
the matrix on $Y$ with $(\operatorname{Tr}_ZM)(y,y')=\sum_zM((y,z),(y',z))$.

\begin{lemma}\label{lem:ext}
Let $Y$ and $Z$ be finite sets with $Z$ nonempty, $\psi\in\mathbb C^{Y\times Z}$,
$\tau=\operatorname{Tr}_Z\psi\psi^*$, and let $\sigma$ be a positive semidefinite matrix on $Y$, of any
trace. Then there is a positive semidefinite matrix $\tilde\sigma$ on $Y\times Z$ with
$\operatorname{Tr}_Z\tilde\sigma=\sigma$, $\operatorname{Tr}\tilde\sigma=\operatorname{Tr}\sigma$ and
$\langle\psi,\tilde\sigma\psi\rangle\ge\|\sqrt\tau\sqrt\sigma\|_1^2$.
\end{lemma}
% Lean: lem_ext (P0009Marginal/Corollaries.lean), purification_lift, exists_lift (B0098/Matrix/Lift.lean), PurificationLift (B0098/Classification/Basic.lean)

\begin{proof}
Let $A(y,z)=\psi(y,z)$, so $\tau=AA^*$. By \cref{lem:spec}(d),(a), $G=g(\tau)A$ has $\sqrt\tau G=A$,
$GG^*\le I$ and $GA^*=\sqrt\tau$. Let $W$ be the matrix of \cref{lem:spec}(f) for $X=\sqrt\tau\sqrt\sigma$ and
$B=\sqrt\sigma WG$. Then $\sigma-BB^*=\sqrt\sigma(I-WGG^*W^*)\sqrt\sigma\ge0$ and
$\operatorname{Tr}(A^*B)=\operatorname{Tr}(\sqrt\sigma W\sqrt\tau)=\|X\|_1$. Fix $z_0\in Z$ and let
$\tilde\sigma=\beta\beta^*+(\sigma-BB^*)\otimes\delta_{z_0}\delta_{z_0}^*$ with $\beta(y,z)=B(y,z)$. It is positive
semidefinite, $\operatorname{Tr}_Z\tilde\sigma=BB^*+\sigma-BB^*=\sigma$, and
$\langle\psi,\tilde\sigma\psi\rangle\ge|\langle\psi,\beta\rangle|^2=|\operatorname{Tr}(A^*B)|^2=\|X\|_1^2$.
\end{proof}

If $\operatorname{Tr}\tau=1$ and $\sigma\in\mathcal S_\le$, the second term of $F(\tau,\sigma)$ vanishes, and
$\|\sqrt\tau\sqrt\sigma\|_1=F(\tau,\sigma)$ by \cref{def:smooth}(b).

\subsubsection{Complementary marginals of a pure state}

\begin{lemma}\label{lem:compl}
Let $\psi\in\mathcal H_\Lambda$ with $\|\psi\|\le1$, $\rho=\psi\psi^*$, $S\subseteq\Lambda$ and $\varepsilon\in\mathbb R$.
Then $\lambda_{\max}(\rho_S)=\lambda_{\max}(\rho_{\Lambda\setminus S})$,
$H^\varepsilon_{\min}(S)_\rho=H^\varepsilon_{\min}(\Lambda\setminus S)_\rho$ and
$H^{\varepsilon,\Delta}_{\min}(S)_\rho=H^{\varepsilon,\Delta}_{\min}(\Lambda\setminus S)_\rho$. For every
$\psi\in\mathcal H_\Lambda$, with $\rho=\psi\psi^*$, the eigenvalues $\mu_k$ of $\rho_S$ and $\nu_l$ of
$\rho_{\Lambda\setminus S}$, counted with multiplicity, satisfy $\sum_kf(\mu_k)=\sum_lf(\nu_l)$ for every
$f\colon\mathbb R\to\mathbb R$ with $f(0)=0$, and every real $t\ne0$ occurs as often among the $\mu_k$ as among the $\nu_l$.
\end{lemma}
% Lean: sum_eigenvalues_marginal_compl, card_eigenvalues_marginal_compl (P0009Marginal/Complement.lean), complement_smoothing, pureFactor, marginal_vecMulVec_eq, marginal_compl_vecMulVec_eq (B0098/Parties/Complement.lean), ComplementSmoothing (B0098/Classification/Basic.lean), exists_contraction_mul_mul, lamMax_conj_le, smoothMinEntropy_le_conj, smoothMinEntropyTrace_le_conj, lamMax_mul_conjTranspose_comm, smoothMinEntropy_mul_conjTranspose_comm, smoothMinEntropyTrace_mul_conjTranspose_comm, lamMax_map_conj, smoothMinEntropy_map_conj, smoothMinEntropyTrace_map_conj (B0098/Matrix/Conjugation.lean)

\begin{proof}
Let $A$ be the matrix with rows indexed by $X_S$ and columns by $X_{\Lambda\setminus S}$, $A(u,v)=\psi(u\sqcup v)$.
By \cref{def:smooth}, $\rho_S=AA^*$ and $\rho_{\Lambda\setminus S}=\overline{A^*A}$, the entrywise complex conjugate
of $A^*A$; and $\operatorname{Tr}(AA^*)=\operatorname{Tr}(A^*A)=\|\psi\|^2\le1$.

First, for a matrix $V$ with $V^*V\le I$ and $\omega\in\mathcal S_\le$,
$H^\varepsilon_{\min}(\omega)\le H^\varepsilon_{\min}(V\omega V^*)$, $H^{\varepsilon,\Delta}_{\min}(\omega)\le H^{\varepsilon,\Delta}_{\min}(V\omega V^*)$
and $\lambda_{\max}(V\omega V^*)\le\lambda_{\max}(\omega)$. Indeed, $\tau\mapsto V\tau V^*$ is the map $\mathcal E$ of
\cref{lem:spec}(k) with one matrix, so it maps $\mathcal B^X_\varepsilon(\omega)$ into $\mathcal B^X_\varepsilon(V\omega V^*)$
for $X\in\{\Delta,P\}$. For positive semidefinite $\tau$, $\lambda_{\max}(V\tau V^*)\le\lambda_{\max}(\tau)$: if the
output space is zero-dimensional, the left side is zero and the right side is nonnegative; if the input
space is zero-dimensional, both sides vanish; otherwise let $c=\lambda_{\max}(\tau)$, so that $cI-\tau\ge0$ by
\cref{lem:domin}(b), and $cI-V\tau V^*=V(cI-\tau)V^*+c(I-VV^*)$ is positive semidefinite by
\cref{lem:spec}(e), and apply \cref{lem:domin}(b) again. Hence $H_{\min}(V\tau V^*)\ge H_{\min}(\tau)$.

With $M=AA^*$ and $G$ of \cref{lem:spec}(d), $V=G^*$ satisfies $V^*V=GG^*\le I$ and
$VMV^*=G^*\sqrt M\sqrt MG=A^*A$. So the three quantities for $A^*A$ are at least, respectively at most,
those for $AA^*$; applied to $A^*$ in place of $A$ the reverse comparisons hold, and they are equal.
Finally, entrywise conjugation maps positive semidefinite matrices to positive semidefinite matrices
with the same eigenvalues (the eigenvectors are conjugated), commutes with $f(\cdot)$ by
\cref{lem:spec}(a), preserves traces of Hermitian matrices and preserves trace norms, hence $\Delta$, $F$, $P$, the set $\mathcal S_\le$ and
$\lambda_{\max}$. It is an involution, so it maps each ball onto the ball around the conjugate and
preserves the smooth min-entropies. This gives the equalities for $\overline{A^*A}=\rho_{\Lambda\setminus S}$.
For the eigenvalues, the norm of $\psi$ is not used: by \cref{lem:spec}(c),
$\sum_kf(\mu_k)=\operatorname{Tr}f(AA^*)=\operatorname{Tr}f(A^*A)$, and conjugation does not change the
eigenvalues, so this is $\sum_lf(\nu_l)$. For $t\ne0$ the function $f$ with $f(t)=1$ and $f(x)=0$ for $x\ne t$
has $f(0)=0$, and the two sums count the occurrences of $t$.
\end{proof}

\subsubsection{Laminar families}

For $a\ge0$ let $\gamma_a\colon\mathbb R\to[0,1]$ be $\gamma_a(x)=1$ for $x\le a$ and $\gamma_a(x)=\sqrt{a/x}$ for
$x>a$, so that $\gamma_a(x)^2x=\min\{x,a\}$.

For $\omega\in\mathcal S_\le(\mathbb C^Y)$ and $\varepsilon\in\mathbb R$ let $a_\varepsilon(\omega)$ be the infimum of
$\lambda_{\max}(\tau)$ over $\tau\in\mathcal B^\Delta_\varepsilon(\omega)$, and $a_\varepsilon(\omega)=0$ if this ball is
empty. For a positive semidefinite $\omega$ with eigenvalues $\lambda_j(\omega)$ and $a\in\mathbb R$ let
$L_a(\omega)=\sum_j(\lambda_j(\omega)-a)_+$.

\begin{lemma}\label{lem:clip}
Let $Y$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item Let $\omega\in\mathcal S_\le(\mathbb C^Y)$, $\varepsilon\in\mathbb R$ and $a=a_\varepsilon(\omega)$. Then $a\ge0$, every
Hermitian $\sigma$ on $Y$ with $\lambda_{\max}(\sigma)\le a$ has $H_{\min}(\sigma)\ge H^{\varepsilon,\Delta}_{\min}(\omega)$,
and if $\varepsilon\ge0$, then $L_a(\omega)\le\varepsilon$.
\item Let $\omega$ be positive semidefinite on $Y$, $a\ge0$ and $C=\gamma_a(\omega)$. Then $C$ and $I-C$ are
positive semidefinite, $C\omega C=\min\{\omega,aI\}$, the matrix $f(\omega)$ for $f(x)=\min\{x,a\}$, so that
$\omega-C\omega C$ and $aI-C\omega C$ are positive semidefinite, and
$\operatorname{Re}\operatorname{Tr}((I-C)\omega)\le L_a(\omega)$. Moreover $C\omega=\omega C$ and
$\operatorname{Re}\operatorname{Tr}(\omega-C\omega C^*)=L_a(\omega)$.
\item Let $\omega\in\mathcal S_\le(\mathbb C^Y)$, $\varepsilon\ge0$ and $a=a_\varepsilon(\omega)$. There is
$\tau\in\mathcal B^\Delta_\varepsilon(\omega)$ with $\lambda_{\max}(\tau)=a$ and
$H^{\varepsilon,\Delta}_{\min}(\omega)=H_{\min}(\tau)$; hence $H^{\varepsilon,\Delta}_{\min}(\omega)=+\infty$ if
$a\le0$ and $H^{\varepsilon,\Delta}_{\min}(\omega)=-\log a$ otherwise.
\item Let $\varepsilon\in\mathbb R$, $b>1$, $\rho\in\mathcal S_\le(\mathbb C^Y)$ and $\sigma$ Hermitian on $Y$, and let
$H^{\varepsilon,\Delta}_{\min,b}(\rho)$ be the supremum of $H_{\min,b}(\tau)$ over
$\tau\in\mathcal B^\Delta_\varepsilon(\rho)$. Then $H^{\varepsilon,\Delta}_{\min,b}(\rho)\le H_{\min,b}(\sigma)$ if
and only if $H^{\varepsilon,\Delta}_{\min}(\rho)\le H_{\min}(\sigma)$.
\item Let $A$, $B$ be Hermitian on $Y$ with $B-A$ positive semidefinite. Then
$\operatorname{Tr}A_+\le\operatorname{Tr}B_+$, and $\operatorname{Tr}(A-aI)_+\le\operatorname{Tr}(B-aI)_+$ for every
$a\in\mathbb R$. If $A$ and $B$ are positive semidefinite, then $\lambda_{\max}(A)\le\lambda_{\max}(B)$.
\end{enumerate}
\end{lemma}
% Lean: lamMax_mono, sum_max_eigenvalues_mono, isHermitian_sub_smul_one, pos_part_trace_mono, cfc_clip_commute, clip_trace_loss (P0009Marginal/Clip.lean), smoothMinEntropyTrace_attained, smoothMinEntropyTrace_eq, smoothMinEntropyTraceBase, base_independence_trace (P0009Marginal/TraceBall.lean), clip, clip_nonneg, clip_le_one, posSemidef_cfc_clip, posSemidef_one_sub_cfc_clip, cfc_clip_mul_mul, sub_cfc_clip_mul_mul, smul_one_sub_cfc_clip_mul_mul, re_trace_one_sub_cfc_clip_mul_le, infLamMaxTraceBall, infLamMaxTraceBall_nonneg, smoothMinEntropyTrace_le_of_lamMax_le, sum_max_sub_lamMax_le_traceDistance, sum_max_sub_infLamMaxTraceBall_le (B0098/Matrix/Clipping.lean)

\begin{proof}
(a) Every member of the ball is positive semidefinite, so $\lambda_{\max}\ge0$ on it and $a\ge0$. If
$\lambda_{\max}(\sigma)\le a$, then $\lambda_{\max}(\sigma)\le\lambda_{\max}(\tau)$ for every $\tau$ in the ball, and
\cref{lem:domin}(c) gives $H_{\min}(\sigma)\ge H^{\varepsilon,\Delta}_{\min}(\omega)$. Let $\varepsilon\ge0$. If $Y$ is empty,
$L_a(\omega)=0$. Otherwise let $\tau\in\mathcal B^\Delta_\varepsilon(\omega)$, $b=\lambda_{\max}(\tau)$ and $Q=\theta_+(\omega-bI)$.
By \cref{lem:spec}(g), applied to $\omega-bI$ and to $\omega-\tau$,
\[
L_b(\omega)=\operatorname{Tr}(Q(\omega-bI))=\operatorname{Re}\operatorname{Tr}(Q(\omega-\tau))+\operatorname{Re}\operatorname{Tr}(Q(\tau-bI))
\le\operatorname{Tr}(\omega-\tau)_+\le\Delta(\omega,\tau)\le\varepsilon,
\]
since $\operatorname{Re}\operatorname{Tr}(Q(\tau-bI))\le0$ by \cref{lem:spec}(e), $bI-\tau$ being positive semidefinite
by \cref{lem:domin}(b), and by \cref{lem:spec}(h). The ball contains $\omega$, so it is nonempty, and
$a$ is the limit of $\lambda_{\max}(\tau_m)$ for some $\tau_m$ in the ball. The function $b\mapsto L_b(\omega)$ is
continuous, so $L_a(\omega)=\lim_mL_{\lambda_{\max}(\tau_m)}(\omega)\le\varepsilon$.

(b) By \cref{lem:spec}(a) with the eigenvalues $x_j\ge0$ of $\omega$: $0\le\gamma_a(x_j)\le1$ gives the positivity
of $C$ and $I-C$; $C\omega C=(\gamma_a^2\,\mathrm{id})(\omega)=\min\{\omega,aI\}$ because $\gamma_a(x)^2x=\min\{x,a\}$;
$x-\min\{x,a\}\ge0$ and $a-\min\{x,a\}\ge0$ give the next two claims; and
$\operatorname{Tr}((I-C)\omega)=\sum_j(1-\gamma_a(x_j))x_j\le\sum_j(1-\gamma_a(x_j)^2)x_j=\sum_j(x_j-a)_+$, because
$1-\gamma\le1-\gamma^2$ for $\gamma\in[0,1]$. The matrices $C$ and $\omega$ are functions of $\omega$, so they
commute by \cref{lem:spec}(a); $C^*=C$, and $\operatorname{Tr}(\omega-C\omega C)=\sum_j(x_j-\min\{x_j,a\})=L_a(\omega)$.

(c) The ball $\mathcal B^\Delta_\varepsilon(\omega)$ contains $\omega$ and is closed and bounded, and
$\lambda_{\max}$ is continuous on it, so the infimum $a$ is attained at some $\tau$. By (a) with $\sigma=\tau$,
$H_{\min}(\tau)\ge H^{\varepsilon,\Delta}_{\min}(\omega)$, and the reverse inequality holds because $\tau$ lies
in the ball. The value of $H_{\min}(\tau)$ is given by \cref{def:smooth}(c).

(d) As in the proof of \cref{lem:domin}(c), the comparison of two values $H_{\min,b}$ and $H_{\min}$ is the same
in both bases; apply it term by term to the two suprema.

(e) Let $Q=\theta_+(A)$. By \cref{lem:spec}(g) and (e),
$\operatorname{Tr}A_+=\operatorname{Tr}(QA)\le\operatorname{Re}\operatorname{Tr}(QB)\le\operatorname{Tr}B_+$, since
$\operatorname{Re}\operatorname{Tr}(Q(B-A))\ge0$. The second claim is the first for $A-aI$ and $B-aI$. If $A$ and
$B$ are positive semidefinite and $Y$ is nonempty, $\lambda_{\max}(B)I-A=(\lambda_{\max}(B)I-B)+(B-A)$ is positive
semidefinite by \cref{lem:domin}(b), which gives the last claim; on an empty set both sides are $0$.
\end{proof}

For $S\subseteq\Lambda$ and a matrix $C$ on $X_S$, $\mathrm{amp}_S(C)=C\otimes I_{\Lambda\setminus S}$ is the matrix on
$X_\Lambda$ with $\mathrm{amp}_S(C)(u\sqcup v,u'\sqcup v')=C(u,u')$ if $v=v'$ and $0$ otherwise.

\begin{lemma}\label{lem:local}
Let $S,T\subseteq\Lambda$, let $C$, $D$ be matrices on $X_S$ and $M$, $N$ matrices on $X_\Lambda$.
\begin{enumerate}[label=(\alph*)]
\item If $M$ is positive semidefinite, so is $M_S$; $\operatorname{Tr}M_S=\operatorname{Tr}M$; and if $N-M$ is positive
semidefinite, so is $N_S-M_S$.
\item $(\mathrm{amp}_S(C)M\mathrm{amp}_S(D)^*)_S=CM_SD^*$ and $\operatorname{Tr}(\mathrm{amp}_S(C)M)=\operatorname{Tr}(CM_S)$. If $I-C^*C$ is
positive semidefinite, so is $I-\mathrm{amp}_S(C)^*\mathrm{amp}_S(C)$.
\item If $S\cap T=\emptyset$, $I-C^*C$ and $M$ are positive semidefinite and $M'=\mathrm{amp}_S(C)M\mathrm{amp}_S(C)^*$, then
$M_T-M'_T$ is positive semidefinite.
\item If $S\subseteq T$, $C$ and $I-C$ are positive semidefinite, $c\ge0$, $cI-M_T$ is positive semidefinite and
$M'=\mathrm{amp}_S(C)M\mathrm{amp}_S(C)^*$, then $cI-M'_T$ is positive semidefinite.
\item If $T\subseteq S$, $M$ and $N$ are Hermitian and $N_S-M_S$ is positive semidefinite, then $N_T-M_T$ is
positive semidefinite.
\end{enumerate}
\end{lemma}
% Lean: ampliation, marginal_ampliation_mul_mul, trace_ampliation_mul, posSemidef_one_sub_ampliation, posSemidef_marginal, trace_marginal, marginal_mono (B0098/Parties/Basic.lean), marginal_le_of_subset, marginal_sub_conj_of_disjoint, smul_one_sub_marginal_conj_of_subset (B0098/Parties/Ampliation.lean)

\begin{proof}
(a) For $v\in X_{\Lambda\setminus S}$ let $J_v$ be the matrix with rows indexed by $X_\Lambda$ and columns by $X_S$,
$J_v(x,u)=1$ if $x=u\sqcup v$ and $0$ otherwise. Then $M_S=\sum_vJ_v^*MJ_v$, a sum of positive semidefinite
matrices if $M$ is one; the trace is a sum over $X_\Lambda$ written through the bijection
$(u,v)\mapsto u\sqcup v$; and $M\mapsto M_S$ is linear.

(b) $(\mathrm{amp}_S(C)M\mathrm{amp}_S(D)^*)(u\sqcup v,u'\sqcup v)=\sum_{s,s'}C(u,s)M(s\sqcup v,s'\sqcup v)\overline{D(u',s')}$, and
summing over $v$ gives the first identity; the trace identity is the same computation. Since
$\mathrm{amp}_S(C)^*\mathrm{amp}_S(C)=\mathrm{amp}_S(C^*C)$ and $\mathrm{amp}_S(I)=I$, $I-\mathrm{amp}_S(C)^*\mathrm{amp}_S(C)=\mathrm{amp}_S(I-C^*C)$, and
$\langle y,\mathrm{amp}_S(Z)y\rangle=\sum_v\langle y_v,Zy_v\rangle$ with $y_v(u)=y(u\sqcup v)$.

(c) Let $x\in\mathbb C^{X_T}$ and $E=xx^*$. By (b) for $T$,
$\langle x,(M_T-M'_T)x\rangle=\operatorname{Tr}(\mathrm{amp}_T(E)(M-M'))=\operatorname{Tr}(\mathrm{amp}_T(E)M)-\operatorname{Tr}(\mathrm{amp}_S(C)^*\mathrm{amp}_T(E)\mathrm{amp}_S(C)M)$.
Since $S$ and $T$ are disjoint, $\mathrm{amp}_T(E)$ and $\mathrm{amp}_S(C)$ act on different coordinates and commute, so
this is $\operatorname{Tr}(PM)$ with $P=\mathrm{amp}_T(E)\mathrm{amp}_S(I-C^*C)$, a product of two commuting positive semidefinite
matrices, $P=(\mathrm{amp}_T(E)^{1/2}\mathrm{amp}_S(I-C^*C)^{1/2})(\mathrm{amp}_T(E)^{1/2}\mathrm{amp}_S(I-C^*C)^{1/2})^*$. Hence the value is $\ge0$
by \cref{lem:spec}(e).

(d) Let $C'=C\otimes I_{T\setminus S}$ on $X_T$, so that $\mathrm{amp}_S(C)=\mathrm{amp}_T(C')$. By (b) for $T$, $M'_T=C'M_TC'$, and
$cI-C'M_TC'=C'(cI-M_T)C'+c(I-C'^2)$, where $I-C'^2$ is positive semidefinite because $0\le C'\le I$.

(e) For $T\subseteq S$, the marginal on $T$ is the marginal on $T$ of the marginal on $S$, read in the parties
of $S$; apply (a) to $N_S-M_S$ within $S$.
\end{proof}

We use the trace-distance ball of each
original marginal to bound its clipping loss. The global purified distance is estimated directly from
the factors, without assuming the corresponding global trace-distance bound. The members of the family
are treated one at a time, a largest first, by the filter $\mathrm{amp}_S(\gamma_{a_S}(\omega))$ built from the
marginal $\omega=(R_0)_S$ of the original matrix. Two invariants carry the induction. The first is
domination: after each filter, the marginals of the current matrix on the members still to be treated
lie below the marginals of $R_0$, so that the clipping loss of a later filter is still measured on
$R_0$. The second is persistence: a cap $cI$ already reached on a set $T$ survives every later filter,
because each later member is contained in $T$, where the filter is a contraction between $0$ and $I$,
or disjoint from $T$, where it only lowers the marginal on $T$.

For a square matrix $Z$ on $X_\Lambda$ with $\operatorname{Tr}ZZ^*\le1$ let $r(Z)=\sqrt{1-\operatorname{Tr}ZZ^*}$, and for two
such matrices let $d(Y,Z)=\sqrt{\|Y-Z\|_F^2+(r(Y)-r(Z))^2}$, the Euclidean distance of $(Y,r(Y))$ and
$(Z,r(Z))$ in the direct sum of the matrices with the Frobenius norm and the real line; so
$d(Y,Z')\le d(Y,Z)+d(Z,Z')$. If $I-N^*N$ is positive semidefinite, then
$\operatorname{Tr}(NY(NY)^*)=\operatorname{Re}\operatorname{Tr}(N^*N\,YY^*)\le\operatorname{Tr}YY^*$ by \cref{lem:spec}(e), so
$r(NY)$ is defined whenever $r(Y)$ is, and $r(NY)\ge r(Y)$.

\begin{proposition}\label{prop:laminar}
Let $R_0$ be a positive semidefinite matrix on $X_\Lambda$, $a_S\ge0$ for every $S\subseteq\Lambda$, $\mathcal F$ a
laminar family of subsets of $\Lambda$, and $Y$ a matrix on $X_\Lambda$ with $\operatorname{Tr}YY^*\le1$ such that
$(R_0)_S-(YY^*)_S$ is positive semidefinite for every $S\in\mathcal F$. Then there is a matrix $N$ on $X_\Lambda$
with $I-N^*N$ positive semidefinite such that $M'=NY(NY)^*$ satisfies:
\begin{enumerate}[label=(\roman*)]
\item $a_SI-M'_S$ is positive semidefinite for every $S\in\mathcal F$;
\item for every $T\subseteq\Lambda$ and $c\ge0$ such that every $S\in\mathcal F$ satisfies $S\subseteq T$ or
$S\cap T=\emptyset$, if $cI-(YY^*)_T$ is positive semidefinite, then so is $cI-M'_T$;
\item $d(Y,NY)\le\sum_{S\in\mathcal F}\sqrt{2L_{a_S}((R_0)_S)}$.
\end{enumerate}
\end{proposition}
% Lean: filtering, pairDistance, pairDistance_triangle, frobeniusNorm_sub_sq (B0098/Parties/Filtering.lean)

\begin{proof}
We argue by induction on $|\mathcal F|$, for all $Y$ at once and with the same $R_0$ and $a_S$. If $\mathcal F$
is empty, $N=I$ works, with $d(Y,Y)=0$.

Let $\mathcal F$ be nonempty, choose $S\in\mathcal F$ of maximal cardinality, and let $\omega=(R_0)_S$, the
marginal of the given matrix $R_0$, $C=\gamma_{a_S}(\omega)$, $U=\mathrm{amp}_S(C)$ and $Z=UY$. By \cref{lem:clip}(b),
$C$ and $I-C$ are positive semidefinite, so $C^*C=C^2\le I$ and $I-U^*U$ is positive semidefinite by
\cref{lem:local}(b); in particular $\operatorname{Tr}ZZ^*\le\operatorname{Tr}YY^*\le1$. By \cref{lem:local}(b),
$(ZZ^*)_S=C(YY^*)_SC$. The filter $C$ is built from $\omega$ and need not commute with the current
marginal $(YY^*)_S$; only congruences by $C$ are used below.

We first establish the two invariants. Since $\omega-(YY^*)_S$ is positive semidefinite, so is $C(\omega-(YY^*)_S)C$, and with
\cref{lem:clip}(b)
\[
\omega-(ZZ^*)_S=(\omega-C\omega C)+C(\omega-(YY^*)_S)C,\qquad
a_SI-(ZZ^*)_S=(a_SI-C\omega C)+C(\omega-(YY^*)_S)C
\]
are positive semidefinite. Let $B\in\mathcal F\setminus\{S\}$. By laminarity $B\subseteq S$, $S\subseteq B$ or
$B\cap S=\emptyset$, and $S\subseteq B$ would give $B=S$ by maximality of $|S|$; so $B\subseteq S$ or $B\cap S=\emptyset$.
If $B\subseteq S$, then $(R_0)_B-(ZZ^*)_B$ is positive semidefinite by \cref{lem:local}(e) applied to the first
display. If $B\cap S=\emptyset$, then $(R_0)_B-(ZZ^*)_B=((R_0)_B-(YY^*)_B)+((YY^*)_B-(ZZ^*)_B)$ is positive
semidefinite by hypothesis and \cref{lem:local}(c). So the first invariant, domination by the marginals
of the same $R_0$, holds for $Z$ and the laminar family $\mathcal F\setminus\{S\}$, and the induction hypothesis gives
$N'$ with $I-N'^*N'$ positive semidefinite and (i), (ii), (iii) for $\mathcal F\setminus\{S\}$, $Z$ and $M''=N'Z(N'Z)^*$.
Let $N=N'U$. Then $NY=N'Z$, $M'=M''$, and $I-N^*N=(I-U^*U)+U^*(I-N'^*N')U$ is positive semidefinite.

The second invariant is the persistence of scalar caps. (i) For $B\in\mathcal F\setminus\{S\}$ it is (i) of the
induction hypothesis. For $S$, every member of $\mathcal F\setminus\{S\}$ is contained in $S$ or disjoint from it,
and $a_SI-(ZZ^*)_S$ is positive semidefinite, so (ii) of the induction hypothesis with $T=S$ and $c=a_S$
gives that $a_SI-M'_S$ is positive semidefinite. (ii) Let $T$ and $c$ be as stated and $cI-(YY^*)_T$ positive
semidefinite. If $S\subseteq T$, then $cI-(ZZ^*)_T$ is positive semidefinite by \cref{lem:local}(d); if $S\cap T=\emptyset$,
then $cI-(ZZ^*)_T=(cI-(YY^*)_T)+((YY^*)_T-(ZZ^*)_T)$ is positive semidefinite by \cref{lem:local}(c). The members
of $\mathcal F\setminus\{S\}$ are contained in or disjoint from $T$, and (ii) of the induction hypothesis gives that
$cI-M'_T$ is positive semidefinite.

It remains to bound the distance. Expanding the square,
$\|Y-Z\|_F^2=\operatorname{Tr}YY^*+\operatorname{Tr}ZZ^*-2\operatorname{Re}\operatorname{Tr}(Y^*Z)$, and $r(Y)^2=1-\operatorname{Tr}YY^*$,
$r(Z)^2=1-\operatorname{Tr}ZZ^*$. Since $r(Z)\ge r(Y)\ge0$, $r(Y)r(Z)\ge r(Y)^2$, and
\[
d(Y,Z)^2=2-2\operatorname{Re}\operatorname{Tr}(Y^*Z)-2r(Y)r(Z)\le2\operatorname{Tr}YY^*-2\operatorname{Re}\operatorname{Tr}(UYY^*)
=2\operatorname{Re}\operatorname{Tr}((I-C)(YY^*)_S),
\]
by \cref{lem:local}(b) with $I-C$ in place of $C$. Since $I-C$ and $\omega-(YY^*)_S$ are positive semidefinite,
\cref{lem:spec}(e) and \cref{lem:clip}(b) give
$\operatorname{Re}\operatorname{Tr}((I-C)(YY^*)_S)\le\operatorname{Re}\operatorname{Tr}((I-C)\omega)\le L_{a_S}(\omega)$. Hence
$d(Y,Z)\le\sqrt{2L_{a_S}((R_0)_S)}$, and the triangle inequality for $d$ with (iii) of the induction hypothesis
gives $d(Y,NY)\le d(Y,Z)+d(Z,N'Z)\le\sum_{B\in\mathcal F}\sqrt{2L_{a_B}((R_0)_B)}$.
\end{proof}

\subsection{The classifications}\label{sec:classification}

The conventions are those of \cref{sec:setting}; $\Lambda$ is any finite set and $\mathcal F$ any
family of subsets of $\Lambda$; $c_0=2\cdot10^6$ and $q_n=e^{-n/c_0}$ for $n\in\mathbb N$. We suppress real
parts of traces of Hermitian matrices and of products of two Hermitian matrices. Other traces may be
complex. Simultaneous smoothing is that of \cref{def:simsmooth}.

\begin{proof}[Proof of \cref{thm:all}]
We first prove (b) and the sufficiency in (a). Let $\mathcal F$ be laminar, let $X_i$ be
finite sets, $\rho\in\mathcal S_\le(\mathcal H_\Lambda)$ and $\varepsilon>0$. For every $S\subseteq\Lambda$
the marginal $\rho_S$ lies in $\mathcal S_\le(\mathcal H_S)$ (\cref{lem:local}), and \cref{lem:clip}(a)
gives the number $a_S=\inf_{\tau\in\mathcal B^\Delta_\varepsilon(\rho_S)}\lambda_{\max}(\tau)$ with $a_S\ge0$
and $\sum_j(\lambda_j(\rho_S)-a_S)_+\le\varepsilon$. We apply \cref{prop:laminar} with $R_0=\rho$, these
numbers $a_S$ and $Y=\sqrt\rho$, for which $YY^*=\rho$, $\operatorname{Tr}YY^*\le1$ and
$(YY^*)_S=(R_0)_S$. It gives an operator $N$ with $N^*N\le I$ such that $\sigma=N\rho N^*=NY(NY)^*$ satisfies
$\sigma_S\le a_SI$ for every $S\in\mathcal F$ and
\[
d(Y,NY)\le\sum_{S\in\mathcal F}\Bigl(2\sum_j(\lambda_j(\rho_S)-a_S)_+\Bigr)^{1/2}\le|\mathcal F|\sqrt{2\varepsilon}.
\]
The matrix $\sigma$ is positive semidefinite, and
$\operatorname{Tr}\sigma=\operatorname{Tr}\rho-\operatorname{Tr}((I-N^*N)\rho)\le\operatorname{Tr}\rho\le1$, since
the trace of a product of two positive semidefinite matrices is nonnegative; so
$\sigma\in\mathcal S_\le(\mathcal H_\Lambda)$. Put $Z=NY$, $r(Y)=(1-\operatorname{Tr}YY^*)^{1/2}$ and
$r(Z)=(1-\operatorname{Tr}ZZ^*)^{1/2}$. By \cref{lem:spec}(i) for the square factors $Y$ of $\rho$
and $Z$ of $\sigma$, $|\operatorname{Tr}Y^*Z|\le\|\sqrt\rho\sqrt\sigma\|_1$, so the definition of $F$ gives
\[
F(\rho,\sigma)\ge\operatorname{Re}\operatorname{Tr}(Y^*Z)+r(Y)r(Z)=1-\tfrac12d(Y,Z)^2,
\]
where the equality is the expansion
$d(Y,Z)^2=\operatorname{Tr}YY^*+\operatorname{Tr}ZZ^*-2\operatorname{Re}\operatorname{Tr}(Y^*Z)+r(Y)^2+r(Z)^2-2r(Y)r(Z)$
together with $\operatorname{Tr}YY^*+r(Y)^2=\operatorname{Tr}ZZ^*+r(Z)^2=1$. Since $0\le F(\rho,\sigma)\le1$
(\cref{lem:spec}(j)),
\[
P(\rho,\sigma)^2=(1-F(\rho,\sigma))(1+F(\rho,\sigma))\le2(1-F(\rho,\sigma))\le d(Y,Z)^2,
\]
so $P(\rho,\sigma)\le|\mathcal F|\sqrt{2\varepsilon}$. Let $S\in\mathcal F$. If the basis of $\mathcal H_S$ is
nonempty, $\sigma_S\le a_SI$ gives $\lambda_{\max}(\sigma_S)\le a_S$ by \cref{lem:domin}(b); otherwise
$\lambda_{\max}(\sigma_S)=0\le a_S$. By \cref{lem:clip}(a),
$H_{\min}(S)_\sigma\ge H^{\varepsilon,\Delta}_{\min}(S)_\rho$. This proves (b). By \cref{lem:domin}(a),
$H^{\varepsilon,\Delta}_{\min}(S)_\rho\ge H^\varepsilon_{\min}(S)_\rho$, so the same $\sigma$ meets the
requirement of \cref{def:simsmooth} for the function $g$ with $g(\varepsilon)=|\mathcal F|\sqrt{2\varepsilon}$
for $\varepsilon\ge0$ and $g(\varepsilon)=0$ for $\varepsilon<0$, which is continuous with $g(0)=0$.

For the necessity in (a), suppose that simultaneous smoothing holds for $\mathcal F$ with a function $g$,
and that $S,T\in\mathcal F$ are neither nested nor disjoint. Choose $a\in S\cap T$, $b\in S\setminus T$ and
$c\in T\setminus S$; these are three distinct parties. Choose $\varepsilon>0$ with $g(\varepsilon)<\frac12$
and $n\in\mathbb N$ with $2b_n(\frac1{1000})\le\varepsilon^2$ and $q_n\le\frac34$. Every party is given
$X_i=\{0,1\}^{[n]}$, so that $\mathcal H_\Lambda$ is the space of $n$ copies of $\Lambda$ with one qubit per
party, as in \cref{sec:crossing}. We adjoin a party $*$ holding $n$ qubits, put $\Lambda^+=\Lambda\sqcup\{*\}$,
and let $\xi\in\mathcal H_{\Lambda^+}$ be the vector $\widehat\Omega_n$ of \cref{sec:crossing} for the parties
$a,b,c,*$ of $\Lambda^+$: in every copy the qubits of $a$, $b$, $c$ and $*$ carry $\Omega$ as the qubits $A$,
$B$, $C$ and $D$, and every other qubit carries $e_0$. Then $\|\xi\|=1$, and $\tau=\operatorname{Tr}_*\xi\xi^*$ is
a state on $\mathcal H_\Lambda$.

Let $E_S\colon\mathbb C^{\mathsf P_n}\to\mathcal H_S$ be the isometry that puts the first qubit of the pair of
copy $k$ at the party $a$ and the second at $b$, and $e_0^{\otimes n}$ at the other parties of $S$, and let
$E_T$ be defined in the same way with $c$ in place of $b$. Since $c$ and $*$ lie outside $S$, the partial
trace over $\Lambda^+\setminus S$ traces out the qubits $C$ and $D$ of every copy and the factors $e_0$
outside $S$, so $\tau_S=E_S(\rho_n)_{AB}E_S^*$; in the same way $\tau_T=E_T(\rho_n)_{AC}E_T^*$. By
\cref{lem:spectral}(d), $\tau_S=V\operatorname{diag}(p_J)V^*$ with $V=E_SU_n$, $V^*V=I$ and $\sum_Jp_J=1$, and by
\cref{lem:trunc}(a) the weight $\sum_{J:\,p_J>e^{-nR}}p_J$ is at most $b_n(\frac1{1000})\le\varepsilon^2/2$. So by
\cref{lem:trunc}(b) with $c=e^{-nR}$, every positive semidefinite $\sigma$ on $\mathcal H_\Lambda$ with
$H^\varepsilon_{\min}(\tau_S)\le H_{\min}(\sigma_S)$ has $e^{-nR}I-\sigma_S$ positive semidefinite, and the same
holds for $T$.
% Lean: extensionMatrix, extensionMatrix_conjTranspose_mul, copyLabels, embeddedState, pairEmbedding (B0098/Classification/Embedding.lean), marginal_embeddedState, marginal_embeddedState_eq_mul, isometry_extension_mul, sum_prod_weight (B0098/Classification/Decomposition.lean), embeddedState_cutAC, posSemidef_smul_one_sub_marginal, copiesEquiv, liftSet, insideCopies, marginalOn_submatrix_copiesEquiv, embeddedPow_eq, star_comp_dotProduct_submatrix_mulVec (B0098/Classification/Necessity.lean), trace_mul_diagonal_mul_conjTranspose (B0098/Matrix/Truncation.lean), trace_marginal (B0098/Parties/Basic.lean), trace_submatrix_equiv (B0098/Matrix/Functional.lean)

Simultaneous smoothing applied to $\tau$ and $\varepsilon$ gives $\sigma\in\mathcal S_\le(\mathcal H_\Lambda)$
with $P(\tau,\sigma)\le g(\varepsilon)<\frac12$ and $H_{\min}(X)_\sigma\ge H^\varepsilon_{\min}(X)_\tau$ for $X=S,T$,
so $e^{-nR}I-\sigma_S$ and $e^{-nR}I-\sigma_T$ are positive semidefinite. \Cref{lem:ext}, with $Y$ the set of
configurations of $\Lambda$, the nonempty set $Z=\{0,1\}^{[n]}$ of the strings of $*$ and $\psi=\xi$, gives a
positive semidefinite $\tilde\sigma$ on $\mathcal H_{\Lambda^+}$ with $\operatorname{Tr}_*\tilde\sigma=\sigma$,
$\operatorname{Tr}\tilde\sigma=\operatorname{Tr}\sigma\le1$ and
$\langle\xi,\tilde\sigma\xi\rangle\ge\|\sqrt\tau\sqrt\sigma\|_1^2=F(\tau,\sigma)^2$, the equality because
$\operatorname{Tr}\tau=1$. Since $*\notin S\cup T$, $\tilde\sigma_S=\sigma_S$ and $\tilde\sigma_T=\sigma_T$. The sets
$S,T\subseteq\Lambda^+$ and the parties $a,b,c,*$ satisfy the hypotheses of \cref{thm:crossing}, and its test
(ii) holds for $\tilde\sigma$, so $\langle\xi,\tilde\sigma\xi\rangle\le q_n\le\frac34$. Hence
$F(\tau,\sigma)^2\le\frac34$ and $P(\tau,\sigma)=(1-F(\tau,\sigma)^2)^{1/2}\ge\frac12>g(\varepsilon)$, a
contradiction.
\end{proof}

We turn to \cref{thm:pure}, stated in the introduction. For $S\subseteq\Lambda$ write
$S^c=\Lambda\setminus S$. For $S,T\subseteq\Lambda$ the four sets $S^c\cap T$, $S^c\setminus T$,
$T\setminus S^c$, $\Lambda\setminus(S^c\cup T)$ are $T\setminus S$, $\Lambda\setminus(S\cup T)$, $S\cap T$,
$S\setminus T$, so replacing a set by its complement permutes the four sets of the pair, and $S^c$
crosses $T$ exactly when $S$ crosses $T$.

\begin{lemma}[complements]\label{lem:reroot}
Let $r\in\Lambda$, and for $S\subseteq\Lambda$ let $\kappa_r(S)=S^c$ if $r\in S$ and $S\ne\Lambda$, and
$\kappa_r(S)=S$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item If no two members of $\mathcal F$ cross, then the family
$\kappa_r(\mathcal F)=\{\kappa_r(S):S\in\mathcal F\}$ is laminar and $|\kappa_r(\mathcal F)|\le|\mathcal F|$.
\item If $\mathcal L$ is a laminar family of subsets of $\Lambda$ and every $S\in\mathcal F$ has $S\in\mathcal L$
or $S^c\in\mathcal L$, then no two members of $\mathcal F$ cross.
\end{enumerate}
Moreover every $S\in\mathcal F$ has $S\in\kappa_r(\mathcal F)$ or $S^c\in\kappa_r(\mathcal F)$, and $\kappa_r(S)$ is nonempty for every nonempty $S$.
\end{lemma}
% Lean: not_crossing_of_related, reroot_nonempty, reroot_mem (P0009Marginal/Reroot.lean), reroot, RerootLaminar (B0098/Classification/Basic.lean), reroot_laminar, crossing_reroot, reroot_eq_univ_or_notMem, crossing_compl_left, crossing_compl_right, crossing_comm (B0098/Parties/Complement.lean)

\begin{proof}
(a) The bound on the number of members holds for every image of $\mathcal F$. Every $S$ has
$\kappa_r(S)=\Lambda$ or $r\notin\kappa_r(S)$, and $\kappa_r(S)\in\{S,S^c\}$. Let $S,T\in\mathcal F$. If
$\kappa_r(S)=\Lambda$ or $\kappa_r(T)=\Lambda$, one image contains the other. Otherwise $r$ lies in neither
image, so $\Lambda\setminus(\kappa_r(S)\cup\kappa_r(T))$ is nonempty, and the images do not cross, because they
cross exactly when $S$ and $T$ do. So one of their other three sets is empty, and they are nested or
disjoint. (b) For $S,T\in\mathcal F$ choose $S'\in\{S,S^c\}\cap\mathcal L$ and $T'\in\{T,T^c\}\cap\mathcal L$; as $S'$
and $T'$ are nested or disjoint they do not cross, and neither do $S$ and $T$. The last sentence holds since
$\kappa_r(S)$ is $S$ or $S^c$, and $\kappa_r(S)=S^c$ only if $S\ne\Lambda$.
\end{proof}

\begin{proof}[Proof of \cref{thm:pure}]
We first prove (b) and the sufficiency in (a). Let $\mathcal L$ be a laminar family of subsets of $\Lambda$
such that every $S\in\mathcal F$ has $S\in\mathcal L$ or $S^c\in\mathcal L$, let $X_i$ be finite sets,
$\psi\in\mathcal H_\Lambda$ with $\|\psi\|\le1$ and $\varepsilon>0$. Then $\rho=\psi\psi^*\in\mathcal S_\le(\mathcal H_\Lambda)$,
and \cref{thm:all}(b) for $\mathcal L$ gives $N$ with $N^*N\le I$,
$P(\rho,N\rho N^*)\le|\mathcal L|\sqrt{2\varepsilon}$ and
$H_{\min}(S')_{N\rho N^*}\ge H^{\varepsilon,\Delta}_{\min}(S')_\rho$ for every $S'\in\mathcal L$. Put
$\varphi=N\psi$. Then $\varphi\varphi^*=N\rho N^*$ and
$\|\varphi\|^2=\operatorname{Tr}(N^*N\rho)\le\|\psi\|^2$. Let $S\in\mathcal F$. If $S\in\mathcal L$, the target
on $S$ is met. If $S^c\in\mathcal L$, \cref{lem:compl} for $\varphi$ and for $\psi$ gives
\[
H_{\min}(S)_{\varphi\varphi^*}=H_{\min}(S^c)_{\varphi\varphi^*}\ge H^{\varepsilon,\Delta}_{\min}(S^c)_{\psi\psi^*}=H^{\varepsilon,\Delta}_{\min}(S)_{\psi\psi^*}.
\]
So there is $\varphi$ with $\|\varphi\|\le\|\psi\|$, $P(\psi\psi^*,\varphi\varphi^*)\le|\mathcal L|\sqrt{2\varepsilon}$ and
$H_{\min}(S)_{\varphi\varphi^*}\ge H^{\varepsilon,\Delta}_{\min}(S)_{\psi\psi^*}$ for every $S\in\mathcal F$. If no two
members of $\mathcal F$ cross and $r\in\Lambda$, the family $\mathcal L=\kappa_r(\mathcal F)$ qualifies by
\cref{lem:reroot}(a), and the same holds with $|\kappa_r(\mathcal F)|\sqrt{2\varepsilon}\le|\mathcal F|\sqrt{2\varepsilon}$; if
$\Lambda=\emptyset$, $\mathcal F$ is laminar and we take $\mathcal L=\mathcal F$. This proves (b). The competitor
$\varphi\varphi^*$ lies in $\mathcal S_\le(\mathcal H_\Lambda)$, and by \cref{lem:domin}(a) it meets the targets
$H^\varepsilon_{\min}(S)_{\psi\psi^*}$, with the function $g$ of the proof of \cref{thm:all}.
% Lean: pure_smoothing_related, thm_pure_reroot (P0009Marginal/Reroot.lean)

For the necessity in (a), suppose that simultaneous smoothing holds for $\mathcal F$ on pure states with a
function $g$, and that $S,T\in\mathcal F$ cross. Choose $a\in S\cap T$, $b\in S\setminus T$,
$c\in T\setminus S$ and $d\in\Lambda\setminus(S\cup T)$, and choose $\varepsilon$, $n$ and the sets $X_i$ as in
the proof of \cref{thm:all}. Let $\xi\in\mathcal H_\Lambda$ be the vector $\widehat\Omega_n$ of \cref{sec:crossing}
for $a,b,c,d$, a unit vector. Since $c,d\notin S$ and $b,d\notin T$, the computation in the proof of
\cref{thm:all} gives $(\xi\xi^*)_S=E_S(\rho_n)_{AB}E_S^*$ and $(\xi\xi^*)_T=E_T(\rho_n)_{AC}E_T^*$. The requirement for
$\psi=\xi$ gives $\sigma\in\mathcal S_\le(\mathcal H_\Lambda)$ with $P(\xi\xi^*,\sigma)\le g(\varepsilon)<\frac12$ that
meets the targets on $S$ and $T$, so, as there, it passes the two operator tests, and \cref{thm:crossing}(ii)
gives $\langle\xi,\sigma\xi\rangle\le q_n\le\frac34$. By \cref{lem:pure}(a),
$F(\xi\xi^*,\sigma)^2=\langle\xi,\sigma\xi\rangle\le\frac34$, so $P(\xi\xi^*,\sigma)\ge\frac12$, a contradiction.
% Lean: pureEmbeddedState, marginal_pureEmbeddedState, unswapEquiv, embeddedPow_eq_pureEmbeddedState, marginalOn_unswap (B0098/Classification/PureStates.lean)
\end{proof}

The balls of states give the same classifications. With the targets $H^{\varepsilon,1}_{\min}$, laminarity is
equivalent to simultaneous smoothing, for inputs in $\mathcal S_\le(\mathcal H_\Lambda)$ and for inputs of trace
one, and the absence of crossing pairs is equivalent to simultaneous smoothing on pure states, for
$\|\psi\|\le1$ and for $\|\psi\|=1$; the outputs are as in \cref{def:simsmooth}. The sufficiency follows from
\cref{thm:all,thm:pure}, since $H^{\varepsilon,1}_{\min}\le H^\varepsilon_{\min}$ (\cref{lem:domin}(a)). For the
necessity, the inputs $\tau$ and $\xi\xi^*$ above have trace one; with $n$ also so large that
$b_n(\frac1{2000})\le\min\{\varepsilon^2,\frac12\}$ and $n\ge2000\log2$, the normalised truncation of
\cref{lem:trunc}(b) of $\tau_S=E_S(\rho_n)_{AB}E_S^*$ and of $\tau_T$ at the level $e^{-n(h-1/2000)}$ lies in the
balls of states and has largest eigenvalue at most $2e^{-n(h-1/2000)}\le e^{-nR}$, so the targets
$H^{\varepsilon,1}_{\min}$ give the same operator tests.
% Lean: thm_all_normalised, thm_all_normalised_balls, laminar_of_normalised_balls, thm_pure_normalised, thm_pure_normalised_balls, not_crossing_of_normalised_balls (P0009Marginal/Normalised.lean)

\subsubsection*{Consequences for the conjectures}

In the following the four parties $A$, $B$, $C$, $D$ each hold the space $\mathbb C^{\{0,1\}^{[n]}}$ of $n$
merged qubits, matrices on $\mathsf W_n$ are operators on the tensor product of these spaces, and
$\sigma_{AB}$, $\sigma_{AC}$ are the marginals of \cref{sec:setting}, as in \cref{sec:crossing}. The state
$\rho_n=\Omega_n\Omega_n^*$ is normalised (\cref{lem:spectral}(e)), and $n_0(\varepsilon)$ is given by
\eqref{eq:n0}. Let $\tau_n=\operatorname{Tr}_D\rho_n$, the matrix on the maps $[n]\to\{0,1\}^3$ with
$\tau_n(x,y)=\sum_{w\in\{0,1\}^{[n]}}\rho_n((x,w),(y,w))$, where $(x,w)\in\mathsf W_n$ has the word $x_kw_k$ in
copy $k$; it is a matrix of the three parties $A$, $B$, $C$, each holding $n$ merged qubits, and for a matrix
$\sigma$ on these maps, $\sigma_{AB}$ and $\sigma_{AC}$ are obtained by summing over the strings of $C$,
respectively of $B$. The matrix $\tau_1$ has rank greater than one: $\tau_1=M_1M_1^*$ with
$M_1(x,d)=\Omega(xd)$, and the column $d=0$ of $M_1$ is nonzero exactly at the three words with two
letters $1$, the column $d=1$ exactly at the three words with one letter $1$, so the two columns are
linearly independent.
% Lean: traceD_rhoPow_one_ne_vecMulVec, sum_fin_one_fin_two, cubeRoot_ne_zero (P0009Marginal/Rank.lean)

\begin{corollary}\label{cor:df}
Let $\varepsilon>0$. In (a)--(d), $\sigma$ is a matrix on four parties, and in (e)--(g) on the three parties
$A$, $B$, $C$.
\begin{enumerate}[label=(\alph*)]
\item If $n\ge n_0(\varepsilon)$, every $\sigma\in\mathcal S_\le$ with
$H_{\min}(X)_\sigma\ge H^{\varepsilon,1}_{\min}(X)_{\rho_n}$ for $X=AB$ and $X=AC$ satisfies
\[
F(\rho_n,\sigma)^2\le q_n,\qquad P(\rho_n,\sigma)\ge\sqrt{1-q_n},\qquad\Delta(\rho_n,\sigma)\ge1-q_n .
\]
\item If $n\ge n_0(\varepsilon)$, the same holds for every $\sigma\in\mathcal S_\le$ with
$H_{\min}(X)_\sigma\ge H^\varepsilon_{\min}(X)_{\rho_n}$ for $X=AB$ and $X=AC$. If moreover $\gamma<1$ and
$n>c_0\log(1/(1-\gamma^2))$, no $\sigma\in\mathcal S_\le$ with $P(\rho_n,\sigma)\le\gamma$ satisfies these two
inequalities.
\item For every $\delta<\frac1{1000}$ there is $N\in\mathbb N$ such that for every $n\ge N$ every
$\sigma\in\mathcal S_\le$ with $H_{\min}(X)_\sigma\ge H^{\varepsilon,1}_{\min}(X)_{\rho_n}-n\delta$ for $X=AB$ and
$X=AC$ satisfies the three bounds of (a).
\item Let $\delta<\frac1{1000}$ and let $(L_n)_{n\in\mathbb N}$ be real numbers with $L_n\le n\delta$ for infinitely
many $n$. Then for infinitely many $n$ every $\sigma\in\mathcal S_\le$ with
$H_{\min}(X)_\sigma\ge H^{\varepsilon,1}_{\min}(X)_{\rho_n}-L_n$ for $X=AB$ and $X=AC$ satisfies the three bounds
of (a).
\item If $n\ge n_0(\varepsilon)$, every $\sigma\in\mathcal S_\le$ with
$H_{\min}(X)_\sigma\ge H^{\varepsilon,1}_{\min}(X)_{\tau_n}$ for $X=AB$ and $X=AC$ satisfies
\[
F(\tau_n,\sigma)\le e^{-n/4000000},\qquad P(\tau_n,\sigma)\ge\sqrt{1-q_n},\qquad
\Delta(\tau_n,\sigma)\ge1-e^{-n/4000000}.
\]
\item If $n\ge n_0(\varepsilon)$, the same holds for every $\sigma\in\mathcal S_\le$ with
$H_{\min}(X)_\sigma\ge H^\varepsilon_{\min}(X)_{\tau_n}$ for $X=AB$ and $X=AC$. If moreover $\gamma<1$ and
$n>c_0\log(1/(1-\gamma^2))$, no $\sigma\in\mathcal S_\le$ with $P(\tau_n,\sigma)\le\gamma$ satisfies these two
inequalities.
\item For every $\delta<\frac1{1000}$ there is $N\in\mathbb N$ such that for every $n\ge N$ every
$\sigma\in\mathcal S_\le$ with $H_{\min}(X)_\sigma\ge H^{\varepsilon,1}_{\min}(X)_{\tau_n}-n\delta$ for $X=AB$ and
$X=AC$ satisfies the three bounds of (e).
\end{enumerate}
\end{corollary}
% Lean: cor_df_slack, cor_df_losses, slack_cap, cor_mixed_slack (P0009Marginal/Slack.lean), witness_four_parties, witness_distances, posSemidef_smul_one_sub_pairMarginal (B0098/Classification/Consequences.lean), WitnessFourParties, WitnessThreeParties, Config3, traceD, marginal3, cut3AB, cut3AC (B0098/Classification/Basic.lean), witness_three_parties, marginal3_eq_pairMarginal, marginal3_traceD, traceD_rhoPow, trace_traceD, threePartyFactor, wordEquiv (B0098/Classification/ThreeParties.lean), cor_df, cor_df_excl, cor_mixed, cor_mixed_excl, not_le_of_log_lt, lt_sqrt_of_log_lt, smoothMinEntropyNormalised_le (P0009Marginal/Corollaries.lean)

\begin{proof}
(a) By \cref{lem:trunc}(c), $H^{\varepsilon,1}_{\min}(X)_{\rho_n}\ge nR$ for $X=AB,AC$, so $H_{\min}(X)_\sigma\ge nR$,
and \cref{lem:domin}(b) gives that $e^{-nR}I-\sigma_X$ is positive semidefinite, the basis $\mathsf P_n$ being
nonempty. By \cref{thm:main}(ii), $O=\langle\Omega_n,\sigma\Omega_n\rangle\le q_n$, and \cref{lem:pure}(a),(b)
for the unit vector $\Omega_n$ give $F(\rho_n,\sigma)^2=O$, $P(\rho_n,\sigma)^2=1-O$ and $\Delta(\rho_n,\sigma)\ge1-O$.

(b) By \cref{lem:domin}(a), the hypotheses of (b) imply those of (a). If $0\le\gamma<1$ and
$n>c_0\log(1/(1-\gamma^2))$, then $q_n<1-\gamma^2$ and $P(\rho_n,\sigma)\ge\sqrt{1-q_n}>\gamma$; if $\gamma<0$,
then $P(\rho_n,\sigma)\ge0>\gamma$.

(c) Put $\theta=(\frac1{1000}-\delta)/2>0$ and choose $N$ with $b_n(\theta)\le\min\{\varepsilon^2,\frac12\}$ and
$n\theta\ge\log2$ for $n\ge N$. Let $n\ge N$, $X\in\{AB,AC\}$, $c=e^{-n(h-\theta)}$ and
$\vartheta=\sum_{J:\,p_J>c}p_J\le b_n(\theta)$ (\cref{lem:trunc}(a)). By \cref{lem:spectral}(d),
$(\rho_n)_X=U_n\operatorname{diag}(p_J)U_n^*$, and the third claim of \cref{lem:trunc}(b) gives a normalised
$\Gamma$ with $P((\rho_n)_X,\Gamma)\le\sqrt\vartheta\le\varepsilon$ and $\lambda_{\max}(\Gamma)\le c/(1-\vartheta)\le2c$.
So $H^{\varepsilon,1}_{\min}(X)_{\rho_n}\ge n(h-\theta)-\log2$ by \cref{lem:domin}(b), and
$H_{\min}(X)_\sigma\ge n(h-\theta-\delta)-\log2=nR+n\theta-\log2\ge nR$. The rest is as in (a).

(d) Let $N$ be given by (c). For each of the infinitely many $n\ge N$ with $L_n\le n\delta$ the hypotheses of
(c) hold.

(e) Summing over the strings of $D$ and then over those of $C$, respectively $B$, gives
$(\tau_n)_{AB}=(\rho_n)_{AB}$, $(\tau_n)_{AC}=(\rho_n)_{AC}$ and $\operatorname{Tr}\tau_n=1$. As in (a), $e^{-nR}I-\sigma_{AB}$
and $e^{-nR}I-\sigma_{AC}$ are positive semidefinite. \Cref{lem:ext}, with $Y$ the set of maps
$[n]\to\{0,1\}^3$, the nonempty set $Z$ of the strings of $D$ and $\psi(x,w)=\Omega_n((x,w))$, for which
$\operatorname{Tr}_Z\psi\psi^*=\tau_n$, gives a positive semidefinite $\tilde\sigma$ on $\mathsf W_n$ with
$\operatorname{Tr}_Z\tilde\sigma=\sigma$, $\operatorname{Tr}\tilde\sigma\le1$ and
$\langle\Omega_n,\tilde\sigma\Omega_n\rangle\ge F(\tau_n,\sigma)^2$. Its marginals on $AB$ and $AC$ are those of
$\sigma$, so \cref{thm:main}(ii) gives $F(\tau_n,\sigma)^2\le q_n$, that is
$F(\tau_n,\sigma)\le e^{-n/4000000}$. Hence $P(\tau_n,\sigma)^2=1-F(\tau_n,\sigma)^2\ge1-q_n$, and
$\Delta(\tau_n,\sigma)\ge1-F(\tau_n,\sigma)$ by \eqref{eq:DF}.

(f) As (b), with $\tau_n$ in place of $\rho_n$. (g) Since $(\tau_n)_X=(\rho_n)_X$, the proof of (c) makes
$e^{-nR}I-\sigma_{AB}$ and $e^{-nR}I-\sigma_{AC}$ positive semidefinite, and the proof of (e) continues from there.
\end{proof}

Conjecture 3.2.7 of Dutil \cite[Section~3.2.4, p.~71]{dutil2011} asks, for $n$ copies of a multipartite
state $\psi$, every $\varepsilon>0$, numbers $\delta_T>0$ for the nonempty sets $T$ of parties and all
sufficiently large $n$, for a state $\Psi$ with $\|\Psi-\psi^{\otimes n}\|_1\le\nu(\varepsilon)$ and
$\operatorname{Tr}[(\Psi_T)^2]\le(1-\mu(\varepsilon))^{-2}2^{-n(S(T)_\psi-\delta_T)}$ for all these $T$, where $\nu(\varepsilon)$ and
$\mu(\varepsilon)$ vanish as $\varepsilon\to0$, $\|\cdot\|_1$ is the trace norm and $S(T)_\psi$ is the von Neumann
entropy of the marginal on $T$ in bits.

\begin{corollary}\label{cor:dutil}
Let $\psi=\Omega\Omega^*$ on the four parties $A$, $B$, $C$, $D$, so that $\psi^{\otimes n}=\rho_n$ and
$S(AB)_\psi=S(AC)_\psi=h/\log2$ (\cref{rem:spectra}(d)). Let $\mu<1$, $\delta\in\mathbb R$ and $n\in\mathbb N$
with $2\log(1/(1-\mu))\le n(\frac1{1000}-\delta\log2)$, and let $\Psi$ be a positive semidefinite matrix on
four parties with $\operatorname{Tr}[(\Psi_T)^2]\le(1-\mu)^{-2}2^{-n(S(T)_\psi-\delta)}$ for $T=AB$ and $T=AC$. If
$\operatorname{Tr}\Psi=1$, then $\|\Psi-\psi^{\otimes n}\|_1\ge2(1-q_n)$. For $\Psi$ of any trace,
$\|\Psi-\psi^{\otimes n}\|_1\ge1-\max\{1,\operatorname{Tr}\Psi\}\,q_n$.
\end{corollary}
% Lean: cor_dutil_log, cor_dutil_log_normalised, purity_cap_of_log, overlap_le_of_log (P0009Marginal/Corollaries.lean), PurityBits (B0098/Classification/Basic.lean), pairMarginal_smul (B0098/Classification/Consequences.lean), marginal_entropy (B0098/Classification/Entropy.lean)

\begin{proof}
The logarithm of the purity bound is $2\log(1/(1-\mu))-nh+n\delta\log2\le-nR$, by the condition on $n$. Let
$t=\max\{1,\operatorname{Tr}\Psi\}$ and $\Psi'=\Psi/t$. Then $\Psi'$ is positive semidefinite with
$\operatorname{Tr}\Psi'\le1$ and $\operatorname{Tr}[(\Psi'_T)^2]=t^{-2}\operatorname{Tr}[(\Psi_T)^2]\le e^{-nR}$ for
$T=AB,AC$, so \cref{thm:main}(i) gives $\langle\Omega_n,\Psi\Omega_n\rangle\le tq_n$, and \cref{lem:pure}(c) gives
$\|\Psi-\psi^{\otimes n}\|_1\ge1-tq_n$. If $\operatorname{Tr}\Psi=1$, then $\Psi\in\mathcal S_\le$, $t=1$, and
\cref{lem:pure}(b) gives $\frac12\|\Psi-\rho_n\|_1=\Delta(\rho_n,\Psi)\ge1-q_n$, the two traces being equal.
\end{proof}

\subsubsection*{Typicality}

Let $X_i$, $i\in\Lambda$, be finite sets and $n\in\mathbb N$, and let the party $i$ hold the set $X_i^{[n]}$,
the $n$ copies of $i$ forming one party. A configuration $x$ of the parties in $T\subseteq\Lambda$ on $n$
copies is read copy by copy as $x(k)=(x_i(k))_{i\in T}$, $k\in[n]$. For a matrix $\rho$ on the
configurations of $\Lambda$, $\rho^{\otimes n}$ is that of \cref{def:smooth}(f),
$\rho^{\otimes n}(x,y)=\prod_{k\in[n]}\rho(x(k),y(k))$.

\begin{lemma}\label{lem:prodtail}
Let $\rho$ be a matrix on the configurations of $\Lambda$, $T\subseteq\Lambda$ and $n\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $(\rho^{\otimes n})_T(u,u')=\prod_{k\in[n]}\rho_T(u(k),u'(k))$ for all configurations $u,u'$ of $T$ on
$n$ copies.
\item If $\rho_T=U\operatorname{diag}(\mu)U^*$ for a square matrix $U$ and a real vector $\mu$, then
$(\rho^{\otimes n})_T=W\operatorname{diag}(p)W^*$ with $W_{u,J}=\prod_{k\in[n]}U_{u(k),J_k}$ and
$p_J=\prod_{k\in[n]}\mu_{J_k}$ for the maps $J$ from $[n]$ to the index set of $\mu$, and $W^*W=I$ if
$U^*U=I$. The same holds with $\rho$ and $\rho^{\otimes n}$ in place of $\rho_T$ and $(\rho^{\otimes n})_T$.
\item Let $\mu$ be a vector on a finite set with $\mu_j\ge0$ and $\sum_j\mu_j=1$, let $H=\sum_j\eta(\mu_j)$
and $d>0$. There is $t>0$ such that for every $n\in\mathbb N$, with $p_J$ as in (b),
\[
\sum_{J:\,p_J>e^{-n(H-d)}}p_J\le e^{-nt}.
\]
For all real $d$, $s$, $t$ with $s\ge0$ and $t\le-s(H-d)-\log\sum_j\mu_j^{1+s}$, the same inequality holds
for every $n\in\mathbb N$.
\end{enumerate}
\end{lemma}
% Lean: copyBasis, copyBasis_conjTranspose_mul, prod_entries_eq, marginal_tensorPow, marginal_tensorPow_eq, tensorPow_eq, sum_prod_eq_pow, tail_bound, mul_rpow_le_quadratic (B0098/Classification/Typicality.lean), tail_bound_chernoff (P0009Marginal/Chernoff.lean)

\begin{proof}
(a) A configuration of $\Lambda\setminus T$ on $n$ copies is a map $k\mapsto v(k)$, and the sum over these
maps of $\prod_k\rho(u(k)\sqcup v(k),u'(k)\sqcup v(k))$ factors by \eqref{eq:distr}. (b) Insert
$\rho_T(x,y)=\sum_jU_{x,j}\mu_j\overline{U_{y,j}}$ into (a) and expand by \eqref{eq:distr}; in the same way
$(W^*W)_{J,J'}=\prod_k(U^*U)_{J_k,J'_k}$. (c) Over the $j$ with $\mu_j>0$ put $A=\sum_j|\log\mu_j|$, $V=\sum_j\mu_j(\log\mu_j)^2$,
$s=\min\{1/(A+1),d/(2(V+1))\}$ and $t=sd/2$; by Markov's inequality for $p_J^s$ and \eqref{eq:distr} the sum
is at most $e^{ns(H-d)}g^n$ with $g=\sum_j\mu_j^{1+s}\le1-sH+sd/2$ (by $e^y\le1+y+y^2$ for
$y=s\log\mu_j\in[-1,0]$), and $g^n\le e^{n(g-1)}$ gives $e^{-nt}$. For the second claim the same
Markov bound with the given $s$ is $e^{ns(H-d)}g^n=e^{-n(-s(H-d)-\log g)}\le e^{-nt}$.
\end{proof}

\begin{theorem}\label{thm:laminar-typicality}
Let $\Lambda$ be a finite set, $X_i$ finite sets for $i\in\Lambda$ and $\delta>0$; for $n\in\mathbb N$ the
operators below act on $\bigotimes_{i\in\Lambda}\mathbb C^{X_i^{[n]}}$, the $n$ copies of each party forming one
party. In (a)--(c), $\rho$ is a positive semidefinite operator on $\mathcal H_\Lambda$ with
$\operatorname{Tr}\rho=1$, $\mathcal L$ is a laminar family of subsets of $\Lambda$, $S(T)_\rho=H(\rho_T)/\log2$ is
the von Neumann entropy of $\rho_T$ in bits, and $c_{T,n}=2^{-n(S(T)_\rho-\delta)}$.
\begin{enumerate}[label=(\alph*)]
\item For every $\varepsilon>0$ there is $N\in\mathbb N$ such that for every $n\ge N$ there is a positive
semidefinite $\Psi$ of trace one with $\|\Psi-\rho^{\otimes n}\|_1\le\varepsilon$ such that for every
$T\in\mathcal L$ both $\operatorname{Tr}[(\Psi_T)^2]\le c_{T,n}$ and $c_{T,n}I-\Psi_T$ is positive semidefinite.
\item For every $\varepsilon>0$ there is $N\in\mathbb N$ such that for every $n\ge N$ there is a positive
semidefinite $\Psi$ of trace one with $\|\Psi-\rho^{\otimes n}\|_1\le\varepsilon$ and
$\operatorname{Tr}[(\Psi_T)^2]\le c_{T,n}$ for every $T\in\mathcal L$.
\item There are $t>0$ and $N\in\mathbb N$ such that for every $n\ge N$ there is a positive semidefinite $\Psi$
of trace one with $\|\Psi-\rho^{\otimes n}\|_1\le2|\mathcal L|\sqrt{2e^{-nt}}$ and
$\operatorname{Tr}[(\Psi_T)^2]\le c_{T,n}$ for every $T\in\mathcal L$. The same holds for every real $t$
such that for every $T\in\mathcal L$ there is $s\ge0$ with
$t<-s(H(\rho_T)-\frac12\delta\log2)-\log\sum_j(\mu^T_j)^{1+s}$, where $\mu^T_j$ are the eigenvalues of $\rho_T$.
\item Let $\psi\in\mathcal H_\Lambda$ with $\|\psi\|=1$ and let $\mathcal K$ be a family of subsets of $\Lambda$ no
two members of which cross. For every $\varepsilon>0$ there is $N\in\mathbb N$ such that for every $n\ge N$
there is a unit vector $\varphi$ with $\|\varphi\varphi^*-(\psi\psi^*)^{\otimes n}\|_1\le\varepsilon$ and
$\operatorname{Tr}[((\varphi\varphi^*)_T)^2]\le2^{-n(S(T)_{\psi\psi^*}-\delta)}$ for every $T\in\mathcal K$.
\end{enumerate}
\end{theorem}
% Lean: R0229 (B0098/Verify.lean), Statements.LaminarTypicality, Statements.tensorPow, Statements.entropyOf, Statements.traceNorm (B0098/Statements/Main.lean), laminar_typicality, marginal_smul, re_trace_mul_self_le, re_trace_smul_mul_smul, two_mul_exp_le_rpow (B0098/Classification/Typicality.lean), thm_laminar_typicality (P0009Marginal/Theorems.lean), laminar_typicality_operator (P0009Marginal/Typicality.lean), laminar_typicality_rate (P0009Marginal/Rate.lean), laminar_typicality_chernoff (P0009Marginal/Chernoff.lean), pure_typicality (P0009Marginal/Pure.lean)

\begin{proof}
(a) and (b). Since $\operatorname{Tr}\rho=1$, every $X_i$ is nonempty. Put $m=|\mathcal L|$, $d=\delta\log2/2$,
$p_*=\min\{\varepsilon,1\}/4$ and $\varepsilon'=(p_*/(m+1))^2/2$. For $T\in\mathcal L$ the marginal $\rho_T$ is
positive semidefinite of trace one (\cref{lem:local}); let $\rho_T=U_T\operatorname{diag}(\mu^T)U_T^*$ with
$U_T^*U_T=I$, so that $H_T=H(\rho_T)=\sum_j\eta(\mu^T_j)$, and let $t_T>0$ be given by \cref{lem:prodtail}(c) for
$\mu^T$ and $d$. Let $N$ be the largest of $\lceil\log2/d\rceil$ and the numbers $\lceil-\log\varepsilon'/t_T\rceil$,
$T\in\mathcal L$, and let $n\ge N$, so that $nd\ge\log2$ and $e^{-nt_T}\le\varepsilon'$ for every $T\in\mathcal L$.

By \cref{lem:prodtail}(b), $R_n=\rho^{\otimes n}$ is positive semidefinite with $\operatorname{Tr}R_n=1$. By
\cref{thm:all}(b) for $\mathcal L$, the parties holding $X_i^{[n]}$, the input $R_n$ and the radius $\varepsilon'$, there
is $N'$ with $N'^*N'\le I$ such that $\sigma=N'R_nN'^*\in\mathcal S_\le$ has
$P(R_n,\sigma)\le m\sqrt{2\varepsilon'}\le p_*$ and $H_{\min}(T)_\sigma\ge H^{\varepsilon',\Delta}_{\min}(T)_{R_n}$ for
every $T\in\mathcal L$. Let $s=\operatorname{Tr}\sigma$. By \eqref{eq:DP},
$\frac12\|R_n-\sigma\|_1+\frac12(1-s)=\Delta(R_n,\sigma)\le p_*$, so $s\ge\frac12$. Put $\Psi=\sigma/s$, positive
semidefinite of trace one. Since $\Psi-R_n=(1/s-1)\sigma+(\sigma-R_n)$ and the first term is positive
semidefinite of trace norm $1-s$, \cref{lem:spec}(f) gives $\|\Psi-R_n\|_1\le(1-s)+2p_*\le4p_*\le\varepsilon$.

Let $T\in\mathcal L$ and $c_T=e^{-n(H_T-d)}$. By \cref{lem:prodtail}(b) for $\rho_T$,
$(R_n)_T=W\operatorname{diag}(p)W^*$ with $W^*W=I$ and $\sum_Jp_J=1$, and \cref{lem:trunc}(b) gives
$\Gamma\in\mathcal S_\le$ with $\Gamma\le c_TI$ and $\Delta((R_n)_T,\Gamma)\le\sum_{J:\,p_J>c_T}p_J\le e^{-nt_T}\le\varepsilon'$
(\cref{lem:prodtail}(c)). So $H_{\min}(\sigma_T)\ge H^{\varepsilon',\Delta}_{\min}((R_n)_T)\ge H_{\min}(\Gamma)$, and
\cref{lem:domin}(b) gives $\sigma_T\le c_TI$. Hence $\Psi_T=\sigma_T/s\le(c_T/s)I$ and
$\operatorname{Tr}[(\Psi_T)^2]\le c_T\operatorname{Tr}\sigma_T/s^2=c_T/s$, and
\[
c_T/s\le2e^{-n(H_T-d)}=e^{\log2-nH_T+n\delta\log2/2}\le e^{-nH_T+n\delta\log2}=c_{T,n},
\]
by $\log2\le nd$ and $S(T)_\rho=H_T/\log2$. This proves (a), and (b) follows.

(c) If $\mathcal L$ is empty, take $t=1$, $N=0$ and $\Psi=\rho^{\otimes n}$. Otherwise let $t=\min_{T\in\mathcal L}t_T$
and choose $N$ with $Nd\ge\log2$ and $m\sqrt{2e^{-Nt}}\le\frac14$. For $n\ge N$ run the construction with the
radius $e^{-nt}$ in place of $\varepsilon'$. By \eqref{eq:DP},
$(1-s)+\|R_n-\sigma\|_1=2\Delta(R_n,\sigma)\le2m\sqrt{2e^{-nt}}\le\frac12$, so $s\ge\frac12$ and
$\|\Psi-R_n\|_1\le2m\sqrt{2e^{-nt}}$; the purity bounds follow as before, since $e^{-nt_T}\le e^{-nt}$.
For a given $t$ as in the last sentence of (c): if $t\le0$, the first part gives it, since
$e^{-nt'}\le e^{-nt}$ for its rate $t'>0$; if $t>0$, the second claim of \cref{lem:prodtail}(c) with the
number $s$ of each $T$ bounds the tail sums by $e^{-nt}$, and the same argument applies.

(d) The vector $\psi^{\otimes n}$, $\psi^{\otimes n}(x)=\prod_k\psi(x(k))$, is a unit vector with
$\psi^{\otimes n}(\psi^{\otimes n})^*=(\psi\psi^*)^{\otimes n}$. Run the construction of (a) with $\mathcal K$, $m=|\mathcal K|$
and \cref{thm:pure}(b) for $\psi^{\otimes n}$ in place of \cref{thm:all}(b); it gives $\varphi'$ with $\|\varphi'\|\le1$ and
$\sigma=\varphi'\varphi'^*$, so $s=\|\varphi'\|^2$, and $\varphi=\varphi'/\|\varphi'\|$ has $\varphi\varphi^*=\Psi$.
\end{proof}

For prescribed numbers $\delta_T>0$, $T\in\mathcal L$, (b) holds with the bounds $2^{-n(S(T)_\rho-\delta_T)}$:
apply it with $\delta=\min_{T\in\mathcal L}\delta_T$, or $\delta=1$ if $\mathcal L$ is empty, and use that
$x\mapsto2^x$ is increasing.
% Lean: cor_typicality_slacks (P0009Marginal/Theorems.lean)

\section{A common quantum conditioning system}\label{sec:common}

\subsection{Operator and trace tests}\label{sec:cond}

In this subsection the two marginals $\sigma_{AB}$ and $\sigma_{AC}$ are compared with operators that
act on the $n$ copies of the common qubit $A$ and as the identity on the other qubit of the pair. The
notation $\mathsf W$, $\mathsf P$, $e_{AB}$, $e_{AC}$, $\mathsf W_n$, $\mathsf P_n$, $\Omega_n$, $\sigma_{AB}$,
$\sigma_{AC}$ and $R$ is that of \cref{sec:setting}. Let $\mathsf B_n$ be the set of maps $[n]\to\{0,1\}$,
which indexes the basis of the $n$ copies of one qubit; addition in $\{0,1\}$ is modulo $2$. For
$a\in\mathsf P_n$ let $a^{(0)},a^{(1)}\in\mathsf B_n$ be the maps $i\mapsto a_i(0)$ and $i\mapsto a_i(1)$; in
both cuts $a^{(0)}$ labels the copies of $A$, and $a^{(1)}$ labels the copies of $B$ in $\sigma_{AB}$ and
those of $C$ in $\sigma_{AC}$. For a map $e\colon\mathsf P\times\mathsf P\to\mathsf W$ and a matrix $\sigma$
on $\mathsf W_n$ let $\sigma_e$ be the matrix on $\mathsf P_n$ with
$\sigma_e(a,a')=\sum_{c\in\mathsf P_n}\sigma\bigl(e^n(a,c),e^n(a',c)\bigr)$, where $e^n(a,c)_i=e(a_i,c_i)$;
thus $\sigma_{e_{AB}}=\sigma_{AB}$ and $\sigma_{e_{AC}}=\sigma_{AC}$.

\begin{definition}[the conditioning operator and the conditional rate]\label{def:cond}
For a matrix $\tau$ on $\mathsf B_n$, the matrix $\tau\otimes I$ on $\mathsf P_n$ is
\[
(\tau\otimes I)(a,a')=\begin{cases}\tau\bigl(a^{(0)},a'^{(0)}\bigr)&\text{if }a_i(1)=a'_i(1)\text{ for every }i\in[n],\\
0&\text{otherwise.}\end{cases}
\]
Let
\[
R'=\tfrac12\log3-\tfrac1{1000}.
\]
\end{definition}
% Lean: Statements.tensorOne, Statements.conditionalRate (B0048/Statements/Main.lean)

\begin{theorem}\label{thm:cond}
Let $n\in\mathbb N$, let $\sigma$ be a matrix on $\mathsf W_n$ and let $\tau$ and $\tau'$ be matrices
on $\mathsf B_n$. Suppose that $\sigma$ is positive semidefinite with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$, that $\tau$ is positive semidefinite with
$\operatorname{Re}\operatorname{Tr}\tau\le1$, that $\tau'$ is positive semidefinite with
$\operatorname{Re}\operatorname{Tr}\tau'\le1$, and that the matrices
\[
e^{-nR'}(\tau\otimes I)-\sigma_{AB}\qquad\text{and}\qquad e^{-nR'}(\tau'\otimes I)-\sigma_{AC}
\]
are positive semidefinite. Then the overlap $\langle\Omega_n,\sigma\Omega_n\rangle$ is a real number and
$0\le\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-n/2000000}$.
\end{theorem}
% Lean: R0106 (B0048/Verify.lean), Statements.NoConditionalSmoothing (B0048/Statements/Main.lean), no_conditional_smoothing (B0048/Main.lean), thm_cond (P0009Conditional/Theorems.lean)

Let $X$ and $Z$ be the Pauli matrices on $\mathbb C^{\{0,1\}}$, $(Xv)(u)=v(u+1)$ and
$(Zv)(u)=(-1)^uv(u)$. For $k\in\{1,2,4\}$ and $s,t\in\mathsf B_n$ let $X^s$, respectively $Z^t$, be the
operator on the $n$ copies of $k$ qubits that applies $X^{\otimes k}$ to every copy $i$ with $s_i=1$,
respectively $Z^{\otimes k}$ to every copy $i$ with $t_i=1$, and the identity to the other copies; the three
cases are the spaces with the bases $\mathsf B_n$, $\mathsf P_n$ and $\mathsf W_n$. Both are real unitary
involutions. For a matrix $M$ on one of these spaces put $M^{s,t}=Z^tX^sMX^sZ^t$, that is
\[
M^{s,t}(x,y)=\chi_t(x)\,M(x+s,y+s)\,\chi_t(y),\qquad\chi_t(x)=\prod_{i\in[n]}(-1)^{t_i\pi(x_i)},
\]
where $x+s$ adds $s_i$ to every letter of the copy $x_i$ and $\pi(x_i)$ is the sum modulo $2$ of the
letters of $x_i$. The twirl of a matrix $\sigma$ on $\mathsf W_n$ is
$\mathcal T(\sigma)=4^{-n}\sum_{s,t\in\mathsf B_n}\sigma^{s,t}$.

\begin{lemma}[the twirl]\label{lem:ctwirl}
Let $n\in\mathbb N$ and $s,t\in\mathsf B_n$.
\begin{enumerate}[label=(\alph*)]
\item $X^{\otimes4}\Omega=Z^{\otimes4}\Omega=\Omega$, and $X^s\Omega_n=Z^t\Omega_n=\Omega_n$.
\item Let $Y$ be a finite set, $f_0,f_1\colon Y\to Y$ and $\varpi\colon Y\to\{0,1\}$, and for a matrix $M$ on
$Y^{[n]}$ let $M^{s,t}(x,y)=\chi_t(x)M(x^s,y^s)\chi_t(y)$ with $(x^s)_i=f_{s_i}(x_i)$ and
$\chi_t(x)=\prod_{i\in[n]}(-1)^{t_i\varpi(x_i)}$; on the three spaces, with $f_b$ adding $b$ to every letter and
$\varpi$ the sum of the letters, this is the matrix $M^{s,t}$ above. Then $(M-N)^{s,t}=M^{s,t}-N^{s,t}$ and
$(cM)^{s,t}=cM^{s,t}$ for all matrices $M$, $N$ on $Y^{[n]}$ and $c\in\mathbb R$, and $M^{s,t}$ is positive
semidefinite if $M$ is. For every matrix $\sigma$
on $\mathsf W_n$, $\operatorname{Tr}\sigma^{s,t}=\operatorname{Tr}\sigma$,
$\langle\Omega_n,\sigma^{s,t}\Omega_n\rangle=\langle\Omega_n,\sigma\Omega_n\rangle$,
$(\sigma^{s,t})_{AB}=(\sigma_{AB})^{s,t}$ and $(\sigma^{s,t})_{AC}=(\sigma_{AC})^{s,t}$.
\item The map $\tau\mapsto\tau\otimes I$ commutes with finite sums and with real multiples, $I\otimes I=I$,
and $(\tau\otimes I)^{s,t}=\tau^{s,t}\otimes I$ for every matrix $\tau$ on $\mathsf B_n$; if
$\operatorname{Tr}\tau$ is real, then $\sum_{s',t'\in\mathsf B_n}\tau^{s',t'}=2^n\operatorname{Tr}\tau\cdot I$. For
every map $e\colon\mathsf P\times\mathsf P\to\mathsf W$, the map $\sigma\mapsto\sigma_e$ commutes with finite
sums and with real multiples.
\item For every matrix $\sigma$ on $\mathsf W_n$, $\operatorname{Tr}\mathcal T(\sigma)=\operatorname{Tr}\sigma$ and
$\langle\Omega_n,\mathcal T(\sigma)\Omega_n\rangle=\langle\Omega_n,\sigma\Omega_n\rangle$, and $\mathcal T(\sigma)$ is
positive semidefinite if $\sigma$ is.
\item Let $e\colon\mathsf P\times\mathsf P\to\mathsf W$ and let $\sigma$ be a matrix on $\mathsf W_n$ with
$(\sigma^{s',t'})_e=(\sigma_e)^{s',t'}$ for all $s',t'\in\mathsf B_n$. Let $\tau$ be a positive semidefinite
matrix on $\mathsf B_n$ with $\operatorname{Re}\operatorname{Tr}\tau\le1$ and $c\ge0$ a real number such that
$c(\tau\otimes I)-\sigma_e$ is positive semidefinite. Then $2^{-n}cI-\mathcal T(\sigma)_e$ is positive
semidefinite. Moreover $e^{-nR}=2^{-n}e^{-nR'}$.
\end{enumerate}
\end{lemma}
% Lean: chi, flipBit, flipPair, flipWord, parityPair, parityWord, flipEach, phase, pauliConj, twirl, overlap, state_flipWord, chi_parityWord_mul_state, statePow_flipEach, phase_mul_statePow, pauliConj_posSemidef, pauliConj_sub, pauliConj_smul, trace_pauliConj, overlap_pauliConj, marginal_cutAB_pauliConj, marginal_cutAC_pauliConj, pauliConj_tensorOne, sum_pauliConj, tensorOne_one, tensorOne_smul, tensorOne_sum, marginal_smul, marginal_sum, twirl_posSemidef, trace_twirl, overlap_twirl (B0048/Twirl.lean), marginal_twirl_le, exp_rate_eq (B0048/Main.lean), lem_cinv, lem_cpauli, lem_cmarg, lem_caverage, lem_ctwirl, lem_crate, lem_cbound (P0009Conditional/Theorems.lean)

\begin{proof}
(a) The matrix $X^{\otimes4}$ complements every letter. It exchanges $0011$ with $1100$, $0101$ with $1010$
and $0110$ with $1001$, on the two words of each pair $\Omega$ takes the same value, and it maps the ten
words outside the support of $\Omega$ among themselves. Each word of the support has two letters $1$, so
$Z^{\otimes4}$ multiplies it by $1$. The statements for $\Omega_n$ follow copy by copy.

(b) Linearity holds entry by entry. With $M'(x,y)=M(x^s,y^s)$ and $w(z)=\sum_{x:\,x^s=z}v(x)$,
$\langle v,M'v\rangle=\langle w,Mw\rangle$, and $M^{s,t}=DM'D$ for the real diagonal
$D=\operatorname{diag}(\chi_t)$, so $M^{s,t}$ is positive semidefinite with $M$. On the three spaces
$M^{s,t}=UMU^*$ with the unitary $U=Z^tX^s$, which gives the trace, and
$\langle\Omega_n,\sigma^{s,t}\Omega_n\rangle=\langle U^*\Omega_n,\sigma U^*\Omega_n\rangle$ with
$U^*\Omega_n=X^sZ^t\Omega_n=\Omega_n$ by (a). Let $e\in\{e_{AB},e_{AC}\}$. Complementing the letters of
$e(p,q)$ complements those of $p$ and of $q$, and the parity of $e(p,q)$ is the sum of the parities of
$p$ and $q$. So, in the coordinates $(a,c)\mapsto e^n(a,c)$ of $\mathsf W_n$, $X^s$ and $Z^t$ on $\mathsf W_n$
are $X^s\otimes X^s$ and $Z^t\otimes Z^t$ with the factors on $\mathsf P_n$, and summing over $c$ after
conjugation by $U_1\otimes U_2$ with $U_2$ unitary gives $U_1\sigma_eU_1^*$.

(c) Under the bijection $a\mapsto(a^{(0)},a^{(1)})$ from $\mathsf P_n$ onto $\mathsf B_n\times\mathsf B_n$, the
matrix $\tau\otimes I$ is the tensor product of $\tau$ with the identity, and $X^s$, $Z^t$ on $\mathsf P_n$ are
$X^s\otimes X^s$ and $Z^t\otimes Z^t$; hence $(\tau\otimes I)^{s,t}=\tau^{s,t}\otimes Z^tX^sX^sZ^t=\tau^{s,t}\otimes I$.
Linearity, $I\otimes I=I$ and the linearity of $\sigma\mapsto\sigma_e$ hold entry by entry. Since
$\sum_{b\in\{0,1\}}(-1)^{b(u+u')}$ is $2$ if $u=u'$ and $0$ otherwise,
$\sum_{t'}\chi_{t'}(u)\chi_{t'}(u')=2^n[u=u']$, so $\sum_{t'}Z^{t'}MZ^{t'}$ is $2^n$ times the diagonal part of
$M$. With $M=X^{s'}\tau X^{s'}$, whose diagonal entry at $u$ is $\tau(u+s',u+s')$, the sum over $s'$ has the
diagonal entries $2^n\sum_{s'}\tau(u+s',u+s')=2^n\operatorname{Tr}\tau$.

(d) Each of the $4^n$ terms of $\mathcal T(\sigma)$ has the trace and the overlap of $\sigma$ by (b), and is
positive semidefinite if $\sigma$ is.

(e) Since $\tau$ is positive semidefinite, $\operatorname{Tr}\tau$ is real. For all $s',t'$ the matrix
$(c(\tau\otimes I)-\sigma_e)^{s',t'}$ is positive semidefinite by (b), and by (b), (c) and the hypothesis on
$e$ it equals $c(\tau^{s',t'}\otimes I)-(\sigma^{s',t'})_e$. By (c) the sum of these $4^n$ matrices is
$c2^n\operatorname{Tr}\tau\cdot I-4^n\mathcal T(\sigma)_e$. Dividing by $4^n$ and adding the positive
semidefinite matrix $2^{-n}c(1-\operatorname{Tr}\tau)I$ gives $2^{-n}cI-\mathcal T(\sigma)_e$. Finally
$R=h-\frac1{1000}=R'+\log2$ by the definitions.
\end{proof}

\begin{proof}[Proof of \cref{thm:cond}]
Let $c=e^{-nR'}$. By \cref{lem:ctwirl}(b), (e) applies with $e=e_{AB}$ and $\tau$ and with $e=e_{AC}$ and
$\tau'$, and $2^{-n}c=e^{-nR}$, so $e^{-nR}I-\mathcal T(\sigma)_{AB}$ and $e^{-nR}I-\mathcal T(\sigma)_{AC}$ are
positive semidefinite. By \cref{lem:ctwirl}(d), $\mathcal T(\sigma)$ is positive semidefinite with
$\operatorname{Re}\operatorname{Tr}\mathcal T(\sigma)=\operatorname{Re}\operatorname{Tr}\sigma\le1$ and has the
overlap of $\sigma$. Case (ii) of \cref{thm:main}, applied to $\mathcal T(\sigma)$, shows that this overlap is
real and lies in $[0,e^{-n/2000000}]$.
\end{proof}

\subsection{Two senders}\label{sec:conditional-smoothing}

This subsection passes from the operator tests of \cref{thm:cond} to the conditional min-entropies of
\cref{def:condent}, for the three-party states $\tau_n$ of \cref{def:condent}(d). The conditioning system
is $A^n$ and the two senders are $B^n$ and $C^n$. Each of the two marginals is required to meet its own
smooth conditional target, with its own reference state on $A^n$, up to a loss linear in $n$. Both
references act on the copies of $A$, the qubit common to the two marginals, which is the form of the two
tests of \cref{thm:cond}. For a matrix $M$ on $\mathsf P_n$ we write $M_\pi$
for the matrix on $\mathsf B_n\times\mathsf B_n$ with $M_\pi(x,y)=M(\pi_n(x),\pi_n(y))$.

\begin{lemma}[distance and witnesses]\label{lem:condfacts}
Let $T$, $E$ and $X$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item Let $R$, $S$ be positive semidefinite on $T$ and $\varepsilon\in\mathbb R$. Then $P(R,S)\le1$. Suppose
in addition that $\operatorname{Tr}R=1$. Then $P(R,R)=0$, $P(R,S)=\sqrt{1-f(R,S)^2}$, and
$P(R,S)\le\varepsilon$ implies $f(R,S)^2\ge1-\varepsilon^2$ and $\operatorname{Tr}S\ge1-\varepsilon^2$. For
$\varepsilon\ge0$, the first of these two lower bounds also implies $P(R,S)\le\varepsilon$.
\item Let $R$ be positive semidefinite on $E\times X$ with $\operatorname{Tr}R=1$, $b\in\{\le,1\}$ and
$\varepsilon\ge0$. Then $-\log|E|\le H_{\min}(X|E)_R\le H^{\varepsilon,b}_{\min}(X|E)_R$, and if
$\varepsilon<1$, then $H^{\varepsilon,b}_{\min}(X|E)_R\le\log(|X|/(1-\varepsilon^2))$.
\item Let $R$ and $b$ be as in (b) and $0\le\varepsilon<1$. There are $r\in\mathbb R$,
$M\in\mathcal B^{P,b}_\varepsilon(R)$ and $\mu\in\mathcal S_\le(E)$ such that
$H^{\varepsilon,b}_{\min}(X|E)_R=r$ and $e^{-r}\mu\otimes I_X-M$ is positive semidefinite.
\end{enumerate}
\end{lemma}
% Lean: purifiedDistance_eq_of_trace, fidelity_sq_ge_of_purifiedDistance_le, purifiedDistance_le_of_fidelity, purifiedDistance_self, purifiedDistance_le_one, trace_ge_of_purifiedDistance_le, neg_log_card_le_condMinEntropy, condMinEntropy_le_smoothMinEntropy, smoothMinEntropy_le (B0085/Entropy.lean), exists_ball_attained, exists_factor_fidelity, trace_le_of_smoothingBall (P0009Chain/Attain.lean)

For $\mu\in\mathcal S_\le(E)$ the matrix $\mu\otimes I_X$ is positive semidefinite. Hence, for every matrix
$M$ on $E\times X$: if $\ell\in\mathcal L(M)$ and $\ell'\le\ell$, then $\ell'\in\mathcal L(M)$, and
$\ell\le H_{\min}(X|E)_M$; if $c\in\mathbb R$ with $c\le H_{\min}(X|E)_M$ and $\vartheta>0$, then
$c-\vartheta\in\mathcal L(M)$; and if $0<t\le\operatorname{Re}\operatorname{Tr}M$, then
$H_{\min}(X|E)_M\le\log(|X|/t)$, since every level $\ell$ witnessed by $\mu$ has
$t\le\operatorname{Re}\operatorname{Tr}M\le e^{-\ell}|X|\operatorname{Tr}\mu\le e^{-\ell}|X|$.
% Lean: mem_minEntropyFeasible_of_le, le_condMinEntropy, mem_minEntropyFeasible_of_le_condMinEntropy, condMinEntropy_le_of_trace (B0085/Entropy.lean)

\begin{proof}
(a) By \cref{lem:spec}(l), $F(R,S)\ge0$, so $P(R,S)\le1$. If $\operatorname{Tr}R=1$, the second term of
$F(R,S)$ vanishes, and $f(R,R)\ge1$ by \cref{lem:spec}(o), so $P(R,R)=0$. If $P(R,S)\le\varepsilon$, then
$f(R,S)^2\ge1$ or $1-f(R,S)^2=P(R,S)^2\le\varepsilon^2$; in both cases
$1-\varepsilon^2\le f(R,S)^2\le\operatorname{Tr}R\operatorname{Tr}S=\operatorname{Tr}S$ by \cref{lem:spec}(o).
Conversely, if $\varepsilon\ge0$ and $1-f(R,S)^2\le\varepsilon^2$, then $P(R,S)\le\varepsilon$.

(b) Since $\operatorname{Tr}R=1$, $E$ is nonempty, the eigenvalues of $R$ are at most $1$, and
$\mu=I_E/|E|$ witnesses the level $-\log|E|$ of $R$. By (a), $R$ lies in both balls. If $\varepsilon<1$,
every $N$ in the ball has $\operatorname{Tr}N\ge1-\varepsilon^2>0$ by (a), so
$H_{\min}(X|E)_N\le\log(|X|/(1-\varepsilon^2))$ by the remark before the proof with $t=1-\varepsilon^2$, and
the suprema satisfy the same bound.

(c) By (b) the smooth value is a real number $r$. By the remark before the proof, for every
$m\in\mathbb N$ there are $N_m\in\mathcal B^{P,b}_\varepsilon(R)$ and $\mu_m\in\mathcal S_\le(E)$ with
$e^{-(r-1/(m+1))}\mu_m\otimes I_X-N_m$ positive semidefinite. Let $A=[\sqrt R,0]$, with columns indexed by
two copies of $E\times X$. By \cref{lem:spec}(i),(l) there are $W_m$ of the
shape of $A$ with $W_mW_m^*=N_m$ and $\operatorname{Tr}(A^*W_m)=f(R,N_m)$, and $f(R,N_m)^2\ge1-\varepsilon^2$
by (a). The entries of $W_m$ and $\mu_m$ are bounded, as $\|W_m\|_F^2=\operatorname{Tr}N_m\le1$ and
$\operatorname{Tr}\mu_m\le1$, so along a subsequence $W_m\to W$ and $\mu_m\to\mu$. Then $M=WW^*$ is
positive semidefinite with the trace condition of the ball, $\mu\in\mathcal S_\le(E)$, the matrix
$e^{-r}\mu\otimes I_X-M$ is a limit of positive semidefinite matrices, and by \cref{lem:spec}(m)
$f(R,M)\ge|\operatorname{Tr}(A^*W)|=\lim f(R,N_m)\ge\sqrt{1-\varepsilon^2}$, so $P(R,M)\le\varepsilon$ by (a).
\end{proof}

For matrices $K_0,\dots,K_{n-1}$ on a finite set $Y$, $\bigotimes_iK_i$ is the matrix on $Y^{[n]}$ with
the entries $\prod_{i\in[n]}K_i(x_i,y_i)$, and $K^{\otimes n}=\bigotimes_iK$.

\begin{lemma}[the common marginal]\label{lem:taumarg}
For $e\in\{e_{AB},e_{AC}\}$ let $\Theta_e$ be the matrix on $\mathsf P$ with
$\Theta_e(p,p')=\sum_{q\in\mathsf P}\Omega(e(p,q))\overline{\Omega(e(p',q))}$. Let $s\in\mathbb C^{\mathsf P}$
have $s(01)=1$, $s(10)=-1$ and $s(00)=s(11)=0$, and let $P_0=\frac12ss^*$ and $P_1=I-P_0$.
\begin{enumerate}[label=(\alph*)]
\item $\Theta_{e_{AB}}=\Theta_{e_{AC}}=\frac12P_0+\frac16P_1$, $P_0^2=P_0$ and $\operatorname{Tr}P_0=1$.
\item For $n\in\mathbb N$ and matrices $K_i$, $K'_i$ ($i\in[n]$) on a finite set $Y$,
$(\bigotimes_iK_i)(\bigotimes_iK'_i)=\bigotimes_i(K_iK'_i)$ and
$\operatorname{Tr}\bigotimes_iK_i=\prod_i\operatorname{Tr}K_i$.
\item Let $n\in\mathbb N$ and $\Theta=\Theta_{e_{AB}}$. For all $a,b,a',b'\in\mathsf B_n$,
$(\tau_n)_{A^nB^n}((a,b),(a',b'))=\Theta^{\otimes n}(\pi_n(a,b),\pi_n(a',b'))$, and the same holds for
$(\tau_n)_{A^nC^n}$ with $\Theta_{e_{AC}}$ in place of $\Theta$; moreover
$(\tau_n)_{A^nC^n}=(\tau_n)_{A^nB^n}$.
\item For $n\in\mathbb N$, $\tau_n$ and $(\tau_n)_{A^nB^n}$ are positive semidefinite, $\operatorname{Tr}\tau_n=1$,
and $\operatorname{Tr}\sigma_{A^nB^n}=\operatorname{Tr}\sigma$ for every matrix $\sigma$ on $\mathsf B_n^3$.
\end{enumerate}
\end{lemma}
% Lean: singleMarginal, singletProjection, singleMarginal_eq, singleMarginal_cutAB, singleMarginal_cutAC, singletProjection_mul_self, trace_singletProjection, pairEquiv, marginal_rhoPow, marginalAC_rhoPow_eq (B0085/Marginal.lean), piKronecker, piKronecker_mul, trace_piKronecker (B0085/Product.lean), posSemidef_rhoPow (B0085/Extension.lean), trace_marginalAB, trace_rhoPow, posSemidef_marginalAB_rhoPow (B0085/Classify.lean)

\begin{proof}
(a) The matrix $\Theta_{e}$ is the marginal $(\rho_1)_{AB}$, respectively $(\rho_1)_{AC}$, of one copy. This
is the common matrix $(\rho_1)_{AB}=(\rho_1)_{AC}$ of \cref{lem:spectral}(d), after identifying one-copy
strings with their entries. Explicitly, the support of $\Omega$ consists of six words of modulus
$1/\sqrt6$; the rows $00$ and $11$ of $\Theta_e$ have the single entry $\frac16$ on the diagonal, the entries
at $(01,01)$ and $(10,10)$ are $\frac26$, and, by $\overline\omega=\omega^2$ and $\omega+\omega^2=-1$, the entries
at $(01,10)$ and $(10,01)$ are $\frac16(\omega+\omega^2)=-\frac16$. This matrix is
$\frac16I+\frac13P_0=\frac12P_0+\frac16P_1$, and $s^*s=2$ gives $P_0^2=P_0$ and $\operatorname{Tr}P_0=1$.

(b) Expand the sums over $Y^{[n]}$ copy by copy by \eqref{eq:distr}.

(c) By \cref{def:condent}(d), $(\tau_n)_{A^nB^n}((a,b),(a',b'))$ is the sum over $c,d\in\mathsf B_n$ of
$\prod_i\Omega(a_ib_ic_id_i)\overline{\Omega(a'_ib'_ic_id_i)}$. Since $a_ib_ic_id_i=e_{AB}(a_ib_i,c_id_i)$ and
$(c,d)\mapsto\pi_n(c,d)$ is a bijection onto $\mathsf P_n$, \eqref{eq:distr} turns it into
$\prod_i\Theta(a_ib_i,a'_ib'_i)$. For $A^nC^n$ use $a_ib_ic_id_i=e_{AC}(a_ic_i,b_id_i)$. The last claim
follows from (a).

(d) $\tau_n=M_nM_n^*$ is positive semidefinite. For every $\sigma$ on $\mathsf B_n^3$ the trace of
$\sigma_{A^nB^n}$ is that of $\sigma$, and $\sigma_{A^nB^n}$ is positive semidefinite if $\sigma$ is (\cref{sec:psd}).
By (c), (b) and (a), $\operatorname{Tr}\tau_n=(\operatorname{Tr}\Theta)^n=(\frac12+\frac36)^n=1$.
\end{proof}

\begin{lemma}[levels and truncation]\label{lem:levels}
Let $n\in\mathbb N$, $\Theta=\Theta_{e_{AB}}$, $\lambda_0=\frac12$ and $\lambda_1=\frac16$, with $P_0$, $P_1$ as
in \cref{lem:taumarg}. For $J\in\mathsf B_n$ let $P_J=\bigotimes_iP_{J_i}$, a matrix on $\mathsf P_n$,
$p_J=\prod_i\lambda_{J_i}$ and $z(J)=|\{i\in[n]:J_i=0\}|$.
\begin{enumerate}[label=(\alph*)]
\item For $J,K\in\mathsf B_n$, $P_JP_K=P_J$ if $J=K$ and $P_JP_K=0$ otherwise; every $P_J$ is positive
semidefinite; $\sum_JP_J=I$; $p_J\operatorname{Tr}P_J=2^{-n}$; $\Theta^{\otimes n}=\sum_Jp_JP_J$; and
$p_J=\exp(-n\log6+z(J)\log3)$.
\item For real $t\ge0$, $\sum_{J:\,z(J)>n(1/2+t)}2^{-n}\le e^{-2t^2n}$. Let
\[
q=n\Bigl(\frac12+\frac1{2000\log3}\Bigr),\quad\delta=\sum_{J:\,z(J)>q}2^{-n},\quad
T=\sum_{J:\,z(J)\le q}p_JP_J,\quad u_n=\exp(-n\log6+q\log3).
\]
Then $T$ and $u_nI-T$ are positive semidefinite, $\operatorname{Tr}T=1-\delta$, and $\delta\le\varepsilon^2/2$
for every $\varepsilon>0$ with $n\ge2000000\,(\log3)^2\log(2/\varepsilon^2)$.
\end{enumerate}
\end{lemma}
% Lean: levelProjection, levelProjection_mul, posSemidef_levelProjection, sum_levelProjection, levelWeights, levelWeights_mul_trace, piKronecker_singleMarginal, zeroCount, levelWeights_eq_exp, sum_removed_le, typicalThreshold, removedWeight, typicalPart, eigenvalueBound, posSemidef_typicalPart, trace_typicalPart, posSemidef_bound_sub_typicalPart, removedWeight_le (B0085/Typical.lean)

\begin{proof}
(a) $P_0$ and $P_1=I-P_0$ are Hermitian projections with $P_0P_1=0$, $\operatorname{Tr}P_0=1$ and
$\operatorname{Tr}P_1=3$ (\cref{lem:taumarg}(a)). By \cref{lem:taumarg}(b), $P_JP_K=\bigotimes_iP_{J_i}P_{K_i}$,
$\sum_JP_J=\bigotimes_i(P_0+P_1)=I$ and $\Theta^{\otimes n}=\bigotimes_i(\lambda_0P_0+\lambda_1P_1)=\sum_Jp_JP_J$,
and $\lambda_0\operatorname{Tr}P_0=\lambda_1\operatorname{Tr}P_1=\frac12$ gives $p_J\operatorname{Tr}P_J=2^{-n}$. Finally
$\lambda_j=\exp(-\log6+[j=0]\log3)$.

(b) Collapse the three triplet labels $1,2,3$ of the words $\mathbf j\in\mathsf J_n$ of \cref{lem:trunc}(a)
to the single label $1$, retaining $0$ for the singlet. Then $z(J)=K(\mathbf j)$ for every $\mathbf j$ above
$J$. The $3^{n-z(J)}$ words above $J$ have total weight $2^{-n}$, and the cutoff is that of
\cref{lem:trunc}(a) with $\theta=t\log3$: since $p_{\mathbf j}=\exp(-n\log6+K(\mathbf j)\log3)$ and
$\log6=h+\frac12\log3$, $p_{\mathbf j}>e^{-n(h-\theta)}$ exactly when $K(\mathbf j)>n(\frac12+t)$, and
$b_n(t\log3)=e^{-2t^2n}$. For the
second part, $T=\sum_Jk_JP_J$ and $u_nI-T=\sum_J(u_n-k_J)P_J$ with $k_J=p_J$ if $z(J)\le q$ and $k_J=0$
otherwise; by (a), $z(J)\le q$ implies $p_J\le u_n$, so all coefficients are nonnegative, and
$\operatorname{Tr}T=\sum_{z(J)\le q}2^{-n}=1-\delta$. With $t=1/(2000\log3)$,
$2t^2n=n/(2000000\,(\log3)^2)\ge\log(2/\varepsilon^2)$, so $\delta\le\varepsilon^2/2$.
\end{proof}

\begin{lemma}[the two smooth values]\label{lem:condval}
Let $b\in\{\le,1\}$, $0<\varepsilon<1$ and $n\in\mathbb N$ with $n\ge2000000\,(\log3)^2\log(2/\varepsilon^2)$.
Then
\[
H^{\varepsilon,b}_{\min}(B^n|A^n)_{\tau_n}\ge n\Bigl(\frac12\log3-\frac1{2000}\Bigr)-a_b
\qquad\text{and}\qquad
H^{\varepsilon,b}_{\min}(C^n|A^n)_{\tau_n}\ge n\Bigl(\frac12\log3-\frac1{2000}\Bigr)-a_b .
\]
\end{lemma}
% Lean: sqrtFactor, keptFactor, sqrtFactor_mul_conjTranspose, keptFactor_mul_eq_typicalPart (B0085/Typical.lean), exp_rate_mul_half_pow, smoothMinEntropy_marginal_ge (B0085/Smoothed.lean), marginalAC_rhoPow_eq (B0085/Marginal.lean)

\begin{proof}
Let $\Theta$, $p_J$, $P_J$, $q$, $\delta$, $T$ and $u_n$ be as in \cref{lem:levels}, $\pi=\pi_n$ and
$\ell_n=n(\frac12\log3-\frac1{2000})$. By \cref{lem:taumarg}(c), both marginals of $\tau_n$ are
$\Theta^{\otimes n}_\pi$, so it suffices to bound $H^{\varepsilon,b}_{\min}(X|E)_{\Theta^{\otimes n}_\pi}$ with
$E=X=\mathsf B_n$. Let $U=\sum_J\sqrt{p_J}P_J$ and $V=\sum_{J:\,z(J)\le q}\sqrt{p_J}P_J$. By \cref{lem:levels}(a),
$UU^*=\Theta^{\otimes n}$ and $VV^*=U^*V=T$. Reindexing by $\pi$ preserves products, adjoints, traces and
positivity, so \cref{lem:spec}(m) for $U_\pi$ and $V_\pi$ gives
$f(\Theta^{\otimes n}_\pi,T_\pi)\ge\operatorname{Tr}T=1-\delta$, where $0\le\delta\le\varepsilon^2/2$, and
$\operatorname{Tr}\Theta^{\otimes n}_\pi=1$ (\cref{lem:taumarg}(d)). The matrix $\mu_0=2^{-n}I$ lies in
$\mathcal S_\le(\mathsf B_n)$, $e^{-\ell}\mu_0\otimes I_X=e^{-\ell}2^{-n}I$ for every real $\ell$, and
$e^{-\ell_n}2^{-n}=u_n$ since $\log6=\log2+\log3$.

Let $b={\le}$. The matrix $T_\pi$ is positive semidefinite of trace $1-\delta\le1$, and
$P(\Theta^{\otimes n}_\pi,T_\pi)\le\varepsilon$ by \cref{lem:condfacts}(a), since
$f(\Theta^{\otimes n}_\pi,T_\pi)^2\ge(1-\delta)^2\ge1-\varepsilon^2$. As $e^{-\ell_n}\mu_0\otimes I_X-T_\pi=(u_nI-T)_\pi$
is positive semidefinite (\cref{lem:levels}(b)), $\ell_n\in\mathcal L(T_\pi)$, so
$\ell_n\le H_{\min}(X|E)_{T_\pi}\le H^{\varepsilon,\le}_{\min}(X|E)_{\Theta^{\otimes n}_\pi}$. Let $b=1$ and
$c=1/(1-\delta)\in[1,2]$. The matrix $cT_\pi$ has trace $1$, and $\operatorname{Tr}U_\pi^*(\sqrt cV_\pi)=\sqrt c(1-\delta)$
with $(\sqrt cV_\pi)(\sqrt cV_\pi)^*=cT_\pi$, so \cref{lem:spec}(m) gives
$f(\Theta^{\otimes n}_\pi,cT_\pi)^2\ge c(1-\delta)^2=1-\delta\ge1-\varepsilon^2$, and $cT_\pi$ lies in the ball of states.
Since $e^{-(\ell_n-\log2)}\mu_0\otimes I_X-cT_\pi=\bigl(c(u_nI-T)+(2-c)u_nI\bigr)_\pi$ is positive semidefinite,
$\ell_n-\log2\in\mathcal L(cT_\pi)$, and the bound follows in the same way.
\end{proof}

The same matrix, after relabelling, witnesses both individual smooth values. Its simultaneous realisation
as two marginals of a nearby three-party state is not assumed.

\begin{lemma}[extension of a competitor]\label{lem:condext}
Let $n\in\mathbb N$ and $\sigma$ a positive semidefinite matrix on $\mathsf B_n^3$. There is a positive
semidefinite matrix $K$ on $\mathsf W_n$ with $\operatorname{Tr}K=\operatorname{Tr}\sigma$,
\[
K_{AB}(\pi_n(a,b),\pi_n(a',b'))=\sigma_{A^nB^n}((a,b),(a',b')),\qquad
K_{AC}(\pi_n(a,c),\pi_n(a',c'))=\sigma_{A^nC^n}((a,c),(a',c'))
\]
for all $a,b,c,a',b',c'\in\mathsf B_n$, and $f(\tau_n,\sigma)^2\le\operatorname{Re}\langle\Omega_n,K\Omega_n\rangle$.
\end{lemma}
% Lean: basisZero, dotProduct_submatrix_mulVec, marginal_cut_submatrix, exists_extension (B0085/Extension.lean)

\begin{proof}
Apply \cref{lem:ext} with $Y=\mathsf B_n^3$, the nonempty set $Z=\mathsf B_n$ of the strings of $D$, the
vector $\psi((a,b,c),d)=\Omega_n(w(a,b,c,d))$, for which $\operatorname{Tr}_Z\psi\psi^*=M_nM_n^*=\tau_n$, and
$\sigma$. It gives a positive semidefinite $\tilde\sigma$ on $\mathsf B_n^3\times\mathsf B_n$ with
$\operatorname{Tr}_Z\tilde\sigma=\sigma$, $\operatorname{Tr}\tilde\sigma=\operatorname{Tr}\sigma$ and
$\langle\psi,\tilde\sigma\psi\rangle\ge\|\sqrt{\tau_n}\sqrt\sigma\|_1^2=f(\tau_n,\sigma)^2$. Let
$K(w(x,d),w(y,d'))=\tilde\sigma((x,d),(y,d'))$, by the bijection $w$ of \cref{def:condent}(d). Then $K$ is
positive semidefinite with $\operatorname{Tr}K=\operatorname{Tr}\sigma$ and
$\langle\Omega_n,K\Omega_n\rangle=\langle\psi,\tilde\sigma\psi\rangle$. Since
$e^n_{AB}(\pi_n(a,b),\pi_n(c,d))=w(a,b,c,d)$ and $\pi_n$ is a bijection,
$K_{AB}(\pi_n(a,b),\pi_n(a',b'))=\sum_{c,d}\tilde\sigma(((a,b,c),d),((a',b',c),d))=\sigma_{A^nB^n}((a,b),(a',b'))$,
and $e^n_{AC}(\pi_n(a,c),\pi_n(b,d))=w(a,b,c,d)$ gives the identity for $K_{AC}$.
\end{proof}

In the following theorem $\sigma\in\mathcal S_\le(\mathsf B_n^3)$, and the entropies are those of
\cref{def:condent}(d), with values in the extended reals.

\begin{theorem}\label{thm:cond-fidelity}
Let $b\in\{\le,1\}$ and $0<\varepsilon<1$.
\begin{enumerate}[label=(\alph*)]
\item Let $L$ be a real number and $n\in\mathbb N$ with
\[
n\ge2000000\,(\log3)^2\log\frac2{\varepsilon^2}\qquad\text{and}\qquad n\ge2000\,(L+a_b).
\]
Every $\sigma\in\mathcal S_\le(\mathsf B_n^3)$ with
\[
H_{\min}(B^n|A^n)_\sigma\ge H^{\varepsilon,b}_{\min}(B^n|A^n)_{\tau_n}-L\qquad\text{and}\qquad
H_{\min}(C^n|A^n)_\sigma\ge H^{\varepsilon,b}_{\min}(C^n|A^n)_{\tau_n}-L
\]
satisfies $F(\tau_n,\sigma)\le e^{-n/4000000}$.
\item Under the hypotheses of (a), $P(\tau_n,\sigma)\ge\sqrt{1-e^{-n/2000000}}$ and
$\Delta(\tau_n,\sigma)\ge1-e^{-n/4000000}$.
\item Let $\gamma<1$ and let $(L_n)_{n\in\mathbb N}$ be real numbers such that for every $N\in\mathbb N$ there is
$n\ge N$ with $2000(L_n+a_b)\le n$. Then for every $N\in\mathbb N$ there is $n\ge N$ with $2000(L_n+a_b)\le n$
such that no $\sigma\in\mathcal S_\le(\mathsf B_n^3)$ with $P(\tau_n,\sigma)\le\gamma$ satisfies
$H_{\min}(X^n|A^n)_\sigma\ge H^{\varepsilon,b}_{\min}(X^n|A^n)_{\tau_n}-L_n$ for both $X=B$ and $X=C$.
\end{enumerate}
\end{theorem}
% Lean: R0189 (B0085/Verify.lean), Statements.FidelityBoundOfSmoothedEntropies (B0085/Statements/Main.lean), fidelity_bound_of_smoothed, exp_quarter_sq (B0085/Smoothed.lean), tensorOne_eq, fidelity_sq_le_of_minEntropy_bounds (B0085/Extension.lean), marginal_smul (B0048/Twirl.lean), no_conditional_smoothing (B0048/Main.lean), thm_cond_fidelity, cor_cond_rate, cor_cond_distance, cor_two_senders (P0009Chain/Theorems.lean), cor_cond_trace_distance, traceNorm, traceDistance, one_sub_fidelity_le_traceDistance, re_trace_sub_sqrt_sq_le (P0009Chain/Distance.lean)

\begin{proof}
(a) Let $\ell_n=n(\frac12\log3-\frac1{2000})$ and $X\in\{B,C\}$. By \cref{lem:condval} and the hypotheses,
$H_{\min}(X^n|A^n)_\sigma\ge\ell_n-a_b-L\ge nR'$, since $\ell_n-nR'=n/2000\ge L+a_b$. Let $\vartheta>0$. By the
remark after \cref{lem:condfacts}, $nR'-\vartheta$ is a feasible level of $\sigma_{A^nB^n}$ and of $\sigma_{A^nC^n}$, witnessed
by some $\mu,\mu'\in\mathcal S_\le(\mathsf B_n)$; multiplying by $e^{-\vartheta}$, the matrices
$e^{-nR'}\mu\otimes I_{\mathsf B_n}-e^{-\vartheta}\sigma_{A^nB^n}$ and
$e^{-nR'}\mu'\otimes I_{\mathsf B_n}-e^{-\vartheta}\sigma_{A^nC^n}$ are positive semidefinite. Let $K$ be the
matrix of \cref{lem:condext}; $e^{-\vartheta}K$ is positive semidefinite with
$\operatorname{Re}\operatorname{Tr}e^{-\vartheta}K\le1$. Since $\pi_n(a,b)^{(0)}=a$ and $\pi_n(a,b)^{(1)}=b$, the
matrix $\mu\otimes I$ of \cref{def:cond} reindexed by $\pi_n$ is $\mu\otimes I_{\mathsf B_n}$, so by
\cref{lem:condext} the matrix $e^{-nR'}(\mu\otimes I)-(e^{-\vartheta}K)_{AB}$ is the first of these two matrices
reindexed by $\pi_n^{-1}$, hence positive semidefinite, and likewise for $AC$ with $\mu'$. \Cref{thm:cond},
applied to $e^{-\vartheta}K$, $\mu$ and $\mu'$, and \cref{lem:condext} give
$e^{-\vartheta}f(\tau_n,\sigma)^2\le e^{-n/2000000}$. As $\vartheta>0$ is arbitrary,
$f(\tau_n,\sigma)^2\le e^{-n/2000000}$, and $F(\tau_n,\sigma)=f(\tau_n,\sigma)\ge0$ because
$\operatorname{Tr}\tau_n=1$ (\cref{lem:taumarg}(d)).

(b) By \cref{lem:condfacts}(a), $P(\tau_n,\sigma)=\sqrt{1-f(\tau_n,\sigma)^2}\ge\sqrt{1-e^{-n/2000000}}$, and
\eqref{eq:DF} gives $\Delta(\tau_n,\sigma)\ge1-F(\tau_n,\sigma)\ge1-e^{-n/4000000}$.

(c) Let $g=\max\{\gamma,0\}$ and choose an integer $m$ with $m>2000000\,(\log3)^2\log(2/\varepsilon^2)$ and
$m>2000000\log(1/(1-g^2))$. Given $N$, take $n\ge\max\{N,m\}$ with $2000(L_n+a_b)\le n$. Then (a) and (b) apply
with $L=L_n$, and $e^{-n/2000000}<1-g^2$, so a $\sigma$ meeting both targets has
$P(\tau_n,\sigma)\ge\sqrt{1-e^{-n/2000000}}>g\ge\gamma$, and $P(\tau_n,\sigma)\le\gamma$ fails.
\end{proof}

\section{Nested senders and the conditional classification}\label{sec:chain}

This section proves \cref{thm:chain-smoothing} and \cref{thm:chain}, with the notation of
\cref{def:condent}. For a finite set $\Lambda$, natural numbers $d_i$, $i\in\Lambda$, and
$S\subseteq\Lambda$, the set $\mathsf C_S=\prod_{i\in S}[d_i]$ indexes the basis of $\mathcal H_S$; it has one
element if $S=\varnothing$. Up to \cref{lem:accum} the conditioning system $E$ has the space $\mathbb C^Y$
for an arbitrary finite set $Y$, and an operator on $EA_S$ is a matrix on $Y\times\mathsf C_S$; from
\cref{thm:chain-smoothing} on, $Y=[d_E]$.

Without a conditioning system, nested or disjoint sets of parties suffice (\cref{thm:all}). The filters
used below may act on the common system $E$, so disjoint sender sets no longer give disjoint supports for
these filters, and by \cref{thm:chain} two disjoint nonempty sets no longer admit conditional smoothing
with finite loss. The construction therefore runs along a chain
$S_1\supseteq\cdots\supseteq S_k$. At step $j$ it applies a filter (\cref{lem:filter}) that acts on
$EA_{S_j}$ and as the identity on the other parties, with the target $e^{-h_j}W\otimes I$ for one operator
$W$ on $E$ common to all steps; \cref{prop:persist} keeps the bounds already obtained on the larger
sets, and \cref{lem:accum} controls the defect in Frobenius norm.

\subsection{Lifting, tracing and one filter}

\begin{lemma}[lifting and tracing]\label{lem:liftop}
Let $U\subseteq T\subseteq S\subseteq\Lambda$. For $u\in\mathsf C_S$ let $u|_T\in\mathsf C_T$ be its
restriction, and write $u\sim_Tu'$ if $u$ and $u'$ agree on $S\setminus T$. For a matrix $G$ on
$Y\times\mathsf C_T$ and a matrix $K$ on $Y\times\mathsf C_S$ let $L^S_T(G)$ be the matrix on
$Y\times\mathsf C_S$ and $\pi^S_T(K)$ the matrix on $Y\times\mathsf C_T$ with
\begin{gather*}
L^S_T(G)\bigl((a,u),(a',u')\bigr)=\begin{cases}G\bigl((a,u|_T),(a',u'|_T)\bigr)&\text{if }u\sim_Tu',\\
0&\text{otherwise,}\end{cases}\\
\pi^S_T(K)\bigl((a,t),(a',t')\bigr)=\sum_{\substack{u,u'\in\mathsf C_S,\ u\sim_Tu'\\u|_T=t,\ u'|_T=t'}}
K\bigl((a,u),(a',u')\bigr).
\end{gather*}
\begin{enumerate}[label=(\alph*)]
\item $L^S_T(I)=I$, $L^S_T(GG')=L^S_T(G)L^S_T(G')$, $L^S_T(G)^*=L^S_T(G^*)$,
$L^S_T(G-G')=L^S_T(G)-L^S_T(G')$ and $L^S_T(cG)=cL^S_T(G)$ for $c\in\mathbb C$; $L^S_T(G)$ is positive
semidefinite if $G$ is; $L^S_T(L^T_U(G))=L^S_U(G)$ for $G$ on $Y\times\mathsf C_U$; and
$L^S_T(W\otimes I_{A_T})=W\otimes I_{A_S}$ for every matrix $W$ on $Y$.
\item $\pi^S_T(K)^*=\pi^S_T(K^*)$, $\pi^S_T(K-K')=\pi^S_T(K)-\pi^S_T(K')$, $\pi^S_T(cK)=c\,\pi^S_T(K)$ for
$c\in\mathbb C$, $\pi^S_T(K)$ is positive semidefinite if $K$ is, and
$\operatorname{Tr}\pi^S_T(K)=\operatorname{Tr}K$.
\item For $G,G'$ on $Y\times\mathsf C_T$ and $H,H'$ on $Y\times\mathsf C_U$,
\begin{align*}
\operatorname{Tr}\bigl(L^S_T(G)K\bigr)&=\operatorname{Tr}\bigl(G\,\pi^S_T(K)\bigr),\\
\pi^S_T\bigl(L^S_T(G)KL^S_T(G')^*\bigr)&=G\,\pi^S_T(K)\,G'^*,\\
\pi^S_T\bigl(L^S_U(H)KL^S_U(H')^*\bigr)&=L^T_U(H)\,\pi^S_T(K)\,L^T_U(H')^*.
\end{align*}
\item For $S=\Lambda$, $\pi^\Lambda_T(K)=K_{EA_T}$ is the marginal of \cref{def:condent}(c), with $Y$ in
place of $[d_E]$. Hence $(cK)_{EA_T}=cK_{EA_T}$ for real $c$, $K_{EA_T}$ is positive semidefinite if $K$
is, and $\operatorname{Tr}K_{EA_T}=\operatorname{Tr}K$.
\end{enumerate}
\end{lemma}
% Lean: restrictIdx, AgreeOff, glueIdx, liftOp, partialTrace, liftOp_apply, partialTrace_apply, liftOp_mul, conjTranspose_liftOp, liftOp_one, liftOp_sub, liftOp_smul, posSemidef_liftOp, liftOp_liftOp, liftOp_kronecker_one, trace_liftOp_mul, partialTrace_liftOp_conj, partialTrace_liftOp_conj_of_subset, conjTranspose_partialTrace, partialTrace_sub, partialTrace_smul, posSemidef_partialTrace, trace_partialTrace (B0085/PartialTrace.lean), idxUniv, fullEquiv, marginalOn_eq_partialTrace (B0085/Chain.lean), marginalOn_smul, posSemidef_marginalOn, trace_marginalOn (B0085/Classify.lean)

\begin{proof}
Identify $\mathsf C_S$ with $\mathsf C_T\times\mathsf C_{S\setminus T}$ by $u\mapsto(u|_T,u|_{S\setminus T})$.
Then $L^S_T(G)=G\otimes I_{\mathsf C_{S\setminus T}}$, and $\pi^S_T(K)$ is the partial trace of $K$ over
$\mathsf C_{S\setminus T}$. The identities of (a) are those of $G\mapsto G\otimes I$; positivity is preserved
since $G\otimes I=(\sqrt G\otimes I)(\sqrt G\otimes I)^*$; composition holds because $\mathsf C_{S\setminus U}$
is identified with $\mathsf C_{T\setminus U}\times\mathsf C_{S\setminus T}$; and both sides of the last
identity are $W\otimes I_{\mathsf C_S}$. In (c), both sides of the first identity equal
$\sum G((a,t),(a',t'))K((a',t',v),(a,t,v))$ over $a,a'\in Y$, $t,t'\in\mathsf C_T$ and
$v\in\mathsf C_{S\setminus T}$. For every matrix $Z$ on $Y\times\mathsf C_T$, the first identity, (a) and
cyclicity of the trace give
$\operatorname{Tr}(\pi^S_T(L^S_T(G)KL^S_T(G')^*)Z)=\operatorname{Tr}(L^S_T(G'^*ZG)K)=\operatorname{Tr}(G\,\pi^S_T(K)\,G'^*Z)$,
and the matrix units $Z$ separate entries; the third identity is the second for $L^T_U(H)$ and
$L^T_U(H')$, by the composition rule. In (b), adjoint and linearity follow by summation, the trace is
the first identity of (c) with $G=I$, and for positive semidefinite $K$ and every vector $z$,
$\langle z,\pi^S_T(K)z\rangle=\operatorname{Tr}(L^S_T(zz^*)K)\ge0$, the trace of a product of two positive
semidefinite matrices. For $S=\Lambda$ the sum defining $\pi^\Lambda_T(K)$ is that of
\cref{def:condent}(c), and (d) follows from (b).
\end{proof}

\begin{lemma}[one filter]\label{lem:filter}
Let $\tau$ and $D$ be positive semidefinite matrices on a finite set. With the spectral calculus for the
Hermitian matrix $\tau-D$ put
\[
Q=(\tau-D)_+,\qquad\Pi=\theta_+(\tau-D),\qquad M=D+Q,\qquad G=\sqrt D\,M^{-1/2},
\]
where $x_+=\max\{x,0\}$, $\theta_+$ is the function of \cref{lem:spec}, and $M^{-1/2}$ is $g(M)$ for the function $g$ of \cref{lem:spec}(d).
\begin{enumerate}[label=(\alph*)]
\item $Q$ and $Q-(\tau-D)$ are positive semidefinite, $\Pi$ is positive semidefinite and a
contraction, and $\operatorname{Tr}Q=\operatorname{Tr}\bigl(\Pi(\tau-D)\bigr)$.
\item $G$ is a contraction, $GMG^*=D$, and $D-GXG^*$ is positive semidefinite for every matrix $X$ such
that $M-X$ is positive semidefinite; in particular $D-G\tau G^*$ and $D-GDG^*$ are positive semidefinite.
\item $\operatorname{Tr}\bigl((I-G)\tau(I-G)^*\bigr)\le\operatorname{Tr}Q$.
\end{enumerate}
\end{lemma}
% Lean: excessPart, excessProjection, filterOp, posSemidef_excessPart, posSemidef_excessPart_sub, posSemidef_excessProjection, posSemidef_one_sub_excessProjection, trace_excessPart, posSemidef_one_sub_filterOp, filterOp_mul_conj, posSemidef_sub_filterOp_conj, posSemidef_sub_filterOp_conj_self, posSemidef_sub_filterOp_conj_bound, re_trace_filter_defect_le (B0085/Filter.lean)

\begin{proof}
(a) The functions $x_+$, $x_+-x$ and $\theta_+$ are nonnegative, $\theta_+^2=\theta_+\le1$ and
$x\,\theta_+(x)=x_+$; the spectral calculus turns these scalar facts into the claims. (b) By (a),
$M-D=Q$ and $M-\tau=Q-(\tau-D)$ are positive semidefinite, and so is $M$. Let $P_M=\theta_+(M)$ be the
support projection of $M$. The scalar identities $g(x)\,x\,g(x)=\theta_+(x)$ and $x\,g(x)=\sqrt x$ for
$x\ge0$ give $M^{-1/2}MM^{-1/2}=P_M$ and $M^{-1/2}M=\sqrt M$, and $P_M\sqrt D=\sqrt D$ because
$\sqrt D\sqrt D^*=D\le M$. Hence
\[
I-G^*G=(I-P_M)+M^{-1/2}QM^{-1/2},\qquad GMG^*=\sqrt D\,P_M\sqrt D=D,
\]
the first is positive semidefinite, and for $X$ as stated $D-GXG^*=G(M-X)G^*$ is positive semidefinite.
Take $X=\tau$ and $X=D$. (c) Since $M-\tau$ is positive semidefinite, the trace of $(I-G)\tau(I-G)^*$ is at
most that of $(I-G)M(I-G)^*$. As $GM=\sqrt D\sqrt M$ and $GMG^*=D$,
\[
\operatorname{Tr}\bigl((I-G)M(I-G)^*\bigr)=\operatorname{Tr}M+\operatorname{Tr}D-2\operatorname{Re}\operatorname{Tr}\bigl(\sqrt D\sqrt M\bigr).
\]
Since $D\le M$, $\sqrt D\le\sqrt M$ by \cref{lem:spec}(p), and $\operatorname{Tr}(\sqrt D(\sqrt M-\sqrt D))\ge0$
as the trace of a product of two positive semidefinite matrices. So
$\operatorname{Re}\operatorname{Tr}(\sqrt D\sqrt M)\ge\operatorname{Tr}D$, and the right-hand side is at most
$\operatorname{Tr}M-\operatorname{Tr}D=\operatorname{Tr}Q$.
\end{proof}

The filter is that of \cite[Lemma~5 and its proof]{dattaRenner2009}, there with
$\alpha^{1/2}\beta^{-1/2}$, $\beta=\alpha+\Delta$, for a conditional min-entropy; Datta uses
$\sqrt\alpha\,\beta^{-1/2}$ for the max-relative entropy \cite[Lemma~14, p.~7, and its proof, p.~10]{datta2009}.
The simultaneous operator bounds of Regula, Lami and Datta recalled in the introduction use the
operator geometric mean $A\#(A+Q)^{-1}$ of the proof of their Theorem~5 \cite{regula2026}. In \cref{lem:filter} the denominator is
$D+(\tau-D)_+$, and the property used below is that $GDG^*\le D$.

\begin{lemma}[two trace estimates]\label{lem:twotrace}
Let $R$ and $S$ be positive semidefinite matrices on the same finite set with $\operatorname{Tr}R=1$ and
$\operatorname{Tr}S\le1$, and let $\varepsilon\in\mathbb R$.
\begin{enumerate}[label=(\alph*)]
\item If $Z$, $\Gamma$, $A$ are square matrices on the same finite set, $Z$ and $\Gamma$ are contractions and
$\|A\|_F=1$, then $\operatorname{Re}\operatorname{Tr}\bigl(Z(\Gamma AA^*\Gamma^*-AA^*)\bigr)\le2\|(I-\Gamma)A\|_F$.
\item $\|\sqrt R\|_F=1$.
\item If $P(R,S)\le\varepsilon$, then $f(R,S)\ge1-\varepsilon^2$.
\item If $\varepsilon\ge0$, $P(R,S)\le\varepsilon$ and $Z$ is a positive semidefinite contraction on the set
of $R$ and $S$, then $\operatorname{Re}\operatorname{Tr}(Z(R-S))\le2\sqrt2\,\varepsilon$.
\end{enumerate}
\end{lemma}
% Lean: re_trace_mul_conj_sub_le, frobeniusNorm_cfc_sqrt, one_sub_le_fidelity, re_trace_mul_sub_le_of_purifiedDistance (B0085/ChainSteps.lean)

\begin{proof}
We use \cref{lem:spec}(e). (a) With
$N_0=(I-\Gamma)A$, $\Gamma AA^*\Gamma^*-AA^*=-\Gamma AN_0^*-N_0A^*$, and $\|Z\Gamma A\|_F\le1$,
$\|ZN_0\|_F\le\|N_0\|_F$. (b) $\|\sqrt R\|_F^2=\operatorname{Tr}R=1$. (c) Since $0\le P(R,S)\le\varepsilon$, we have $\varepsilon\ge0$,
and \cref{lem:condfacts}(a) gives $f(R,S)^2\ge1-\varepsilon^2$. Also $f(R,S)\ge0$ and
$f(R,S)^2\le\operatorname{Tr}R\operatorname{Tr}S\le1$ by \cref{lem:spec}(l),(o), so $f(R,S)\ge f(R,S)^2$.
(d) Let $A=\sqrt R$. By \cref{lem:spec}(n) with $N=A$ there is $B$ with $S-BB^*$ positive semidefinite and
$\operatorname{Tr}(A^*B)=f(R,S)$. For $N=A-B$, (b), (c) and $\operatorname{Tr}(BB^*)\le\operatorname{Tr}S\le1$ give
$\|N\|_F^2=\operatorname{Tr}(A^*A)-2f(R,S)+\operatorname{Tr}(B^*B)\le2\varepsilon^2$. Since
$\operatorname{Tr}(Z(S-BB^*))\ge0$, $\operatorname{Tr}(ZNN^*)\ge0$ and $AA^*-BB^*=AN^*+NA^*-NN^*$,
$\operatorname{Re}\operatorname{Tr}(Z(R-S))\le\operatorname{Re}\operatorname{Tr}(ZAN^*)+\operatorname{Re}\operatorname{Tr}(ZNA^*)\le2\|N\|_F\le2\sqrt2\,\varepsilon$.
\end{proof}

\subsection{Nested senders}

Each smoothed marginal comes with its own witness, $\rho'_j\le e^{-h_j}\mu_j\otimes I_{A_{S_j}}$ for a
subnormalised $\mu_j$ on $E$. A filter towards $e^{-h_j}\mu_j\otimes I$ acts on $E$, and \cref{lem:filter}(b) bounds the
filtered matrices only by the filter's own target; for a bound $e^{-h_i}\mu_i\otimes I$ reached earlier on a larger
set $S_i$, with $\mu_i$ unrelated to $\mu_j$, it gives nothing. If all targets are multiples $c_jW\otimes I$ of one operator $W$ on $E$, the bound on $S_i$ is
the lift of the positive multiple $(c_i/c_j)$ of the target on $S_j$, and the filter keeps it below
itself (\cref{lem:filter}(b)). The sum $W=\sum_j\mu_j$ dominates every witness, at the cost of
$\operatorname{Tr}W\le k$, which becomes the loss $\log k$.

\begin{proposition}[persistence on supersets]\label{prop:persist}
Let $k\in\mathbb N$, let $S_1,\dots,S_k\subseteq\Lambda$, let $W$ be a positive semidefinite matrix on $Y$,
$c_1,\dots,c_k$ real numbers and $\rho$ a positive semidefinite matrix on $Y\times\mathsf C_\Lambda$, and put
$D_j=c_j\,(W\otimes I_{A_{S_j}})$. The formulas of \cref{lem:filter}, with the conventions of \cref{sec:conv},
define $G$ for all Hermitian $\tau$ and $D$. Let $\Gamma_0=I$ and, for $m\in\mathbb N$, $K_m=\Gamma_m\rho\Gamma_m^*$ and
\[
\Gamma_{m+1}=L^\Lambda_{S_{m+1}}(G_{m+1})\,\Gamma_m\quad\text{if }m<k,\qquad\Gamma_{m+1}=\Gamma_m\quad\text{if }m\ge k,
\]
where $G_{m+1}$ is the matrix $G$ of \cref{lem:filter} for $\tau=\pi^\Lambda_{S_{m+1}}(K_m)$ and $D=D_{m+1}$.
\begin{enumerate}[label=(\alph*)]
\item Every $K_m$ is positive semidefinite. If $c_j\ge0$ for every $j$, then every $D_j$ is positive
semidefinite and every $\Gamma_m$ is a contraction.
\item If $S_1\supseteq S_2\supseteq\cdots\supseteq S_k$ and $c_j>0$ for every $j$, then
$D_i-\pi^\Lambda_{S_i}(K_m)$ is positive semidefinite for $1\le i\le m\le k$.
\end{enumerate}
\end{proposition}
% Lean: boundOp, chainProduct, chainState, chainFilter, chainProduct_succ, chainState_succ, posSemidef_boundOp, posSemidef_chainState, posSemidef_one_sub_liftOp, posSemidef_one_sub_chainProduct, posSemidef_boundOp_sub_chainState (B0085/Chain.lean)

\begin{proof}
For $m<k$ write $L_{m+1}=L^\Lambda_{S_{m+1}}(G_{m+1})$, so that $K_{m+1}=L_{m+1}K_mL_{m+1}^*$.

(a) Congruence preserves positive semidefiniteness, so $K_m$ is positive semidefinite, and $W\otimes I$
is positive semidefinite, so $D_j$ is when $c_j\ge0$. Then for $m<k$ the matrix
$\tau=\pi^\Lambda_{S_{m+1}}(K_m)$ is positive semidefinite by \cref{lem:liftop}(b), $G_{m+1}$ is a
contraction by \cref{lem:filter}(b), and $I-L_{m+1}^*L_{m+1}=L^\Lambda_{S_{m+1}}(I-G_{m+1}^*G_{m+1})$ is
positive semidefinite by \cref{lem:liftop}(a). By induction on $m$, using
$I-(L\Gamma)^*(L\Gamma)=(I-\Gamma^*\Gamma)+\Gamma^*(I-L^*L)\Gamma$, every $\Gamma_m$ is a contraction.

(b) Induction on $m$; for $m=0$ there is nothing to prove. Let $m<k$, $j=m+1$, and assume the claim for
$m$. By (a), \cref{lem:filter} applies to $\tau=\pi^\Lambda_{S_j}(K_m)$ and $D_j$. For $i=j$,
\cref{lem:liftop}(c) gives $\pi^\Lambda_{S_j}(K_{j})=G_j\tau G_j^*$, and $D_j-G_j\tau G_j^*$ is positive
semidefinite. Let $i<j$. Then $S_j\subseteq S_i$, and with $L'=L^{S_i}_{S_j}(G_j)$, \cref{lem:liftop}(c)
gives $\pi^\Lambda_{S_i}(K_j)=L'\,\pi^\Lambda_{S_i}(K_m)\,L'^*$, which is at most $L'D_iL'^*$ by the
induction hypothesis and congruence. By \cref{lem:filter}(b), $D_j-G_jD_jG_j^*$ is positive semidefinite;
dividing by $c_j>0$ and multiplying by $c_i>0$ shows that
$c_i(W\otimes I_{A_{S_j}})-G_j\,c_i(W\otimes I_{A_{S_j}})\,G_j^*$ is positive semidefinite. Its lift
$L^{S_i}_{S_j}$ is $D_i-L'D_iL'^*$, by \cref{lem:liftop}(a), and it is positive semidefinite. Hence
$D_i-\pi^\Lambda_{S_i}(K_j)$ is positive semidefinite.
\end{proof}

\begin{lemma}[accumulated defect]\label{lem:accum}
In the setting of \cref{prop:persist}(b) suppose that $\operatorname{Tr}\rho=1$, let $\varepsilon\ge0$, and for
$j=1,\dots,k$ let $\rho'_j$ be a positive semidefinite matrix on $Y\times\mathsf C_{S_j}$ with
$\operatorname{Tr}\rho'_j\le1$, $P(\rho_{EA_{S_j}},\rho'_j)\le\varepsilon$ and $D_j-\rho'_j$ positive semidefinite.
Let $e_0=0$ and $e_{m+1}=e_m+\sqrt{2\sqrt2\,\varepsilon+2e_m}$. Then $e_m\ge0$ for every $m\in\mathbb N$, and
\[
\|(I-\Gamma_m)\sqrt\rho\|_F\le e_m\qquad(0\le m\le k).
\]
\end{lemma}
% Lean: chainSlack_nonneg, frobeniusNorm_chain_defect_le (B0085/ChainSmoothing.lean)

\begin{proof}
The numbers $e_m$ are nonnegative by induction. Let $A=\sqrt\rho$, so $AA^*=\rho$ and $\|A\|_F=1$ by
\cref{lem:twotrace}(b). For $m=0$ the defect is $0$. Let $m<k$, $j=m+1$, and assume
$\|(I-\Gamma_m)A\|_F\le e_m$. Write $\pi=\pi^\Lambda_{S_j}$, $\tau=\pi(K_m)$, $R=\pi(\rho)=\rho_{EA_{S_j}}$
(\cref{lem:liftop}(d)), and let $Q$, $\Pi$ and $G_j$ be those of \cref{lem:filter} for $\tau$ and $D_j$.
By \cref{lem:filter}(a),
\[
\operatorname{Tr}Q=\operatorname{Re}\operatorname{Tr}\bigl(\Pi(\tau-R)\bigr)+\operatorname{Re}\operatorname{Tr}\bigl(\Pi(R-\rho'_j)\bigr)
-\operatorname{Re}\operatorname{Tr}\bigl(\Pi(D_j-\rho'_j)\bigr).
\]
By \cref{lem:liftop}(b),(c) the first term is
$\operatorname{Re}\operatorname{Tr}(L^\Lambda_{S_j}(\Pi)(\Gamma_mAA^*\Gamma_m^*-AA^*))$; the matrix $L^\Lambda_{S_j}(\Pi)$ is
a contraction, as $\Pi$ is, and $\Gamma_m$ is a contraction by \cref{prop:persist}(a), so
\cref{lem:twotrace}(a) bounds the first term by $2e_m$. The matrix $R$ is positive semidefinite of trace
one by \cref{lem:liftop}(b), so \cref{lem:twotrace}(d) bounds the second term by $2\sqrt2\,\varepsilon$. The
third trace is nonnegative, as the trace of a product of two positive semidefinite matrices. Hence
$\operatorname{Tr}Q\le2\sqrt2\,\varepsilon+2e_m$. With $L_j=L^\Lambda_{S_j}(G_j)$ we have
$I-L_j=L^\Lambda_{S_j}(I-G_j)$, and \cref{lem:liftop}(b),(c) and \cref{lem:filter}(c) give
\[
\|(I-L_j)\Gamma_mA\|_F^2=\operatorname{Tr}\bigl(\pi((I-L_j)K_m(I-L_j)^*)\bigr)
=\operatorname{Tr}\bigl((I-G_j)\tau(I-G_j)^*\bigr)\le\operatorname{Tr}Q .
\]
Since $(I-\Gamma_{m+1})A=(I-\Gamma_m)A+(I-L_j)\Gamma_mA$, the triangle inequality for $\|\cdot\|_F$ gives
$\|(I-\Gamma_{m+1})A\|_F\le e_m+\sqrt{2\sqrt2\,\varepsilon+2e_m}=e_{m+1}$.
\end{proof}

\begin{theorem}\label{thm:chain-smoothing}
Let $\Lambda$ be a finite set, $k\in\mathbb N$ and $S_1\supseteq S_2\supseteq\cdots\supseteq S_k$ subsets of
$\Lambda$. For $\varepsilon\ge0$ let $e_0(\varepsilon)=0$ and
$e_{m+1}(\varepsilon)=e_m(\varepsilon)+\sqrt{2\sqrt2\,\varepsilon+2e_m(\varepsilon)}$, and write $e_k=e_k(\varepsilon)$.
In (a), (b) and (e) let $d_E,d_i\in\mathbb N$ and let $\rho$ be a state on $E\otimes\mathcal H_\Lambda$.
\begin{enumerate}[label=(\alph*)]
\item Let $\varepsilon\ge0$, and for $j=1,\dots,k$ let $\rho'_j\in\mathcal S_\le$ on $EA_{S_j}$,
$\mu_j\in\mathcal S_\le(E)$ and $h_j\in\mathbb R$ satisfy
\[
P(\rho_{EA_{S_j}},\rho'_j)\le\varepsilon\qquad\text{and}\qquad\rho'_j\le e^{-h_j}\mu_j\otimes I_{A_{S_j}}.
\]
If $e_k<1$, there is a state $\sigma$ on $E\otimes\mathcal H_\Lambda$ with $P(\rho,\sigma)\le e_k$
and $H_{\min}(A_{S_j}|E)_\sigma\ge h_j-\log k+2\log(1-e_k)$ for $j=1,\dots,k$.
\item Let $b\in\{\le,1\}$ and $0\le\varepsilon<1$ with $e_k<1$. There is a state $\sigma$ on
$E\otimes\mathcal H_\Lambda$ with $P(\rho,\sigma)\le e_k$ and
\[
H_{\min}(A_{S_j}|E)_\sigma\ge H^{\varepsilon,b}_{\min}(A_{S_j}|E)_\rho-\log k+2\log(1-e_k)
\qquad(j=1,\dots,k).
\]
\item Let $k\ge1$, and put $g(\varepsilon)=e_k(\varepsilon)$ if $e_k(\varepsilon)\le1-1/\sqrt2$ and
$g(\varepsilon)=1$ otherwise. Then $g(\varepsilon)\to0$ as
$\varepsilon\to0^+$, and for every $0<\varepsilon<1$, all $d_E,d_i\in\mathbb N$ and every state $\rho$ on
$E\otimes\mathcal H_\Lambda$ there is a state $\sigma$ with $P(\rho,\sigma)\le g(\varepsilon)$ and
$H_{\min}(A_{S_j}|E)_\sigma\ge H^{\varepsilon,1}_{\min}(A_{S_j}|E)_\rho-\log(2k)$ for $j=1,\dots,k$.
\item Let $\mathcal F$ be a family of subsets of $\Lambda$ any two members of which are nested, with
$k=|\mathcal F|\ge1$, and put $g_0(\varepsilon)=\sqrt{2e_k(\varepsilon)-e_k(\varepsilon)^2}$ if
$e_k(\varepsilon)\le\frac18$ and $g_0(\varepsilon)=1$ otherwise. Then $g_0(\varepsilon)\to0$ as
$\varepsilon\to0^+$, and for every $0<\varepsilon<1$, all $d_E,d_i\in\mathbb N$ and every state $\rho$ on
$E\otimes\mathcal H_\Lambda$ there is a state $\sigma$ with $P(\rho,\sigma)\le g_0(\varepsilon)$ and
$H_{\min}(A_S|E)_\sigma\ge H^{\varepsilon,1}_{\min}(A_S|E)_\rho-\log(2k)$ for every $S\in\mathcal F$.
\item Let $\varepsilon\in\mathbb R$, $\omega$ the marginal of $\rho$ on $E$ and
$\sigma=|\mathsf C_\Lambda|^{-1}\omega\otimes I_{A_\Lambda}$. Then $\sigma$ is a state with $P(\rho,\sigma)\le1$,
and $H^{\varepsilon,1}_{\min}(A_T|E)_\rho\le\log|\mathsf C_T|\le H_{\min}(A_T|E)_\sigma$ for every
$T\subseteq\Lambda$.
\end{enumerate}
\end{theorem}
% Lean: R0190 (B0085/Verify.lean), Statements.chainSlack, Statements.ChainSmoothing (B0085/Statements/Main.lean), chain_smoothing, kronecker_sub_eq (B0085/ChainSmoothing.lean), chain_smoothing_slack, slack_le_sqrt (P0009Chain/ChainSlack.lean), cor_chain_targets_exact_slack, cor_chain_constant_sharp_slack, tendsto_slack_ite, sharp_cutoff_pos, neg_log_two_le_of_sharp, product_state_bounds (P0009Chain/Exact.lean), exists_ball_attained (P0009Chain/Attain.lean), thm_chain_smoothing, cor_chain_constant (P0009Chain/Theorems.lean), posSemidef_marginalOn, trace_marginalOn, chainSlack_zero, continuous_chainSlack (B0085/Classify.lean), cor_chain_family, exists_antitone_enum (P0009Chain/Corollaries.lean)

\begin{proof}
(a) For $k=0$ take $\sigma=\rho$; then $P(\rho,\sigma)=0$ by \cref{lem:condfacts}(a). Let $k\ge1$,
$W=\sum_{j=1}^k\mu_j$ and $c_j=e^{-h_j}>0$, and let $D_j$, $\Gamma_m$, $K_m$ be those of \cref{prop:persist}
for $Y=[d_E]$. Then $W$ is positive semidefinite with $\operatorname{Tr}W\le k$, and
\[
D_j-\rho'_j=c_j\bigl((W-\mu_j)\otimes I_{A_{S_j}}\bigr)+\bigl(e^{-h_j}\mu_j\otimes I_{A_{S_j}}-\rho'_j\bigr)
\]
is positive semidefinite. So \cref{prop:persist}(b) and \cref{lem:accum} apply, with
$\rho_{EA_{S_j}}=\pi^\Lambda_{S_j}(\rho)$ by \cref{lem:liftop}(d). Let $A=\sqrt\rho$ and $B=\Gamma_kA$, so that
$K_k=BB^*$ and $t=\operatorname{Tr}K_k=\|B\|_F^2$. By \cref{lem:twotrace}(b) and \cref{lem:accum},
\[
\operatorname{Re}\operatorname{Tr}(A^*B)=\operatorname{Tr}(A^*A)-\operatorname{Re}\operatorname{Tr}\bigl(A^*(I-\Gamma_k)A\bigr)\ge1-e_k ,
\]
and $\operatorname{Re}\operatorname{Tr}(A^*B)\le\|A\|_F\|B\|_F=\sqrt t\le1$, since $\Gamma_k$ is a contraction
(\cref{prop:persist}(a)). As $e_k<1$, $0<(1-e_k)^2\le t\le1$. Let $\sigma=t^{-1}K_k$, a state, and
$B'=t^{-1/2}B$, so $B'B'^*=\sigma$. With $x=\operatorname{Re}\operatorname{Tr}(A^*B)$ and $y=\sqrt t$,
\cref{lem:spec}(m) gives $f(\rho,\sigma)\ge|\operatorname{Tr}(A^*B')|\ge x/y$, and
\[
e_k^2\ge\|(I-\Gamma_k)A\|_F^2=1-2x+y^2=1-\frac{x^2}{y^2}+\Bigl(y-\frac xy\Bigr)^2\ge1-f(\rho,\sigma)^2,
\]
so \cref{lem:condfacts}(a) gives $P(\rho,\sigma)\le e_k$.
By \cref{prop:persist}(b) with $m=k$ and \cref{lem:liftop}(b),(d),
$t\,\sigma_{EA_{S_j}}\le e^{-h_j}W\otimes I_{A_{S_j}}$. With $\ell=h_j-\log k+\log t$ this reads
$\sigma_{EA_{S_j}}\le e^{-\ell}(W/k)\otimes I_{A_{S_j}}$, and $W/k\in\mathcal S_\le(E)$, so
$H_{\min}(A_{S_j}|E)_\sigma\ge\ell\ge h_j-\log k+2\log(1-e_k)$.

(b) Each marginal $\rho_{EA_{S_j}}$ is a state (\cref{lem:liftop}(d)). By \cref{lem:condfacts}(c) there are
$r_j=H^{\varepsilon,b}_{\min}(A_{S_j}|E)_\rho\in\mathbb R$, $\rho'_j\in\mathcal S_\le$ on $EA_{S_j}$ and
$\mu_j\in\mathcal S_\le(E)$ with $P(\rho_{EA_{S_j}},\rho'_j)\le\varepsilon$ and
$\rho'_j\le e^{-r_j}\mu_j\otimes I_{A_{S_j}}$. Apply (a) with $h_j=r_j$.

(e) Since $\operatorname{Tr}\rho=1$, $|\mathsf C_\Lambda|\ge1$, and $\omega$ is a state. For $T\subseteq\Lambda$,
$\sigma_{EA_T}=|\mathsf C_T|^{-1}\omega\otimes I_{A_T}$, so $H_{\min}(A_T|E)_\sigma\ge\log|\mathsf C_T|$. If $N'$
is a state on $EA_T$ and $N'\le e^{-\ell}\mu\otimes I_{A_T}$ with $\mu\in\mathcal S_\le(E)$, taking traces
gives $1\le e^{-\ell}|\mathsf C_T|$; so every member of the ball of states around $\rho_{EA_T}$ has
conditional min-entropy at most $\log|\mathsf C_T|$, and so has their supremum. Finally $P(\rho,\sigma)\le1$
by \cref{lem:condfacts}(a).

(c) For fixed $m$ the map $\varepsilon\mapsto e_m(\varepsilon)$ is continuous on $[0,\infty)$, by induction on
$m$, and $e_m(0)=0$; hence $e_k(\varepsilon)\le1-1/\sqrt2$ for small $\varepsilon$, and $g(\varepsilon)\to0$.
Let $0<\varepsilon<1$, dimensions and $\rho$ be given. If $e_k\le1-1/\sqrt2$, apply (b) with $b=1$: since
$(1-e_k)^2\ge\frac12$, $-\log k+2\log(1-e_k)\ge-\log(2k)$. Otherwise take the state $\sigma$ of (e); then
$P(\rho,\sigma)\le1$, and $\log(2k)>0$.

(d) Two nested members of $\mathcal F$ with the same cardinality are equal, so listing $\mathcal F$ by
decreasing cardinality gives $S_1\supseteq\cdots\supseteq S_k$ with $\mathcal F=\{S_1,\dots,S_k\}$, and (c)
applies, since $g\le g_0$: $\frac18\le1-1/\sqrt2$, and $e\le\sqrt{2e-e^2}$ for $0\le e\le1$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:chain}}{the conditional classification}}\label{sec:chain-proof}

\begin{proof}[Proof of \cref{thm:chain}]
Let $m=|\Lambda|$, $k=m+1$ and $c_0=2000000$, and write $e_k=e_k(\varepsilon)$.

(i)$\Rightarrow$(ii). Suppose that any two members of $\mathcal F$ are nested. For $0\le j\le m$ let $T_j$ be
the union of the members $T\in\mathcal F$ with $|T|+j\le m$ (the empty set if there is none). Then
$T_0\supseteq T_1\supseteq\cdots\supseteq T_m$, and $T_{m-|T|}=T$ for $T\in\mathcal F$: the set $T$ belongs to
that union, and every member $U$ of it has $|U|\le|T|$ and is nested with $T$, so $U\subseteq T$. Put
$g(\varepsilon)=\sqrt{2e_k-e_k^2}$ if $e_k\le\frac12$, $g(\varepsilon)=1$ otherwise, and
\[
L(\varepsilon)=\max\Bigl\{\log k+2\log2+1,\ \log\frac1{1-\varepsilon^2}\Bigr\}\qquad(0<\varepsilon<1).
\]
Only $0<\varepsilon<1$ enters the assertion. Extend $L$ arbitrarily elsewhere. As in the proof of
\cref{thm:chain-smoothing}(c), $g(\varepsilon)\to0$ as $\varepsilon\to0^+$. Let $0<\varepsilon<1$,
$d_E,d_i\in\mathbb N$ and $\rho$ a state; its marginals are states (\cref{lem:liftop}(d)).

If $e_k\le\frac12$, then for each $j$ \cref{lem:condfacts}(c) gives the real number
$r_j=H^{\varepsilon,b}_{\min}(A_{T_j}|E)_\rho$, and $\rho'_j\in\mathcal S_\le$ on $EA_{T_j}$ and
$\mu_j\in\mathcal S_\le(E)$ with $P(\rho_{EA_{T_j}},\rho'_j)\le\varepsilon$ and
$\rho'_j\le e^{-r_j}\mu_j\otimes I_{A_{T_j}}\le e^{-(r_j-1)}\mu_j\otimes I_{A_{T_j}}$; repeated and empty levels are included.
\Cref{thm:chain-smoothing}(a) for the $k$ sets $T_0\supseteq\cdots\supseteq T_m$, with $h_j=r_j-1$ at the
level $T_j$, gives a state $\sigma$ with $P(\rho,\sigma)\le g(\varepsilon)$ and, since
$\log(1-e_k)\ge-\log2$,
$H_{\min}(A_{T_j}|E)_\sigma\ge r_j-1-\log k-2\log2\ge H^{\varepsilon,b}_{\min}(A_{T_j}|E)_\rho-L(\varepsilon)$.
For $S\in\mathcal F$ take $j=m-|S|$.

If $e_k>\frac12$, let $\sigma$ be the product state of \cref{thm:chain-smoothing}(e); then $H_{\min}(A_S|E)_\sigma\ge\log|\mathsf C_S|$ for every $S\subseteq\Lambda$,
and by \cref{lem:condfacts}(b)
\[
H^{\varepsilon,b}_{\min}(A_S|E)_\rho\le\log|\mathsf C_S|+\log\frac1{1-\varepsilon^2}\le H_{\min}(A_S|E)_\sigma+L(\varepsilon),
\]
while $P(\rho,\sigma)\le1=g(\varepsilon)$ by \cref{lem:condfacts}(a).

(ii)$\Rightarrow$(iii). Since $g(\varepsilon)\to0$ as $\varepsilon\to0^+$, there is $\varepsilon\in(0,1)$ with
$g(\varepsilon)<1$; take $\gamma=g(\varepsilon)$ and $L=L(\varepsilon)$.

(iii)$\Rightarrow$(i). Let $\varepsilon$, $\gamma$, $L$ be as in (iii), and suppose that $S,T\in\mathcal F$ are
not nested. Choose $p\in S\setminus T$ and $q\in T\setminus S$. Let $a=\max\{\gamma,0\}<1$ and choose
$n\in\mathbb N$ with
\[
n>\max\Bigl\{c_0(\log3)^2\log\frac2{\varepsilon^2},\ 2000(L+a_b),\ c_0\log\frac1{1-a^2}\Bigr\}.
\]
Let $d_E=d_p=d_q=2^n$ and $d_i=1$ for $i\notin\{p,q\}$. Then $x\mapsto(x_p,x_q)$ is a bijection of
$\mathsf C_\Lambda$ onto $[2^n]^2$, and with the inverse $\beta\colon[2^n]\to\mathsf B_n$ of
$c\mapsto\sum_{i\in[n]}c(i)2^i$ the map $\iota(a',x)=(\beta(a'),\beta(x_p),\beta(x_q))$ is a bijection of
$[2^n]\times\mathsf C_\Lambda$ onto $\mathsf B_n^3$, the space of $A^nB^nC^n$. For a matrix $X$ on $\mathsf B_n^3$
let $X^\iota=X\circ(\iota\times\iota)$. Since every party other than $p$ and $q$ has dimension one, the sum
defining $(X^\iota)_{EA_S}$ runs over the coordinate $q$ alone, so $(X^\iota)_{EA_S}$ is $X_{A^nB^n}$
reindexed by $\beta\times\beta$, and in the same way $(X^\iota)_{EA_T}$ is $X_{A^nC^n}$ reindexed. Let
$\rho=\tau_n^\iota$, a state by \cref{lem:taumarg}. By (iii) there is a state $\sigma$ with
$P(\rho,\sigma)\le\gamma$ and $H_{\min}(A_U|E)_\sigma\ge H^{\varepsilon,b}_{\min}(A_U|E)_\rho-L$ for $U=S,T$, and
$\sigma=\sigma'^\iota$ for a state $\sigma'$ on $\mathsf B_n^3$. A reindexing by bijections is a conjugation by
permutation matrices; it preserves positivity, traces and fidelities, hence $P$, the feasible levels and
the smoothing balls. So
\[
H_{\min}(B^n|A^n)_{\sigma'}\ge H^{\varepsilon,b}_{\min}(B^n|A^n)_{\tau_n}-L,\qquad
H_{\min}(C^n|A^n)_{\sigma'}\ge H^{\varepsilon,b}_{\min}(C^n|A^n)_{\tau_n}-L,
\]
and $P(\tau_n,\sigma')=P(\rho,\sigma)\le\gamma$. The two bounds on $n$ of \cref{thm:cond-fidelity} hold, so
\cref{thm:cond-fidelity}(b) gives $P(\tau_n,\sigma')\ge\sqrt{1-e^{-n/c_0}}>a\ge\gamma$, since
$e^{-n/c_0}<1-a^2$, a contradiction. Hence any two members of $\mathcal F$ are nested.
\end{proof}

For $b\in\{\le,1\}$, the family of all nonempty subsets of $\Lambda$ admits conditional smoothing with
finite loss if and only if $|\Lambda|\le1$, and it satisfies condition (iii) of \cref{thm:chain} if and only
if $|\Lambda|\le1$: two distinct elements $x,y$ give the sets $\{x\}$ and $\{y\}$, which are not nested; if $\Lambda=\varnothing$, the
family is empty, and if $|\Lambda|=1$, its only member is $\Lambda$.
% Lean: cor_chain_all, isChain_nonempty_iff (P0009Chain/Theorems.lean)

The necessity persists when the output is only required to be subnormalised. Let $b\in\{\le,1\}$,
$S,T\subseteq\Lambda$ with $S\not\subseteq T$ and $T\not\subseteq S$, and $\varepsilon$, $\gamma$, $L$ real with
$0<\varepsilon<1$ and $\gamma<1$. Then there are $d_E,d_i\in\mathbb N$ and a state $\rho$ on
$E\otimes\mathcal H_\Lambda$ such that no $\sigma\in\mathcal S_\le$ on $E\otimes\mathcal H_\Lambda$ with
$P(\rho,\sigma)\le\gamma$ satisfies both $H_{\min}(A_S|E)_\sigma\ge H^{\varepsilon,b}_{\min}(A_S|E)_\rho-L$ and
$H_{\min}(A_T|E)_\sigma\ge H^{\varepsilon,b}_{\min}(A_T|E)_\rho-L$: the proof of (iii)$\Rightarrow$(i) applies
unchanged, as \cref{thm:cond-fidelity}(b) holds for every $\sigma'\in\mathcal S_\le$ on $A^nB^nC^n$.
% Lean: cor_incomparable_subnormalized (P0009Chain/Corollaries.lean)

\section{Obstructions for a given state}\label{sec:given}

The previous sections concern families of sets of parties and the specified witnesses
$\Omega_n$ and $\widehat\Omega_n$. This section fixes an arbitrary unit vector of finitely many
parties of arbitrary finite dimensions and two sets $X$, $Y$ of parties, and gives two conditions on
the vector under which the tests on the marginals on $X$ and on $Y$ force an exponentially small
overlap with its tensor powers.

\subsection{Setting}

Logarithms are those of \cref{sec:conv}, and $\eta$ is the function of \cref{def:smooth}(e). For $y>0$
and real $s$ we put $y^s=e^{s\log y}$, and $0^0=1$ and $0^s=0$ for $s\ne0$; for $y\ge0$ and $s\ge0$ this is
the power of \cref{sec:conv}.
For a finite set $T$ we write $|T|$ for its number of elements, and for a finite set $V$ and
$n\in\mathbb N$ we write $V^n$ for the set of maps $[n]\to V$.

\begin{definition}[spectral data along a cut]\label{def:gcut}
Let $V$, $T_1$, $T_2$ be finite sets, $e\colon T_1\times T_2\to V$ a bijection and
$\varphi\in\mathbb C^V$.
\begin{enumerate}[label=(\alph*)]
\item The matrix $\Gamma_e(\varphi)$ with rows indexed by $T_1$ and columns by $T_2$ is
$\Gamma_e(\varphi)(u,v)=\varphi(e(u,v))$, and $\rho_e(\varphi)=\Gamma_e(\varphi)\Gamma_e(\varphi)^*$, a Hermitian
matrix on $T_1$. By the spectral theorem for Hermitian matrices there are real numbers
$\lambda_{e,k}(\varphi)$ and an orthonormal basis $(b_{e,k}(\varphi))_{k\in T_1}$ of
$\mathbb C^{T_1}$, both indexed by $T_1$, with $\rho_e(\varphi)b_{e,k}(\varphi)=\lambda_{e,k}(\varphi)b_{e,k}(\varphi)$;
we fix such a choice once for all. Put
$\mathrm S_e(\varphi)=\sum_{k}\eta(\lambda_{e,k}(\varphi))$ and
$c_{e,k}(\varphi)=\log\lambda_{e,k}(\varphi)+\mathrm S_e(\varphi)$.
\item For a family $b=(b_j)_{j\in T_1}$ in $\mathbb C^{T_1}$ the coefficient vectors
$\varphi^{e,b}_j\in\mathbb C^{T_2}$ are $\varphi^{e,b}_j(v)=\sum_{u\in T_1}\overline{b_j(u)}\,\varphi(e(u,v))$,
and the Born probabilities are $p^{e,b}(\varphi)_j=\|\varphi^{e,b}_j\|^2$. The family $b$ is an
orthonormal basis if $\langle b_j,b_k\rangle$ is $1$ for $j=k$ and $0$ otherwise, and
$\sum_jb_j(u)\overline{b_j(u')}$ is $1$ for $u=u'$ and $0$ otherwise.
\item For a finite set $T$, $p\in\mathbb R^T$ and real $s$, $H(p)=\sum_j\eta(p_j)$, and for
$y\in[0,\infty)^T$, $N_s(y)=\bigl(\sum_jy_j^{2/(1+2s)}\bigr)^{(1+2s)/2}$. A map $l\colon T\to\mathbb R$
has log-ratios at most $K\in\mathbb R$ if $\log|l_j|-\log|l_k|\le K$ whenever $l_jl_k\ne0$. For $v_0\in T$ and $c\in\mathbb C^T$, $\widehat c^{\,v_0}=c/\|c\|$ if $c\ne0$, and
$\widehat c^{\,v_0}$ is the vector with the entry $1$ at $v_0$ and $0$ elsewhere if $c=0$.
\item Let $\psi\in\mathbb C^V$ and write $\lambda_k$, $b_k$, $c_k$ for $\lambda_{e,k}(\psi)$,
$b_{e,k}(\psi)$, $c_{e,k}(\psi)$ and $\psi_k$ for $\psi^{e,b}_k$ with $b=(b_k)_k$. The complex
flow and the flow of $\psi$ along $e$ are, for $z\in\mathbb C$ and $t\in\mathbb R$,
\[
\Phi_z(e(u,v))=\sum_ke^{zc_k}\,b_k(u)\,\psi_k(v),\qquad
\Psi_t(e(u,v))=\sum_ke^{it\log\lambda_k}\,b_k(u)\,\psi_k(v).
\]
We write $\Phi^e_z(\psi)$ and $\Psi^e_t(\psi)$ when $e$ and $\psi$ are not clear from the context.
\item For $n\in\mathbb N$, $\varphi^{\otimes n}\in\mathbb C^{V^n}$ is
$\varphi^{\otimes n}(x)=\prod_{k\in[n]}\varphi(x_k)$, and $e^n\colon T_1^n\times T_2^n\to V^n$ is the
bijection $e^n(u,v)_k=e(u_k,v_k)$. For a matrix $\sigma$ on $V^n$ and $\psi$ as in (d), the overlap
function is $F_\sigma(z)=\langle\psi^{\otimes n},\sigma\,\Phi_z^{\otimes n}\rangle$.
\end{enumerate}
\end{definition}
% Lean: reshapeMat, reducedMat, eig, eigv, coef, IsONB, LogRatioLE, vnEntropy, centeredLogEig, normalized, piProdEquiv, tpow (B0042/Basic.lean), complexModularFlow, modularFlow (B0042/ComplexModularFlow.lean), lpNorm, shannon, bornProb (B0042/Renyi.lean), overlap (B0042/Bounds.lean)

In the usual notation, $\Psi_t$ and $\Phi_z$ are written $(\rho_e(\psi)^{it}\otimes1)\psi$ and
$e^{z\mathrm S_e(\psi)}(\rho_e(\psi)^z\otimes1)\psi$, with the powers of $\rho_e(\psi)$ taken on its support;
these expressions are notation for the formulas of \cref{def:gcut}(d).

\begin{definition}[parties, marginals, flow, commutator and tests]\label{def:given}
Let $\Lambda$ be a finite set of parties and $d_i\in\mathbb N$ for $i\in\Lambda$. Let $\mathsf I$ be
the set of maps $x$ on $\Lambda$ with $x_i\in[d_i]$, and for $Q\subseteq\Lambda$ let $\mathsf I_Q$ and
$\mathsf I_{\bar Q}$ be the sets of such maps on $Q$ and on $\Lambda\setminus Q$. For
$u\in\mathsf I_Q$ and $v\in\mathsf I_{\bar Q}$, $u\sqcup v\in\mathsf I$ is $u$ on $Q$ and $v$ off $Q$;
for $x\in\mathsf I$, $x_Q$ and $x_{\bar Q}$ are its restrictions, and $e_Q(u,v)=u\sqcup v$. Let
$\psi\in\mathbb C^{\mathsf I}$.
\begin{enumerate}[label=(\alph*)]
\item The marginal of $\psi$ on $Q$ is $\rho_Q(\psi)=\rho_{e_Q}(\psi)$, with the eigenvalues
$\lambda_{Q,j}(\psi)=\lambda_{e_Q,j}(\psi)$ and the eigenvectors $b_{Q,j}(\psi)=b_{e_Q,j}(\psi)$,
$j\in\mathsf I_Q$, and its entropy is $\mathrm S_Q(\psi)=\mathrm S_{e_Q}(\psi)$.
\item For $X\subseteq\Lambda$ and $t\in\mathbb R$ the flow is $\psi_t=\Psi^{e_X}_t(\psi)$, that is,
\[
\psi_t(x)=\sum_{j\in\mathsf I_X}e^{it\log\lambda_{X,j}(\psi)}\,b_{X,j}(\psi)(x_X)\sum_{u\in\mathsf I_X}\overline{b_{X,j}(\psi)(u)}\,\psi(u\sqcup x_{\bar X}).
\]
\item $\log\rho_Q(\psi)$ is the matrix on $\mathsf I_Q$ with the entries
$\sum_j\log\lambda_{Q,j}(\psi)\,b_{Q,j}(\psi)(u)\overline{b_{Q,j}(\psi)(u')}$. For a matrix $A$ on
$\mathsf I_Q$, $A\otimes1$ is the matrix on $\mathsf I$ with $(A\otimes1)(x,y)=A(x_Q,y_Q)$ if
$x_{\bar Q}=y_{\bar Q}$ and $0$ otherwise. Put $L_Q=\log\rho_Q(\psi)\otimes1$, and for
$X,Y\subseteq\Lambda$ let $P$ be the matrix $P(x,y)=\psi(x)\overline{\psi(y)}$ and
\[
J_\psi(X,Y)=-i\operatorname{Tr}\bigl((L_XP-PL_X)L_Y\bigr).
\]
\item Let $n\in\mathbb N$ and $\mathsf I_n=\mathsf I^n$. For a matrix $\sigma$ on $\mathsf I_n$,
$\sigma_Q=M_{e_Q^n}(\sigma)$, the marginal along a cut of \cref{sec:setting}, that is,
$\sigma_Q(u,u')=\sum_{v\in\mathsf I_{\bar Q}^n}\sigma\bigl((u_k\sqcup v_k)_k,(u'_k\sqcup v_k)_k\bigr)$,
and for real $R$ the test $\mathsf T_Q(\sigma,R)$ holds if
$\operatorname{Re}\operatorname{Tr}(\sigma_Q\sigma_Q)\le e^{-nR}$ or $e^{-nR}I-\sigma_Q$ is positive
semidefinite.
\end{enumerate}
\end{definition}
% Lean: Statements.Idx, Statements.IdxIn, Statements.IdxOut, Statements.join, Statements.projIn, Statements.projOut, Statements.reshape, Statements.eigval, Statements.eigvec, Statements.entropy, Statements.flow, Statements.tensorPow, Statements.marginal, Statements.MarginalBound, Statements.logReduced, Statements.tensorOne, Statements.modularCommutator (B0042/Statements/Main.lean), idxEquiv, idxEquiv_apply, marginal_eq (B0042/Basic.lean), entropy_eq, flow_eq (B0042/ComplexModularFlow.lean)

Each marginal may pass a different one of the two tests in $\mathsf T_Q$. For a unit vector $\psi$,
$\rho_Q(\psi)$ is the reduced density matrix of $\psi\psi^*$ on the parties of $Q$, $\psi_t$ is written
$(\rho_X(\psi)^{it}\otimes1)\psi$, and $J_\psi(X,Y)=i\langle\psi,[L_X,L_Y]\psi\rangle$ (\cref{sec:given-results}).
This is the modular commutator of Kim, Shi, Kato and Albert \cite[equation~(4)]{kim2022}, with $X=AB$
and $Y=BC$.

\begin{definition}[the constants]\label{def:gconst}
For real $K$, $t_0$, $\Delta$ and $D\in\mathbb N$ let
\begin{gather*}
s(\Delta,D)=\min\Bigl(\frac18,\frac{\Delta}{8D}\Bigr),\qquad
\tau(K,t_0,\Delta,D)=\min\Bigl(\min\Bigl(\frac{|t_0|}2,\frac1{4\pi}\Bigr),\frac{s\Delta}{4KD^s}\Bigr),\\
\gamma(K,t_0,\Delta,D)=\frac54\,s\,\Delta\,\tau\,e^{-4\pi|t_0|},\qquad
\delta(K,t_0,\Delta,D)=\frac\gamma2,\\
r(K,t_0,\Delta,D)=\min\Bigl(\min\Bigl(\frac\tau{16},\frac\gamma{4K^2}\Bigr),\frac1{2K}\Bigr),\qquad
c(K,t_0,\Delta,D)=\frac{\gamma r}{16},
\end{gather*}
where $s=s(\Delta,D)$, $\tau=\tau(K,t_0,\Delta,D)$, $\gamma=\gamma(K,t_0,\Delta,D)$ and
$r=r(K,t_0,\Delta,D)$. For real $K$, $L$, $J$ and $D_X,D_Y\in\mathbb N$ let
\[
\theta(K,L,J,D_X,D_Y)=\min\Bigl(\min\Bigl(\frac{|J|}{4K^2\bigl(LD_X+\frac{1+\log D_Y}2\bigr)},\frac{J^2}{16K^3}\Bigr),\frac1{2K}\Bigr),
\]
$t_*(K,L,J,D_X,D_Y)=-\theta$ if $J>0$ and $t_*(K,L,J,D_X,D_Y)=\theta$ otherwise, and
$\Delta_*(K,L,J,D_X,D_Y)=\theta|J|/2$, where $\theta=\theta(K,L,J,D_X,D_Y)$.
\end{definition}
% Lean: Statements.sExp, Statements.tau, Statements.gamma, Statements.gap, Statements.radius, Statements.decayRate, Statements.theta, Statements.t0, Statements.Delta (B0042/Statements/Main.lean)

\subsection{Results}\label{sec:given-results}

\begin{theorem}\label{thm:flow}
Let $\Lambda$ be a finite set of parties, $d_i\in\mathbb N$ for $i\in\Lambda$, $\psi\in\mathbb C^{\mathsf I}$
with $\langle\psi,\psi\rangle=1$, $X,Y\subseteq\Lambda$ and $K,t_0,\Delta\in\mathbb R$. Suppose that $K>0$,
that $\log\lambda_{X,j}(\psi)-\log\lambda_{X,k}(\psi)\le K$ for all $j,k\in\mathsf I_X$ with
$\lambda_{X,j}(\psi)\ne0$ and $\lambda_{X,k}(\psi)\ne0$, that $\Delta>0$ and that
\[
\mathrm S_Y(\psi_{t_0})\le\mathrm S_Y(\psi)-\Delta .
\]
Let $D=|\mathsf I_Y|$, $\delta=\delta(K,t_0,\Delta,D)$ and $c=c(K,t_0,\Delta,D)$. Then for every
$n\in\mathbb N$ and every positive semidefinite matrix $\sigma$ on $\mathsf I_n$ with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$ for which $\mathsf T_X(\sigma,\mathrm S_X(\psi)-\delta)$ and
$\mathsf T_Y(\sigma,\mathrm S_Y(\psi)-\delta)$ hold, the overlap $\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle$
is a real number and
\[
0\le\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle\le e^{-cn}.
\]
\end{theorem}
% Lean: R0095 (B0042/Verify.lean), Statements.EntropyDropDefeatsSmoothing (B0042/Statements/Main.lean), overlap_le_of_entropy_drop (B0042/Main.lean), thm_flow (P0009Flow/Theorems.lean)

\begin{theorem}\label{thm:commutator}
Let $\Lambda$, $d_i$, $\psi$ with $\langle\psi,\psi\rangle=1$ and $X,Y\subseteq\Lambda$ be as in
\cref{thm:flow}, and let $K,L\in\mathbb R$. Suppose that $K>0$, that
$\log\lambda_{X,j}(\psi)-\log\lambda_{X,k}(\psi)\le K$ for all $j,k\in\mathsf I_X$ with
$\lambda_{X,j}(\psi)\ne0$ and $\lambda_{X,k}(\psi)\ne0$, and that $-\log\lambda_{Y,j}(\psi)\le L$ for
every $j\in\mathsf I_Y$ with $\lambda_{Y,j}(\psi)\ne0$. Let $J=\operatorname{Re}J_\psi(X,Y)$,
$D_X=|\mathsf I_X|$, $D=|\mathsf I_Y|$, $t_0=t_*(K,L,J,D_X,D)$, $\Delta=\Delta_*(K,L,J,D_X,D)$,
$\delta=\delta(K,t_0,\Delta,D)$ and $c=c(K,t_0,\Delta,D)$. Then $\operatorname{Im}J_\psi(X,Y)=0$,
and if $J\ne0$, then for every $n\in\mathbb N$ and every positive semidefinite matrix $\sigma$ on
$\mathsf I_n$ with $\operatorname{Re}\operatorname{Tr}\sigma\le1$ for which
$\mathsf T_X(\sigma,\mathrm S_X(\psi)-\delta)$ and $\mathsf T_Y(\sigma,\mathrm S_Y(\psi)-\delta)$ hold, the
overlap $\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle$ is a real number and
$0\le\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle\le e^{-cn}$.
\end{theorem}
% Lean: R0096 (B0042/Verify.lean), Statements.ModularCommutatorDefeatsSmoothing (B0042/Statements/Main.lean), overlap_le_of_modular_commutator (B0042/Commutator.lean), thm_commutator (P0009Flow/Theorems.lean)

For every $\psi$ and all $X,Y\subseteq\Lambda$, $\operatorname{Tr}(PM)=\langle\psi,M\psi\rangle$ for every matrix
$M$ on $\mathsf I$, and cyclicity of the trace gives
$J_\psi(X,Y)=-i(\langle\psi,L_YL_X\psi\rangle-\langle\psi,L_XL_Y\psi\rangle)=i\langle\psi,[L_X,L_Y]\psi\rangle$.
Since $L_X$ and $L_Y$ are Hermitian, $\langle\psi,L_XL_Y\psi\rangle$ is the complex conjugate of
$\langle\psi,L_YL_X\psi\rangle$, so $J_\psi(X,Y)$ is a real number. Moreover $J_\psi(Y,X)=-J_\psi(X,Y)$, and
$J_\psi(X,Y)=0$ if $X$ and $Y$ are disjoint, since $L_X$ and $L_Y$ then act on disjoint sets of parties and
commute.
% Lean: modularCommutator_eq, modularCommutator_im (B0042/Commutator.lean), rem_gcomm, cor_antisym, cor_disjoint, tensorOne_mul_tensorOne_apply (P0009Flow/Theorems.lean)

\Cref{thm:commutator} does not assert the hypothesis $\mathrm S_Y(\psi_{t_0})\le\mathrm S_Y(\psi)-\Delta$ of
\cref{thm:flow}; its proof establishes a drop of the Shannon entropy of the Born probabilities of
$\psi_{t_0}$ in the eigenbasis of $\rho_Y(\psi)$ (\cref{lem:gdrop}) and applies the measured form
\cref{lem:gmeasured}, of which \cref{thm:flow} is the case of the eigenbasis of $\rho_Y(\psi_{t_0})$.

\subsection{Spectral calculus along a cut}

In this subsection $V$, $T_1$, $T_2$ are finite sets and $e\colon T_1\times T_2\to V$ is a bijection.

\begin{lemma}[Schmidt decomposition, flows and the centred moment bound]\label{lem:ggrowth}
Let $b=(b_j)_{j\in T_1}$ be an orthonormal basis of $\mathbb C^{T_1}$, $\varphi,\varphi',\psi\in\mathbb C^V$,
$z\in\mathbb C$, $t,t'\in\mathbb R$, $n\in\mathbb N$ and $\sigma$ a matrix on $V^n$, and let $\lambda_k$, $c_k$,
$\psi_k$, $\Phi_z$, $\Psi_t$ be as in \cref{def:gcut}(d).
\begin{enumerate}[label=(\alph*)]
\item $\varphi(e(u,v))=\sum_jb_j(u)\varphi^{e,b}_j(v)$ for all $u,v$; if $\varphi(e(u,v))=\sum_kb_k(u)f_k(v)$ for
all $u,v$ and some $f_k\in\mathbb C^{T_2}$, then $\varphi^{e,b}_j=f_j$; the coefficient vectors are linear in
$\varphi$, and $\sum_j\langle\varphi^{e,b}_j,\varphi'^{e,b}_j\rangle=\langle\varphi,\varphi'\rangle$. For every
$v_0\in T_2$, $\varphi(e(u,v))=\sum_j\|\varphi^{e,b}_j\|\,b_j(u)\,\widehat{\varphi^{e,b}_j}^{\,v_0}(v)$, and every
$\widehat c^{\,v_0}$ is a unit vector.
\item The family $(b_{e,k}(\psi))_k$ is an orthonormal basis, and $\langle\psi_k,\psi_l\rangle$ is
$\lambda_k$ for $k=l$ and $0$ otherwise. Hence $\lambda_k=\|\psi_k\|^2\ge0$, $\psi_k=0$ if $\lambda_k=0$, and if
$\langle\psi,\psi\rangle=1$, then $\sum_k\lambda_k=1$ and $\lambda_k\le1$.
\item Let $\mathcal I$ be a finite set, $c\in\mathbb C^{\mathcal I}$, $b'_j\in\mathbb C^{T_1}$ and
$w_j\in\mathbb C^{T_2}$ with $\varphi(e(u,v))=\sum_jc_jb'_j(u)w_j(v)$. Then
$\varphi^{\otimes n}(e^n(u,v))=\sum_{J\in\mathcal I^n}\prod_kc_{J_k}\prod_kb'_{J_k}(u_k)\prod_kw_{J_k}(v_k)$; the
products of orthonormal $b'_j$ are orthonormal, the products of unit vectors $w_j$ are unit vectors,
$\sum_{J}|\prod_kc_{J_k}|^q=(\sum_j|c_j|^q)^n$ for real $q$, and $\|\varphi^{\otimes n}\|^2=\|\varphi\|^{2n}$.
\item If $\langle\psi,\psi\rangle=1$ and $\lambda_{e,\cdot}(\psi)$ has log-ratios at most $K$, then
$|c_k|\le K$ whenever $\lambda_k\ne0$, $\sum_k\lambda_kc_k=0$ and $\sum_k\lambda_kc_k^2\le K^2/2$.
\item The coefficient vectors of $\Phi_z$ in the eigenbasis are $e^{zc_k}\psi_k$; $\Phi_0=\Psi_0=\psi$,
$z\mapsto\Phi_z(x)$ is entire for every $x\in V$, $\Phi_{it}=e^{it\mathrm S_e(\psi)}\Psi_t$ and
$\|\Phi_z\|^2=\sum_k\lambda_ke^{2\operatorname{Re}z\,c_k}$. If $\langle\psi,\psi\rangle=1$, then $\|\Phi_{it}\|=1$,
and if moreover $\lambda_{e,\cdot}(\psi)$ has log-ratios at most $K$, then
$\|\Phi_{it}-\Phi_{it'}\|^2\le K^2(t-t')^2$ and $\|\Phi_{it}-\psi\|^2\le K^2t^2/2$.
\item $F_\sigma$ is entire and $F_\sigma(0)=\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle$. If
$\langle\psi,\psi\rangle=1$ and $\lambda_{e,\cdot}(\psi)$ has log-ratios at most $K$, then
$\sum_k\lambda_ke^{2xc_k}\le e^{2Kx}$ for $x\ge0$ and $\sum_k\lambda_ke^{2xc_k}\le e^{2K^2x^2}$ for real $x$
with $2|x|K\le1$. If $\sigma$ is positive semidefinite with $\operatorname{Re}\operatorname{Tr}\sigma\le1$ and
$\sum_k\lambda_ke^{2\operatorname{Re}z\,c_k}\le e^{2a}$ for some real $a$, then
$|F_\sigma(z)|\le\sqrt{\operatorname{Re}F_\sigma(0)}\,e^{na}$.
\end{enumerate}
\end{lemma}
% Lean: eq_sum_coef, coef_eq_of_expansion, sum_dotProduct_coef, sum_sqNorm_coef, coef_sub, coef_smul, eq_sum_coef_normalized, normalized_unit, isONB_eigv, coef_eigv_orth, eig_eq_sqNorm, eig_nonneg, coef_eigv_eq_zero, sum_eig, eig_le_one, abs_centeredLogEig_le, sum_eig_centeredLogEig, sum_eig_centeredLogEig_sq, tpow_decomp, prod_orthonormal, prod_unit, sum_norm_prod_rpow, sqNorm_tpow (B0042/Basic.lean), coef_complexModularFlow, complexModularFlow_zero, complexModularFlow_differentiable, complexModularFlow_I, modularFlow_zero, sqNorm_complexModularFlow, sqNorm_complexModularFlow_I_sub, sqNorm_complexModularFlow_I_sub_self, sqNorm_complexModularFlow_I, sum_eig_exp_le_lin, sum_eig_exp_le_quad (B0042/ComplexModularFlow.lean), overlap_differentiable, overlap_zero, norm_overlap_le (B0042/Bounds.lean), lem_ggrowth (P0009Flow/Theorems.lean)

\begin{proof}
(a) By the definition and the second orthonormality condition,
\[
\sum_jb_j(u)\varphi^{e,b}_j(v)=\sum_{u'}\Bigl(\sum_jb_j(u)\overline{b_j(u')}\Bigr)\varphi(e(u',v))=\varphi(e(u,v));
\]
given the other expansion, $\varphi^{e,b}_j=\sum_k\langle b_j,b_k\rangle f_k=f_j$ by the first. Linearity is clear,
expanding $\varphi'$ in $\langle\varphi,\varphi'\rangle$ gives the sum of the inner products, and
$\|c\|\,\widehat c^{\,v_0}=c$ with $\|\widehat c^{\,v_0}\|=1$ in both cases of the definition.
(b) The second condition says that the square matrix $U$ with columns $b_k$ satisfies $UU^*=I$, which
follows from $U^*U=I$. With $M=\Gamma_e(\psi)$,
$\langle\psi_k,\psi_l\rangle=\langle b_l,MM^*b_k\rangle=\lambda_k\langle b_l,b_k\rangle$, and by (a)
$\sum_k\lambda_k=\|\psi\|^2$. (c) A product over $k\in[n]$ of sums over $\mathcal I$ is the sum over
$J\in\mathcal I^n$ of the products; the same rule gives
$\langle\prod_kf_k,\prod_kg_k\rangle=\prod_k\langle f_k,g_k\rangle$, the sum of powers and the norm of
$\varphi^{\otimes n}$. (d) Since $\sum_l\lambda_l=1$ and $\sum_l\lambda_l\log\lambda_l=-\mathrm S_e(\psi)$,
$c_k=\sum_l\lambda_l(\log\lambda_k-\log\lambda_l)$, and for $\lambda_k\ne0$ each term with $\lambda_l\ne0$ has
$|\log\lambda_k-\log\lambda_l|\le K$; so $|c_k|\le K$ and $\sum_k\lambda_kc_k=0$. For $\lambda_k\ne0$,
$K^2\ge\sum_l\lambda_l(c_k-c_l)^2=c_k^2+\sum_l\lambda_lc_l^2$; multiplying by $\lambda_k$ and summing gives
$2\sum_k\lambda_kc_k^2\le K^2$. (e) The first claim is the uniqueness in (a); $\Phi_0$ and $\Psi_0$ are the
expansion of $\psi$; $\Phi_z(x)$ is a finite combination of the $e^{zc_k}$;
$itc_k=it\mathrm S_e(\psi)+it\log\lambda_k$; and by (a), (b), $\|\Phi_z\|^2=\sum_k|e^{zc_k}|^2\lambda_k$, which is
$1$ for $z=it$. The $k$-th coefficient vector of $\Phi_{it}-\Phi_{it'}$ is
$e^{it'c_k}(e^{i(t-t')c_k}-1)\psi_k$, $|e^{ix}-1|\le|x|$ for real $x$, and $\psi_k=0$ if $\lambda_k=0$; with (d)
this gives $\|\Phi_{it}-\Phi_{it'}\|^2\le\sum_k\lambda_kc_k^2(t-t')^2\le K^2(t-t')^2$, and likewise
$\|\Phi_{it}-\psi\|^2\le t^2\sum_k\lambda_kc_k^2\le K^2t^2/2$. (f) Each entry of $\Phi_z^{\otimes n}$ is a finite
product of entire functions, and $\Phi_0=\psi$. For $\lambda_k\ne0$, $c_k\le K$ by (d), which gives the first
sum. For $|u|\le1$, $e^u\le1+u+u^2$, since $|\sum_{m\ge2}u^m/m!|\le u^2(e-2)$; with $u=2xc_k$ and (b), (d),
$\sum_k\lambda_ke^{2xc_k}\le1+2K^2x^2\le e^{2K^2x^2}$. Finally, by \eqref{eq:cs},
$|F_\sigma(z)|\le\sqrt{\operatorname{Re}F_\sigma(0)}\sqrt{\operatorname{Re}\langle\Phi_z^{\otimes n},\sigma\Phi_z^{\otimes n}\rangle}$,
and $\operatorname{Re}\langle\Phi_z^{\otimes n},\sigma\Phi_z^{\otimes n}\rangle\le\operatorname{Re}\operatorname{Tr}\sigma\,\|\Phi_z^{\otimes n}\|^2\le\|\Phi_z\|^{2n}\le e^{2na}$
by (c), (e), since $\sigma\le(\operatorname{Re}\operatorname{Tr}\sigma)I$.
\end{proof}

\subsection{An entropy inequality of Rényi type}

\begin{lemma}\label{lem:grenyi}
Let $T$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item For real $w$, $e^w\le1+we^w$. For real $L\ge0$, $L^2\le e^{4L/5}$.
\item If $0\le p\le1$ and $0\le a\le\frac15$, then $p^{1-a}\le p+a(\eta(p)+a)$.
\item If $p\in\mathbb R^T$ has $p_j\ge0$ and $\sum_jp_j=1$, and $0<s\le\frac18$, then
$\sum_jp_j^{1/(1+2s)}\le1+\frac{2s}{1+2s}\bigl(H(p)+\frac{2s}{1+2s}|T|\bigr)$ and
$\log N_s\bigl((\sqrt{p_j})_j\bigr)\le s\bigl(H(p)+2s|T|\bigr)$.
\item If $y,y'\in\mathbb R^T$ have nonnegative entries and $0<s\le\frac18$, then
$N_s(y)\le N_s(y')+|T|^s\bigl(\sum_j(y_j-y'_j)^2\bigr)^{1/2}$.
\item If $0\le y_j\le1$ for all $j$, $\sum_jy_j^2=1$ and $s>0$, then $N_s(y)\ge1$.
\item If $N\ge1$ and $\varepsilon\ge0$, then $\log(N+\varepsilon)\le\log N+\varepsilon$.
\end{enumerate}
\end{lemma}
% Lean: exp_le_one_add_mul_exp, sq_le_exp, rpow_le_renyi_term, rpow_sum_le_renyi, log_lpNorm_sqrt_le, lpNorm_le_add, one_le_lpNorm, log_add_le (B0042/Renyi.lean)

\begin{proof}
(a) $1-w\le e^{-w}$; multiply by $e^w$. With $u=\frac25L-1$, $1+u\le e^u$ gives
$\frac25L\le e^{-1}e^{2L/5}$, so $L\le\frac5{2e}e^{2L/5}\le e^{2L/5}$ as $e>\frac52$; square.
(b) For $p=0$ the left side is $0$ since $1-a>0$. Let $p>0$ and $L=-\log p\ge0$, so
$p^{1-a}=pe^{aL}$ and $\eta(p)=Lp$. Apply $e^{aL}\le1+aLe^{aL}$, which is (a) with $w=aL$, first with
multiplier $p$ and then with multiplier $Lp$: $p^{1-a}\le p+aLp^{1-a}$ and $Lp^{1-a}\le Lp+aL^2p^{1-a}$. As $1-a\ge\frac45$, (a) gives
$L^2p^{1-a}=L^2e^{-(1-a)L}\le e^{4L/5}e^{-4L/5}=1$. Hence $p^{1-a}\le p+a(Lp+a)$.
(c) Put $a=\frac{2s}{1+2s}$, so $\frac1{1+2s}=1-a$ and $a\le\frac15$. Sum (b) over $j$, using
$\sum_jp_j=1$. Next $N_s((\sqrt{p_j})_j)=\Sigma^{(1+2s)/2}$ with $\Sigma=\sum_jp_j^{1/(1+2s)}$; some
$p_j>0$, so $\Sigma>0$, and $\log\Sigma\le\Sigma-1\le a(H(p)+a|T|)$. Since $\frac{1+2s}2a=s$ and
$a\le2s$, $\log N_s\le s(H(p)+a|T|)\le s(H(p)+2s|T|)$.
(d) Put $\pi=\frac2{1+2s}\ge1$. Since $y_j\le y'_j+|y_j-y'_j|$ and $N_s$ is nondecreasing in each
entry, Minkowski's inequality for the exponent $\pi$ gives
$N_s(y)\le N_s(y')+N_s(|x|)$ with $x=y-y'$. Hölder's inequality with the exponents $1+2s$ and
$\frac{1+2s}{2s}$ applied to $|x_j|^\pi$ and $1$ gives
$\sum_j|x_j|^\pi\le(\sum_jx_j^2)^{1/(1+2s)}|T|^{2s/(1+2s)}$, that is, $N_s(|x|)\le|T|^s\|x\|$.
(e) $\frac2{1+2s}\le2$ and $0\le y_j\le1$ give $y_j^{2/(1+2s)}\ge y_j^2$, so the sum is at least $1$.
(f) $\log(N+\varepsilon)-\log N=\log(1+\varepsilon/N)\le\varepsilon/N\le\varepsilon$.
\end{proof}

\begin{lemma}[properties of the constants]\label{lem:gconstants}
Let $K,t_0,\Delta\in\mathbb R$ and $D\in\mathbb N$, and write $s,\tau,\gamma,\delta,r$ for the
constants of \cref{def:gconst} at $(K,t_0,\Delta,D)$.
\begin{enumerate}[label=(\alph*)]
\item $s\le\frac18$, $\tau\le\frac1{4\pi}$, $\tau\le\frac{s\Delta}{4KD^s}$ and
$\gamma=5\cdot\frac{s\Delta}4\cdot\tau\,e^{-4\pi|t_0|}$. If $\Delta>0$ and $D>0$, then $s>0$; if $D>0$,
then $8Ds\le\Delta$.
\item If $K>0$, $t_0\ne0$, $\Delta>0$ and $D>0$, then $\tau>0$, $\gamma>0$, $r>0$ and
$\delta\le\frac\Delta4$.
\item If $K>0$, then $rK^2\le\frac\gamma4$ and $2rK\le1$.
\item For real $L$, $J$ and $D_X,D_Y\in\mathbb N$: if $K>0$, $J\ne0$ and $LD_X+\frac{1+\log D_Y}2>0$,
then $\theta(K,L,J,D_X,D_Y)>0$.
\end{enumerate}
\end{lemma}
% Lean: sExp_le, tau_le_pi, tau_le_lip, gamma_eq, sExp_pos, sExp_mul_le, tau_pos, gamma_pos, radius_pos, gap_le_quarter, radius_mul_sq, radius_mul_le (B0042/Renyi.lean), theta_pos (B0042/Commutator.lean)

\begin{proof}
(a) The first three are the definitions of the minima, and the formula for $\gamma$ is a
rearrangement. For $D>0$, $s\le\Delta/(8D)$, and $s$ is a minimum of two positive numbers if also
$\Delta>0$. (b) $\tau$ is a minimum of $|t_0|/2>0$, $\frac1{4\pi}>0$ and $s\Delta/(4KD^s)>0$, so
$\tau>0$ and $\gamma>0$, and then $r$ is a minimum of positive numbers. Since $s\le\frac18$,
$\tau\le\frac1{4\pi}\le\frac1{12}$ and $e^{-4\pi|t_0|}\le1$, $\delta=\frac\gamma2\le\frac58\cdot\frac18\cdot\frac1{12}\Delta\le\frac\Delta4$.
(c) $r\le\gamma/(4K^2)$ and $r\le1/(2K)$. (d) $\theta$ is a minimum of three positive numbers.
\end{proof}

\begin{lemma}[the drop persists on an interval]\label{lem:ginterval}
Let $V,T_1,\dots,T_4$ be finite sets, $e\colon T_1\times T_2\to V$ and $e_Y\colon T_3\times T_4\to V$
bijections, $\psi\in\mathbb C^V$ with $\langle\psi,\psi\rangle=1$, and $K,t_0,\Delta\in\mathbb R$ with
$K>0$ such that $\lambda_{e,\cdot}(\psi)$ has log-ratios at most $K$. Let $b$ be an orthonormal basis
of $\mathbb C^{T_3}$, $h\in\mathbb R$, $\Delta>0$, and suppose that
$H(p^{e_Y,b}(\Psi_{t_0}))\le h-\Delta$, where $\Psi$ is the flow of $\psi$ along $e$. Let $D=|T_3|$,
$s=s(\Delta,D)$ and $t\in\mathbb R$ with $|t-t_0|\le\tau(K,t_0,\Delta,D)$. Then
\[
\log N_s\Bigl(\bigl(\sqrt{p^{e_Y,b}(\Phi_{it})_j}\bigr)_j\Bigr)\le s\Bigl(h-\frac\Delta2\Bigr),
\]
where $\Phi$ is the complex flow of $\psi$ along $e$.
\end{lemma}
% Lean: log_lpNorm_interval, bornProb_complexModularFlow_I, sum_bornProb_complexModularFlow, one_le_lpNorm_complexModularFlow (B0042/Renyi.lean), card_pos_of_unit (B0042/Basic.lean), lem_ginterval (P0009Flow/Theorems.lean)

\begin{proof}
Since $\psi\ne0$, $V$ and hence $T_3$ are nonempty, so $D>0$; by \cref{lem:gconstants}(a), $s>0$,
$s\le\frac18$ and $8Ds\le\Delta$. For real $u$ write $y(u)=(\sqrt{p^{e_Y,b}(\Phi_{iu})_j})_j$. By
\cref{lem:ggrowth}(e) and the linearity of the coefficient vectors, $p^{e_Y,b}(\Phi_{iu})=p^{e_Y,b}(\Psi_u)$,
since $|e^{iu\mathrm S_e(\psi)}|=1$. By \cref{lem:ggrowth}(a),(e),
$\sum_jp^{e_Y,b}(\Phi_{iu})_j=\|\Phi_{iu}\|^2=1$, so $N_s(y(u))\ge1$ by \cref{lem:grenyi}(e).

By \cref{lem:grenyi}(c) and the hypothesis,
$\log N_s(y(t_0))\le s(h-\Delta+2sD)\le s(h-\Delta+\frac\Delta4)$.

By the reverse triangle inequality and linearity,
$|y(t)_j-y(t_0)_j|\le\|(\Phi_{it}-\Phi_{it_0})^{e_Y,b}_j\|$, so by \cref{lem:ggrowth}(a),(e), $(\sum_j(y(t)_j-y(t_0)_j)^2)^{1/2}\le\|\Phi_{it}-\Phi_{it_0}\|\le K|t-t_0|$.

By \cref{lem:grenyi}(d), $N_s(y(t))\le N_s(y(t_0))+D^sK|t-t_0|$, and
$D^sK|t-t_0|\le D^sK\tau\le\frac{s\Delta}4$ by \cref{lem:gconstants}(a). By \cref{lem:grenyi}(f) with
$N=N_s(y(t_0))\ge1$,
$\log N_s(y(t))\le\log N_s(y(t_0))+\frac{s\Delta}4\le s(h-\Delta+\frac\Delta4)+\frac{s\Delta}4=s(h-\frac\Delta2)$.
\end{proof}

\subsection{The overlap function on two lines}

\begin{lemma}[the line $\operatorname{Re}z=\frac14$]\label{lem:gquarter}
Let $V,T_1,T_2$ be finite sets, $e\colon T_1\times T_2\to V$ a bijection, $\psi\in\mathbb C^V$ with
$\langle\psi,\psi\rangle=1$, $n\in\mathbb N$, $\sigma$ a positive semidefinite matrix on $V^n$ with
$\operatorname{Re}\operatorname{Tr}\sigma\le1$, and $\delta\in\mathbb R$ with
\[
\operatorname{Re}\operatorname{Tr}\bigl(M_{e^n}(\sigma)M_{e^n}(\sigma)\bigr)\le e^{-n(\mathrm S_e(\psi)-\delta)}.
\]
Then $|F_\sigma(\frac14+iy)|\le\sqrt{\operatorname{Re}F_\sigma(0)}\,e^{n\delta/4}$ for every $y\in\mathbb R$.
\end{lemma}
% Lean: norm_overlap_quarter (B0042/Bounds.lean), lem_gquarter (P0009Flow/Theorems.lean)

\begin{proof}
Let $z=\frac14+iy$, write $\lambda_k$, $c_k$, $b_k$, $\psi_k$ as in \cref{def:gcut}(d), fix
$v_0\in T_2$ (the set $V$ is nonempty since $\psi\ne0$) and let $w_k=\widehat{\psi_k}^{\,v_0}$, a unit
vector. Since $\|\psi_k\|=\sqrt{\lambda_k}$ (\cref{lem:ggrowth}(b)) and $\|\psi_k\|w_k=\psi_k$,
$\Phi_z(e(u,v))=\sum_ka_kb_k(u)w_k(v)$ with $a_k=e^{zc_k}\sqrt{\lambda_k}$. By \cref{lem:ggrowth}(c),
$\Phi_z^{\otimes n}$ has the corresponding expansion along $e^n$ with orthonormal products of the
$b_k$, unit products of the $w_k$, and coefficients $a_J=\prod_ka_{J_k}$. \Cref{lem:holder} with
$s=\frac14$, $x=\psi^{\otimes n}$ and \cref{lem:ggrowth}(f) give
\[
|F_\sigma(z)|\le\sqrt{\operatorname{Re}F_\sigma(0)}\,\bigl(\operatorname{Re}\operatorname{Tr}(M_{e^n}(\sigma)M_{e^n}(\sigma))\bigr)^{1/4}\Bigl(\sum_J|a_J|^{4/3}\Bigr)^{3/4}.
\]
Now $|a_k|=e^{c_k/4}\lambda_k^{1/2}$, so $|a_k|^{4/3}=e^{(\log\lambda_k+\mathrm S_e(\psi))/3}\lambda_k^{2/3}=\lambda_ke^{\mathrm S_e(\psi)/3}$
if $\lambda_k>0$, and both sides vanish if $\lambda_k=0$. By \cref{lem:ggrowth}(c),(b),
$\sum_J|a_J|^{4/3}=(e^{\mathrm S_e(\psi)/3}\sum_k\lambda_k)^n=e^{n\mathrm S_e(\psi)/3}$, whose
$\frac34$-th power is $e^{n\mathrm S_e(\psi)/4}$. The purity is $\ge0$, as the squared Hilbert--Schmidt norm of the positive semidefinite matrix
$M_{e^n}(\sigma)$ (\cref{sec:psd}), so its $\frac14$-th power is at most $e^{-n(\mathrm S_e(\psi)-\delta)/4}$, and the
product of the last two factors is $e^{n\delta/4}$.
\end{proof}

\begin{lemma}[a segment of the imaginary axis]\label{lem:gaxis}
Let $V,T_1,\dots,T_4$, $e$, $e_Y$, $\psi$ with $\langle\psi,\psi\rangle=1$ be as in
\cref{lem:ginterval}, and let $K,t_0,\Delta,h,\delta\in\mathbb R$ with $K>0$ such that
$\lambda_{e,\cdot}(\psi)$ has log-ratios at most $K$, $b$ an orthonormal basis of $\mathbb C^{T_3}$,
$\Delta>0$ and $H(p^{e_Y,b}(\Psi_{t_0}))\le h-\Delta$. Let $n\in\mathbb N$ and $\sigma$ a positive
semidefinite matrix on $V^n$ with $\operatorname{Re}\operatorname{Tr}\sigma\le1$ and
$\operatorname{Re}\operatorname{Tr}(M_{e_Y^n}(\sigma)M_{e_Y^n}(\sigma))\le e^{-n(h-\delta)}$, and let
$\delta\le\frac\Delta4$. Let $D=|T_3|$, $s=s(\Delta,D)$ and $t\in\mathbb R$ with
$|t-t_0|\le\tau(K,t_0,\Delta,D)$. Then
\[
|F_\sigma(it)|\le\sqrt{\operatorname{Re}F_\sigma(0)}\,e^{-n\,s\Delta/4}.
\]
\end{lemma}
% Lean: norm_overlap_axis (B0042/Bounds.lean), lem_gaxis (P0009Flow/Theorems.lean)

\begin{proof}
As in the proof of \cref{lem:ginterval}, $D>0$, $0<s\le\frac18$, and $V$ is nonempty; fix $v_0\in T_4$.
By \cref{lem:ggrowth}(a) for the cut $e_Y$ and the basis $b$,
$\Phi_{it}(e_Y(u,v))=\sum_j\sqrt{p_j}\,b_j(u)\,w_j(v)$ with $p=p^{e_Y,b}(\Phi_{it})$ and the unit
vectors $w_j=\widehat{(\Phi_{it})^{e_Y,b}_j}^{\,v_0}$. By \cref{lem:ggrowth}(c) and \cref{lem:holder}
with $s\le\frac14$, $x=\psi^{\otimes n}$ and the cut $e_Y^n$,
\[
|F_\sigma(it)|\le\sqrt{\operatorname{Re}F_\sigma(0)}\,\bigl(\operatorname{Re}\operatorname{Tr}(M_{e_Y^n}(\sigma)M_{e_Y^n}(\sigma))\bigr)^{s}\,N_s\bigl((\sqrt{p_j})_j\bigr)^n,
\]
where the last factor is $(\sum_J\prod_k\sqrt{p_{J_k}}^{\,2/(1+2s)})^{(1+2s)/2}$ rewritten by
\cref{lem:ggrowth}(c). By \cref{lem:ginterval}, $N_s((\sqrt{p_j})_j)\le e^{s(h-\Delta/2)}$, and the
purity factor is at most $e^{-n(h-\delta)s}$. The product is at most
$e^{-ns(\Delta/2-\delta)}\le e^{-ns\Delta/4}$, since $\delta\le\frac\Delta4$ and $s>0$.
\end{proof}

\subsection{A Phragmén--Lindelöf estimate}

\begin{lemma}[a Phragmén--Lindelöf estimate]\label{lem:garg}
Let $n\in\mathbb N$ and $K,g,\delta,t_0,\tau,r,\gamma\in\mathbb R$ with $K>0$, $g>0$, $t_0\ne0$,
$\tau>0$, $\tau\le|t_0|/2$, $\tau\le\frac1{4\pi}$, $\gamma=5g\tau e^{-4\pi|t_0|}$, $0\le\delta$,
$\delta\le\gamma/2$, $r>0$, $r\le\tau/16$, $rK^2\le\gamma/4$ and $2rK\le1$. Let $f$ be entire with
\begin{enumerate}[label=(\roman*)]
\item $|f(z)|\le e^{nK\operatorname{Re}z}$ whenever $\operatorname{Re}z\ge0$,
\item $|f(z)|\le e^{nK^2(\operatorname{Re}z)^2}$ whenever $\operatorname{Re}z\le0$ and
$2|\operatorname{Re}z|K\le1$,
\item $|f(\frac14+iy)|\le e^{n\delta/4}$ for every $y\in\mathbb R$,
\item $|f(it)|\le e^{-ng}$ for every $t\in\mathbb R$ with $|t-t_0|\le\tau$.
\end{enumerate}
Then $|f(0)|\le e^{-n\gamma r/32}$.
\end{lemma}
% Lean: phragmen_lindelof_bound, private phragmen_lindelof_bound_of_neg, re_shiftedExp, im_shiftedExp, im_shiftedExp_ge, shiftedExp_differentiable, mobius_differentiableAt, moebius_poles, arg_mobius_right, arg_mobius_left_out, arg_mobius_circle, strip_bound, private strip_max, disc_bound (B0042/Analytic.lean), lem_gpl (P0009Flow/Theorems.lean)

\begin{proof}
First let $t_0>0$: the entire function $f^\dagger(z)=\overline{f(\overline z)}$ has
$|f^\dagger(z)|=|f(\overline z)|$ and satisfies (i)--(iv) with $-t_0$ in place of $t_0$, since
$\overline{\frac14+iy}=\frac14-iy$ and $\overline{it}=-it$; and $|f^\dagger(0)|=|f(0)|$. So we may assume $t_0<0$.

Let $E=e^{-4\pi|t_0|}\le1$, $A_0=e^{4\pi(-t_0-\tau)}$, $\omega=e^{2\pi\tau}$,
$\theta_0=\pi\gamma r/(32g)=\frac5{32}\pi\tau Er$, $s_1=A_0\omega$, $s_2=A_0\omega^3$ and
$\nu=\theta_0A_0(\omega-1)$. Then $\gamma>0$, $A_0\ge1$ as $-t_0\ge2\tau$, $\omega\ge1+2\pi\tau>1$, so
$s_1<s_2$, $\theta_0>0$, $\nu>0$, and $\theta_0\le\frac14$ because $\pi\tau\le\frac14$ and $r\le\tau/16\le1$; moreover
$g\theta_0/\pi=\gamma r/32$, $A_0\omega^4=e^{4\pi(-t_0+\tau)}$, $EA_0\omega^3=\omega$ and
$(s_2-s_1)\nu=\theta_0A_0^2\omega(\omega-1)^2(\omega+1)$. Let $\zeta(z)=e^{4\pi iz}$, $w(z)=\zeta(z)+i\nu$ and
$Q(z)=(w(z)-s_2)/(w(z)-s_1)$. By \cref{lem:mobius}(b),(c),
$\operatorname{Im}\zeta(x+iy)=e^{-4\pi y}\sin(4\pi x)$, $\zeta(it)=e^{-4\pi t}$ and
$\zeta(\frac14+iy)=-e^{-4\pi y}$.

We first bound $f$ on the strip $0\le\operatorname{Re}z\le\frac14$. There $\operatorname{Im}\zeta(z)\ge0$, so
$\operatorname{Im}w(z)\ge\nu>0$; by \cref{lem:mobius}(e), $Q$ is complex differentiable at $z$ and
$\operatorname{Im}Q(z)>0$, so $\operatorname{Log}$ is complex differentiable at $Q(z)$. On the line
$\operatorname{Re}z=\frac14$, $w=-a+i\nu$ with $a>0$, the number
$D_0=(a+s_1)(a+s_2)+\nu^2\ge A_0^2\omega^4$ is positive, and \cref{lem:mobius}(g) gives
$\arg Q\le(s_2-s_1)\nu/D_0\le\theta_0$, because $\omega^4-\omega(\omega-1)^2(\omega+1)=\omega(\omega^2+\omega-1)>0$. On
the line $\operatorname{Re}z=0$ with $|t-t_0|>\tau$, $w(it)=a+i\nu$ with $a=e^{-4\pi t}$, and either $a\le A_0$
(if $t>t_0+\tau$) or $a\ge A_0\omega^4$ (if $t<t_0-\tau$); in both cases
$(a-s_1)(a-s_2)\ge A_0^2(\omega-1)(\omega^3-1)>0$, and \cref{lem:mobius}(g) with
$\omega(\omega+1)\le\omega^2+\omega+1$ gives $\arg Q(it)\le\theta_0$. Let
$W(z)=f(z)\exp\bigl(n(-\delta z-i\frac g\pi\operatorname{Log}Q(z))\bigr)$, so that
$|W(z)|=|f(z)|\exp(n(-\delta\operatorname{Re}z+\frac g\pi\arg Q(z)))$. On the closed strip $W$ is complex
differentiable and, by (i) and $\arg\le\pi$, bounded by $e^{nK/4+ng}$. On $\operatorname{Re}z=0$,
$|W(it)|\le e^{-ng}e^{ng}=1$ if $|t-t_0|\le\tau$, by (iv), and $|W(it)|\le e^{ng\theta_0/\pi}$ otherwise, by (i);
on $\operatorname{Re}z=\frac14$, $|W|\le e^{ng\theta_0/\pi}$ by (iii). \Cref{lem:pl} gives
$|W|\le e^{ng\theta_0/\pi}$ on the strip, that is,
\begin{equation}\label{eq:gstrip}
|f(z)|\le\exp\Bigl(n\Bigl(\delta\operatorname{Re}z-\frac g\pi\arg Q(z)+\frac{\gamma r}{32}\Bigr)\Bigr)\qquad\Bigl(0\le\operatorname{Re}z\le\frac14\Bigr).
\end{equation}

Next let $|z|=r$, $z=x+iy$ with $x\ge0$. Put $\varrho=4\pi r\le\frac1{16}$. Then
$e^{-4\pi y}\ge1-\varrho\ge\frac{15}{16}$, and $\sin u\ge u-u^3/6\ge u(1-\varrho^2/6)$ for $0\le u\le\varrho$, so
$\operatorname{Im}w(z)\ge\operatorname{Im}\zeta(z)\ge\frac{15}{16}\cdot\frac{1535}{1536}\,4\pi x\ge2\pi x$. Since
$|e^u-1|\le2|u|$ for $|u|\le1$, $|\zeta(z)-1|\le8\pi r$, so $|w(z)-s|\le(s-1)+8\pi r+\nu$ for $s\ge1$. As
$8\pi r\le\frac{\pi\tau}2\le\frac{\omega-1}4\le\frac{s_1-1}4$ and $\nu\le\frac14A_0(\omega-1)\le\frac{s_1-1}4$, the
two moduli are at most $\frac32(s_1-1)$ and $\frac32(s_2-1)$, with product at most $\frac94s_1s_2$, and
\cref{lem:mobius}(f) gives
\[
\arg Q(z)\ge\frac{(s_2-s_1)\,2\pi x}{\frac94A_0^2\omega^4}=\frac{8\pi}9\,x\,\frac{\omega^2-1}{A_0\omega^3}\ge\frac{16\pi^2}9\,\tau Ex,
\]
the last step by $EA_0\omega^3=\omega$ and $\omega^2-1\ge2\pi\tau\omega$. As $\pi>3$, $\frac g\pi\arg Q(z)\ge5g\tau Ex=\gamma x$,
and \eqref{eq:gstrip} gives $|f(z)|\le\exp(n(-(\gamma-\delta)x+\frac{\gamma r}{32}))$.

If $|z|=r$ and $x=\operatorname{Re}z\le0$, then $2|x|K\le2rK\le1$, and (ii)
gives $|f(z)|\le e^{nK^2x^2}$.

Finally let $d_0=\gamma-\delta$, $C=K^2$ and $\varepsilon_0=\gamma r/32$; then
$Cr\le\frac\gamma4\le\frac{d_0}2$. Put $a_1=\frac{d_0+Cr}2$, $a_2=\frac{d_0-Cr}{4r}\ge0$ and
$V(z)=f(z)\exp(n(a_1z+a_2(r^2+z^2)-\varepsilon_0))$, an entire function. On $|z|=r$,
$\operatorname{Re}(r^2+z^2)=2x^2$, so $|V(z)|\le1$ means $|f(z)|\le e^{n(-a_1x-2a_2x^2+\varepsilon_0)}$. For $x\ge0$
this follows from the bound for $x\ge0$ above, since $d_0-a_1=2ra_2$ and $a_2x(r-x)\ge0$; for $x<0$ from the bound for $x\le0$,
since $(C+2a_2)r=a_1$ gives $-a_1x-2a_2x^2-Cx^2=(C+2a_2)(-x)(r+x)\ge0$. The maximum modulus principle on
$|z|<r$ gives $|V(0)|\le1$, that is, $|f(0)|\le e^{-n(a_2r^2-\varepsilon_0)}$, and
$a_2r^2=\frac{(d_0-Cr)r}4\ge\frac{\gamma r}{16}$ because $d_0-Cr\ge\gamma-\frac\gamma2-\frac\gamma4$. Hence
$|f(0)|\le e^{-n\gamma r/32}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:flow}}{the flow theorem}}

\begin{lemma}[the measured form]\label{lem:gmeasured}
Let $V,T_1,\dots,T_4$ be finite sets, $e\colon T_1\times T_2\to V$ and $e_Y\colon T_3\times T_4\to V$
bijections, $\psi\in\mathbb C^V$ with $\langle\psi,\psi\rangle=1$, and $K,t_0,\Delta,h\in\mathbb R$ with
$K>0$ such that $\lambda_{e,\cdot}(\psi)$ has log-ratios at most $K$. Let $b$ be an orthonormal basis
of $\mathbb C^{T_3}$, and suppose that $\Delta>0$, $t_0\ne0$ and
$H(p^{e_Y,b}(\Psi_{t_0}))\le h-\Delta$, where $\Psi$ is the flow of $\psi$ along $e$. Let
$D=|T_3|$, $\delta=\delta(K,t_0,\Delta,D)$ and $c=c(K,t_0,\Delta,D)$. Then for every $n\in\mathbb N$
and every positive semidefinite matrix $\sigma$ on $V^n$ with $\operatorname{Re}\operatorname{Tr}\sigma\le1$
for which
\[
\operatorname{Re}\operatorname{Tr}\bigl(M_{e^n}(\sigma)M_{e^n}(\sigma)\bigr)\le e^{-n(\mathrm S_e(\psi)-\delta)}
\quad\text{and}\quad
\operatorname{Re}\operatorname{Tr}\bigl(M_{e_Y^n}(\sigma)M_{e_Y^n}(\sigma)\bigr)\le e^{-n(h-\delta)}
\]
hold, the overlap $\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle$ is a real number and
$0\le\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle\le e^{-cn}$.
\end{lemma}
% Lean: overlap_decay (B0042/Main.lean), lem_gmeasured (P0009Flow/Theorems.lean)

\begin{proof}
Let $O=\langle\psi^{\otimes n},\sigma\psi^{\otimes n}\rangle$, a real number $\ge0$ since $\sigma$ is positive
semidefinite; if $O=0$ there is nothing more to prove, so let $O>0$. As in the proof of
\cref{lem:ginterval}, $D>0$. Write $s,\tau,\gamma,r$ for the constants at $(K,t_0,\Delta,D)$; by
\cref{lem:gconstants}, $s>0$, $\tau>0$, $r>0$ and $\delta\le\frac\Delta4$. Let $g=s\Delta/4>0$ and
$f(z)=O^{-1/2}F_\sigma(z)$, an entire function with $f(0)=\sqrt O$ by \cref{lem:ggrowth}(f). We check
the hypotheses of \cref{lem:garg}. The conditions on the constants are \cref{def:gconst} and \cref{lem:gconstants}: $\tau\le|t_0|/2$
and $\tau\le\frac1{4\pi}$, $\gamma=5g\tau e^{-4\pi|t_0|}$, $0\le\delta=\gamma/2$, $r\le\tau/16$,
$rK^2\le\gamma/4$ and $2rK\le1$. Conditions (i) and (ii) follow from the
three bounds of \cref{lem:ggrowth}(f), with $a=K\operatorname{Re}z$ and $a=K^2(\operatorname{Re}z)^2$. Condition (iii) is \cref{lem:gquarter} and (iv)
is \cref{lem:gaxis}, both divided by $\sqrt O$. \Cref{lem:garg} gives
$\sqrt O\le e^{-n\gamma r/32}$, so $O\le e^{-n\gamma r/16}=e^{-cn}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:flow}]
First $t_0\ne0$: for $t_0=0$, $\psi_{t_0}=\psi$ by \cref{lem:ggrowth}(e), and the hypothesis would read
$\mathrm S_Y(\psi)\le\mathrm S_Y(\psi)-\Delta$ with $\Delta>0$. Let $\varphi=\psi_{t_0}$ and
$b=(b_{Y,k}(\varphi))_k$, an orthonormal basis by \cref{lem:ggrowth}(b), which also gives
$p^{e_Y,b}(\varphi)_k=\lambda_{Y,k}(\varphi)$; so $H(p^{e_Y,b}(\varphi))=\mathrm S_Y(\varphi)\le\mathrm S_Y(\psi)-\Delta$.
Apply \cref{lem:gmeasured} with $e=e_X$, $e_Y$, this $b$, $h=\mathrm S_Y(\psi)$ and $D=|\mathsf I_Y|$. Its two
purity hypotheses hold because $\sigma_Q=M_{e_Q^n}(\sigma)$ and, in the second alternative of
$\mathsf T_Q(\sigma,R)$, \eqref{eq:purity} gives
$\operatorname{Re}\operatorname{Tr}(\sigma_Q\sigma_Q)\le e^{-nR}\operatorname{Re}\operatorname{Tr}\sigma_Q\le e^{-nR}$,
as $\sigma_Q$ is positive semidefinite with the trace of $\sigma$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:commutator}}{the commutator theorem}}

\begin{lemma}[entropy inequalities]\label{lem:ggibbs}
Let $T$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item If $p\ge0$ and $q>0$, then $\eta(p)\le-p\log q+q-p$.
\item If $p,\nu\in\mathbb R^T$ have nonnegative entries with $\sum_jp_j=\sum_j\nu_j=1$, and
$P=\sum_{j:\nu_j=0}p_j$, then
$H(p)\le\sum_j(-\log\nu_j)p_j+P(1+\log|T|)+\eta(P)$.
\item If $0\le P\le\varepsilon\le e^{-1}$, then $\eta(P)\le\eta(\varepsilon)$.
\item If $0<v\le\frac12$, then $\eta(v^2/2)\le\sqrt{v^3}$.
\end{enumerate}
\end{lemma}
% Lean: negMulLog_le_gibbs, gibbs_null, negMulLog_mono, negMulLog_half_sq_le (B0042/Commutator.lean)

\begin{proof}
(a) For $p=0$ the claim is $0\le q$. For $p>0$, $\log(q/p)\le q/p-1$; multiply by $p$.
(b) $T$ is nonempty since $\sum_j\nu_j=1$. For $\nu_j>0$, (a) gives
$\eta(p_j)\le-p_j\log\nu_j+\nu_j-p_j$; summed over these $j$ the terms $\nu_j-p_j$ give
$1-(1-P)=P$, and the terms with $\nu_j=0$ of $\sum_j(-\log\nu_j)p_j$ vanish since $\log0=0$. If
$P=0$, then $p_j=0$ whenever $\nu_j=0$. If $P>0$, (a) with $q=P/|T|$ gives
$\sum_{j:\nu_j=0}\eta(p_j)\le-P\log(P/|T|)+\frac{|\{j:\nu_j=0\}|}{|T|}P-P\le\eta(P)+P\log|T|$. Add the two parts.
(c) If $\varepsilon=0$ or $P=0$ the claim is clear, as $\eta(\varepsilon)\ge0$ for $0\le\varepsilon\le1$.
Otherwise $P=\varepsilon u$ with $0<u\le1$, $\eta(\varepsilon u)=u\eta(\varepsilon)+\varepsilon\eta(u)$
and $\eta(u)\le1-u$; and $\varepsilon\le\eta(\varepsilon)$ since $\log\varepsilon\le-1$. So
$\eta(P)\le u\eta(\varepsilon)+(1-u)\eta(\varepsilon)$.
(d) Write $v=y^2$ with $0<y\le2^{-1/2}<0.7072$. Then $\eta(v^2/2)=\frac{y^4}2(\log2-4\log y)$ and
$\sqrt{v^3}=y^3$, so the claim is $\frac y2\log2+2y(-\log y)\le1$. Here $\log2<0.6931471808$ and
$y(-\log y)\le e^{-1}<0.3679$, since $\log u\le u/e$ for $u>0$ (apply it to $u=1/y$). So the left side
is less than $0.7072\cdot0.6932/2+2\cdot0.3679<1$.
\end{proof}

In the rest of this subsection $\Lambda$, $d_i$ and $\psi\in\mathbb C^{\mathsf I}$ are as in
\cref{def:given}; for $Q\subseteq\Lambda$ the coefficient vectors $\varphi^{Q}_j$ of $\varphi\in\mathbb C^{\mathsf I}$
are taken along $e_Q$ in the eigenbasis $(b_{Q,j}(\psi))_j$, and $\lambda_{Q,j}=\lambda_{Q,j}(\psi)$.
For $X\subseteq\Lambda$, the Schmidt components are
$\chi_k=b_{X,k}(\psi)\otimes_{e_X}\psi^{X}_k$ (\cref{sec:setting}), and $c_k=c_{e_X,k}(\psi)$.

\begin{lemma}[logarithms of marginals]\label{lem:glog}
Let $Q,X,Y\subseteq\Lambda$ and $\varphi,\varphi'\in\mathbb C^{\mathsf I}$.
\begin{enumerate}[label=(\alph*)]
\item $(L_Q\varphi)(x)=\sum_u\log\rho_Q(\psi)(x_Q,u)\,\varphi(u\sqcup x_{\bar Q})$, and
$(L_Q\varphi)^Q_j=\log\lambda_{Q,j}\,\varphi^Q_j$ for every $j$.
\item $\langle\varphi,L_Q\varphi'\rangle=\langle L_Q\varphi,\varphi'\rangle$, and
$\langle\varphi,L_Q\varphi\rangle=\sum_j\log\lambda_{Q,j}\|\varphi^Q_j\|^2$, a real number.
\item If $L\ge0$ and $|\log\lambda_{Q,j}|\le L$ for every $j$, then
$|\langle\varphi,L_Q\varphi'\rangle|\le L\|\varphi\|\|\varphi'\|$.
\item If $\langle\psi,\psi\rangle=1$ and $-\log\lambda_{Q,j}\le L$ for every $j$ with
$\lambda_{Q,j}\ne0$, then $L\ge0$ and $|\log\lambda_{Q,j}|\le L$ for every $j$.
\item $\Phi^{e_X}_z(\psi)=\sum_ke^{zc_k}\chi_k$, $\sum_k\chi_k=\psi$, $\|\chi_k\|^2=\lambda_{X,k}$,
$\chi_k=0$ if $\lambda_{X,k}=0$, and $L_X\psi=\sum_k\log\lambda_{X,k}\,\chi_k$.
\item $J_\psi(X,Y)=-i\sum_{k,l}(c_l-c_k)\langle\chi_k,L_Y\chi_l\rangle$.
\end{enumerate}
\end{lemma}
% Lean: tensorOne_mulVec, coef_logReduced, dotProduct_logReduced_comm, dotProduct_logReduced_self, norm_dotProduct_logReduced_le, log_abs_le_of_bound, complexModularFlow_eq_sum, sum_schmidt, sqNorm_schmidt, schmidt_eq_zero, logReduced_eq_sum, modularCommutator_eq_sum (B0042/Commutator.lean)

\begin{proof}
(a) The first formula is the definition of $A\otimes1$. With it and the definition of
$\log\rho_Q(\psi)$, $(L_Q\varphi)(e_Q(u,v))=\sum_jb_{Q,j}(u)\bigl(\log\lambda_{Q,j}\varphi^Q_j(v)\bigr)$, and
the uniqueness in \cref{lem:ggrowth}(a) gives the second. (b) By \cref{lem:ggrowth}(a) and (a),
$\langle\varphi,L_Q\varphi'\rangle=\sum_j\log\lambda_{Q,j}\langle\varphi^Q_j,\varphi'^Q_j\rangle$, and the
same expression equals $\langle L_Q\varphi,\varphi'\rangle$ since $\log\lambda_{Q,j}$ is real. (c) By
the same expansion, the triangle inequality and the Cauchy--Schwarz inequality, first in each term
and then for the sum over $j$, $|\langle\varphi,L_Q\varphi'\rangle|\le L\sum_j\|\varphi^Q_j\|\|\varphi'^Q_j\|\le L\|\varphi\|\|\varphi'\|$,
using \cref{lem:ggrowth}(a). (d) By \cref{lem:ggrowth}(b), $\sum_j\lambda_{Q,j}=1$ and
$\lambda_{Q,j}\le1$; some $\lambda_{Q,j}\ne0$, so $L\ge-\log\lambda_{Q,j}\ge0$. For
$\lambda_{Q,j}\ne0$, $0\le-\log\lambda_{Q,j}\le L$, and for $\lambda_{Q,j}=0$, $\log\lambda_{Q,j}=0$.
(e) The first formula is \cref{def:gcut}(d), the second its case $z=0$, the third and fourth are
\cref{lem:ggrowth}(b), and the last follows from (a). (f) By \cref{sec:given-results} and (b),
$J_\psi(X,Y)=-i(\langle\psi,L_YL_X\psi\rangle-\langle L_X\psi,L_Y\psi\rangle)$. Expanding $\psi$ and
$L_X\psi$ by (e) gives $-i\sum_{k,l}(\log\lambda_{X,l}-\log\lambda_{X,k})\langle\chi_k,L_Y\chi_l\rangle$,
and $\log\lambda_{X,l}-\log\lambda_{X,k}=c_l-c_k$.
\end{proof}

\begin{lemma}[the cross entropy along the flow]\label{lem:gcross}
Let $X,Y\subseteq\Lambda$, $\langle\psi,\psi\rangle=1$, and $K,L\in\mathbb R$ such that
$\lambda_{X,\cdot}$ has log-ratios at most $K$, $L\ge0$ and $|\log\lambda_{Y,j}|\le L$ for every $j$. Let
$t\in\mathbb R$ with $K|t|\le1$, and let $p=p^{e_Y,b}(\Phi^{e_X}_{it}(\psi))$ with
$b=(b_{Y,j}(\psi))_j$. Then
\[
\sum_j(-\log\lambda_{Y,j})\,p_j\le\mathrm S_Y(\psi)+t\operatorname{Re}J_\psi(X,Y)+K^2t^2\,L\,|\mathsf I_X| .
\]
\end{lemma}
% Lean: cross_entropy_le (B0042/Commutator.lean), lem_gcross (P0009Flow/Theorems.lean)

\begin{proof}
Let $\Phi=\Phi^{e_X}_{it}(\psi)$. By \cref{lem:glog}(b) the left side is
$-\operatorname{Re}\langle\Phi,L_Y\Phi\rangle$. By \cref{lem:glog}(e),
$\langle\Phi,L_Y\Phi\rangle=\sum_{k,l}e^{it(c_l-c_k)}G_{kl}$ with $G_{kl}=\langle\chi_k,L_Y\chi_l\rangle$.
Write $e^{iu}=1+iu+R(u)$; for real $|u|\le1$, $|R(u)|\le u^2(e-2)\le u^2$ by the power series. The terms of order $0$ give $\sum_{k,l}G_{kl}=\langle\psi,L_Y\psi\rangle=\sum_j\lambda_{Y,j}\log\lambda_{Y,j}=-\mathrm S_Y(\psi)$
by \cref{lem:glog}(e),(b) and \cref{lem:ggrowth}(b). The terms of order $1$ give
$it\sum_{k,l}(c_l-c_k)G_{kl}=it\cdot iJ_\psi(X,Y)=-tJ_\psi(X,Y)$ by \cref{lem:glog}(f). In the
remainder, $G_{kl}=0$ if $\lambda_{X,k}=0$ or $\lambda_{X,l}=0$; otherwise
$|t(c_l-c_k)|=|t||\log\lambda_{X,l}-\log\lambda_{X,k}|\le K|t|\le1$, so $|R|\le K^2t^2$, and
$|G_{kl}|\le L\sqrt{\lambda_{X,k}\lambda_{X,l}}$ by \cref{lem:glog}(c),(e). Since
$\sum_{k,l}\sqrt{\lambda_{X,k}\lambda_{X,l}}=(\sum_k\sqrt{\lambda_{X,k}})^2\le|\mathsf I_X|\sum_k\lambda_{X,k}=|\mathsf I_X|$
by the Cauchy--Schwarz inequality, the remainder has modulus at most $K^2t^2L|\mathsf I_X|$. Taking
real parts gives the claim.
\end{proof}

\begin{lemma}[the mass on the kernel]\label{lem:gnull}
Let $X,Y\subseteq\Lambda$, $\langle\psi,\psi\rangle=1$, $\lambda_{X,\cdot}$ with log-ratios at most
$K$, $t\in\mathbb R$, and $p$ as in \cref{lem:gcross}. Then $\sum_{j:\lambda_{Y,j}=0}p_j\le K^2t^2/2$.
\end{lemma}
% Lean: null_mass_le (B0042/Commutator.lean), lem_gnull (P0009Flow/Theorems.lean)

\begin{proof}
If $\lambda_{Y,j}=0$, then $\psi^Y_j=0$ by \cref{lem:ggrowth}(b), so the $j$-th coefficient vector
of $\Phi^{e_X}_{it}(\psi)$ is that of $\Phi^{e_X}_{it}(\psi)-\psi$. By \cref{lem:ggrowth}(a),(e) the sum is at most $\|\Phi^{e_X}_{it}(\psi)-\psi\|^2\le K^2t^2/2$.
\end{proof}

\begin{lemma}[a commutator gives a measured drop]\label{lem:gdrop}
Let $X,Y\subseteq\Lambda$, $\langle\psi,\psi\rangle=1$, and $K,L\in\mathbb R$ with $K>0$ such that
$\lambda_{X,\cdot}$ has log-ratios at most $K$ and $-\log\lambda_{Y,j}\le L$ for every $j$ with
$\lambda_{Y,j}\ne0$. Let $J=\operatorname{Re}J_\psi(X,Y)\ne0$, $D_X=|\mathsf I_X|$, $D_Y=|\mathsf I_Y|$,
$t_0=t_*(K,L,J,D_X,D_Y)$ and $\Delta=\Delta_*(K,L,J,D_X,D_Y)$. Then $t_0\ne0$, $\Delta>0$, and
$H(p^{e_Y,b}(\psi_{t_0}))\le\mathrm S_Y(\psi)-\Delta$ for the eigenbasis $b=(b_{Y,j}(\psi))_j$.
\end{lemma}
% Lean: entropy_drop_of_commutator (B0042/Commutator.lean), lem_gdrop (P0009Flow/Theorems.lean)

\begin{proof}
By \cref{lem:glog}(d), $L\ge0$ and $|\log\lambda_{Y,j}|\le L$ for all $j$. Since $\psi\ne0$,
$D_Y\ge1$, so $\log D_Y\ge0$ and $A:=LD_X+\frac{1+\log D_Y}2>0$. Let $\theta=\theta(K,L,J,D_X,D_Y)$,
so $\theta>0$ by \cref{lem:gconstants}(d), $\theta\le|J|/(4K^2A)$, $\theta\le J^2/(16K^3)$ and
$\theta\le1/(2K)$. Then $|t_0|=\theta$, so $t_0\ne0$, $\Delta=\theta|J|/2>0$, $t_0J=-\theta|J|$,
$K\theta\le\frac12$ and $K|t_0|\le1$.

Let $p=p^{e_Y,b}(\Phi^{e_X}_{it_0}(\psi))$; by \cref{lem:ggrowth}(e), as in the proof of
\cref{lem:ginterval}, $p=p^{e_Y,b}(\psi_{t_0})$, and $\sum_jp_j=1$. \Cref{lem:ggibbs}(b) with
$\nu_j=\lambda_{Y,j}$ (\cref{lem:ggrowth}(b)) gives
$H(p)\le\sum_j(-\log\lambda_{Y,j})p_j+P(1+\log D_Y)+\eta(P)$ with $P=\sum_{j:\lambda_{Y,j}=0}p_j\ge0$. By
\cref{lem:gcross}, the first term is at most $\mathrm S_Y(\psi)-\theta|J|+K^2\theta^2LD_X$. By
\cref{lem:gnull}, $P\le(K\theta)^2/2\le\frac18\le e^{-1}$, using $e<2.7182818286$. Hence
$\eta(P)\le\eta((K\theta)^2/2)\le\sqrt{(K\theta)^3}$ by \cref{lem:ggibbs}(c),(d), and
$(K\theta)^3\le\theta^2J^2/16$ from $\theta\le J^2/(16K^3)$, so $\eta(P)\le\theta|J|/4$. Moreover
$K^2\theta^2LD_X+\frac{(K\theta)^2}2(1+\log D_Y)=K^2\theta^2A\le\theta|J|/4$ from
$\theta\le|J|/(4K^2A)$. Adding up, $H(p)\le\mathrm S_Y(\psi)-\theta|J|+\frac{\theta|J|}4+\frac{\theta|J|}4=\mathrm S_Y(\psi)-\Delta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:commutator}]
$\operatorname{Im}J_\psi(X,Y)=0$ by \cref{sec:given-results}. Let $J\ne0$. \Cref{lem:gdrop} gives $t_0\ne0$,
$\Delta>0$ and $H(p^{e_Y,b}(\psi_{t_0}))\le\mathrm S_Y(\psi)-\Delta$ for the eigenbasis $b$ of
$\rho_Y(\psi)$, an orthonormal basis by \cref{lem:ggrowth}(b). Apply \cref{lem:gmeasured} with
$e=e_X$, $e_Y$, this $b$ and $h=\mathrm S_Y(\psi)$; the purity hypotheses hold as in the proof of
\cref{thm:flow}.
\end{proof}

\section{Open questions}\label{sec:open}

Since the condition of \cref{thm:cond} is monotone in $r$, the set of real numbers $r$ for which there
is $c>0$ such that for every $n\in\mathbb N$ every $\sigma$, $\tau$, $\tau'$ as in \cref{thm:cond} with
$e^{-nr}$ in place of $e^{-nR'}$ in both hypotheses satisfy
$0\le\langle\Omega_n,\sigma\Omega_n\rangle\le e^{-cn}$ contains $[R',\infty)$. What is its infimum?
% Lean: cor_cond_rate_mono (P0009Chain/Theorems.lean)

For a fixed vector, \cref{thm:flow} gives one direction in the test form: if the flow of $\rho_X$ lowers
the entropy of the marginal on $Y$ at some time, the tests on $X$ and $Y$ force an exponentially small
overlap.
% Lean: cor_flow, exists_pos_forall_log_sub_log_le (P0009Flow/Theorems.lean)
If neither the flow of $\rho_X$ lowers the entropy of the marginal on $Y$ nor the flow of
$\rho_Y$ that of the marginal on $X$ at any time, does asymptotic simultaneous smoothing of the
marginals on $X$ and on $Y$ hold for that vector?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@inproceedings{drescher2013a,
  author       = {Drescher, Lukas and Fawzi, Omar},
  title        = {On simultaneous min-entropy smoothing},
  booktitle    = {Proceedings of the 2013 IEEE International Symposium on Information Theory (ISIT)},
  publisher    = {IEEE},
  date         = {2013-07},
  pages        = {161--165},
  doi          = {10.1109/ISIT.2013.6620208},
  eprint       = {1312.7642v1},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@thesis{drescher2013b,
  author       = {Drescher, Lukas},
  title        = {Simultaneous min-entropy smoothing on multiparty systems},
  type         = {Semester project thesis},
  institution  = {Institute for Theoretical Physics, ETH Zurich},
  date         = {2013-07-07},
  url          = {https://perso.ens-lyon.fr/omar.fawzi/docs/LukasReport.pdf},
  urldate      = {2026-12-21},
}

@thesis{dutil2011,
  author       = {Dutil, Nicolas},
  title        = {Multiparty quantum protocols for assisted entanglement distillation},
  type         = {phdthesis},
  institution  = {McGill University},
  date         = {2011},
  eprint       = {1105.4657v1},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@online{collins2026,
  author       = {Collins, Beno{\^\i}t},
  title        = {The Failure of Simultaneous Quantum Typicality},
  date         = {2026-09-22},
  eprint       = {2609.25726v1},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{higuchi2000,
  author       = {Higuchi, A. and Sudbery, A.},
  title        = {How entangled can two couples get?},
  journaltitle = {Physics Letters A},
  volume       = {273},
  number       = {4},
  date         = {2000},
  pages        = {213--217},
  doi          = {10.1016/S0375-9601(00)00480-1},
  eprint       = {quant-ph/0005013v2},
  eprinttype   = {arxiv},
}

@article{sen2021,
  author       = {Sen, Pranab},
  title        = {Unions, intersections and a one-shot quantum joint typicality lemma},
  journaltitle = {S{\=a}dhan{\=a}},
  volume       = {46},
  date         = {2021},
  eid          = {57},
  doi          = {10.1007/s12046-020-01555-3},
  eprint       = {1806.07278v3},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{colomer2024,
  author       = {Colomer, Pau and Winter, Andreas},
  title        = {Decoupling by local random unitaries without simultaneous smoothing, and applications to multi-user quantum information tasks},
  journaltitle = {Communications in Mathematical Physics},
  volume       = {405},
  number       = {12},
  date         = {2024},
  eid          = {281},
  doi          = {10.1007/s00220-024-05156-7},
  eprint       = {2304.12114v3},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{cheng2025,
  author       = {Cheng, Hao-Chung and Gao, Li and Berta, Mario},
  title        = {Quantum Broadcast Channel Simulation via Multipartite Convex Splitting},
  journaltitle = {Communications in Mathematical Physics},
  volume       = {406},
  number       = {2},
  date         = {2025},
  eid          = {36},
  doi          = {10.1007/s00220-024-05191-4},
  eprint       = {2304.12056v2},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@online{notzel2012,
  author       = {N{\"o}tzel, Janis},
  title        = {A solution to two party typicality using representation theory of the symmetric group},
  date         = {2015-11-25},
  eprint       = {1209.5094v2},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{tomamichel2009,
  author       = {Tomamichel, Marco and Colbeck, Roger and Renner, Renato},
  title        = {A Fully Quantum Asymptotic Equipartition Property},
  journaltitle = {IEEE Transactions on Information Theory},
  volume       = {55},
  number       = {12},
  date         = {2009},
  pages        = {5840--5847},
  doi          = {10.1109/TIT.2009.2032797},
  eprint       = {0811.1221v3},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{tomamichel2010,
  author       = {Tomamichel, Marco and Colbeck, Roger and Renner, Renato},
  title        = {Duality Between Smooth Min- and Max-Entropies},
  journaltitle = {IEEE Transactions on Information Theory},
  volume       = {56},
  number       = {9},
  date         = {2010},
  pages        = {4674--4681},
  doi          = {10.1109/TIT.2010.2054130},
  eprint       = {0907.5238v2},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@book{tomamichel2016,
  author       = {Tomamichel, Marco},
  title        = {Quantum Information Processing with Finite Resources},
  subtitle     = {Mathematical Foundations},
  series       = {SpringerBriefs in Mathematical Physics},
  publisher    = {Springer},
  date         = {2016},
  doi          = {10.1007/978-3-319-21891-5},
  eprint       = {1504.00233v3},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@online{Peng2026,
  author    = {Peng, Xuyang},
  title     = {Nonpolyhedrality of the quantum entropy cone},
  date      = {2026-12-14},
  eprint    = {2612.02058v1},
  eprinttype = {Hexagon},
  url       = {https://hexagonmath.org/2612.02058v1},
}

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0031 at commit 68fc04ba, batch B0036 at commit 4ef6da62, batch B0042 at commit e94eebe0, batch B0048 at commit 1f34b691, batch B0085 at commit 02101c93 and batch B0098 at commit 47d3b06e},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{regula2026,
  author       = {Regula, Bartosz and Lami, Ludovico and Datta, Nilanjana},
  title        = {Tight Relations and Equivalences Between Smooth Relative Entropies},
  journaltitle = {IEEE Transactions on Information Theory},
  volume       = {72},
  number       = {5},
  date         = {2026},
  pages        = {3051--3073},
  doi          = {10.1109/TIT.2026.3661711},
  eprint       = {2501.12447v5},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{cheng2024,
  author       = {Cheng, Newton and Lancien, C{\'e}cilia and Penington, Geoff and Walter, Michael and Witteveen, Freek},
  title        = {Random Tensor Networks with Non-trivial Links},
  journaltitle = {Annales Henri Poincar{\'e}},
  volume       = {25},
  number       = {4},
  date         = {2024},
  pages        = {2107--2212},
  doi          = {10.1007/s00023-023-01358-2},
  eprint       = {2206.10482v2},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

@article{dattaRenner2009,
  author       = {Datta, Nilanjana and Renner, Renato},
  title        = {Smooth Entropies and the Quantum Information Spectrum},
  journaltitle = {IEEE Transactions on Information Theory},
  date         = {2009-06},
  volume       = {55},
  number       = {6},
  pages        = {2807--2815},
  doi          = {10.1109/TIT.2009.2018340},
  eprint       = {0801.0282v1},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph}
}

@article{datta2009,
  author       = {Datta, Nilanjana},
  title        = {Min- and Max-Relative Entropies and a New Entanglement Monotone},
  journaltitle = {IEEE Transactions on Information Theory},
  date         = {2009-06},
  volume       = {55},
  number       = {6},
  pages        = {2816--2826},
  doi          = {10.1109/TIT.2009.2018325},
  eprint       = {0803.2770v3},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph}
}

@online{barez2026cuts,
  author       = {Barez, Sayed},
  title        = {All Cuts at Once},
  subtitle     = {Asymptotic Partition Rank and Simultaneous Quantum Smoothing},
  date         = {2026-12-24},
  organization = {Hexagon},
  version      = {1},
  eprint       = {2612.06905v1},
  eprinttype   = {Hexagon},
  url          = {https://hexagonmath.org/2612.06905v1}
}

@article{kim2022,
  author       = {Kim, Isaac H. and Shi, Bowen and Kato, Kohtaro and Albert, Victor V.},
  title        = {Modular commutator in gapped quantum many-body systems},
  journaltitle = {Physical Review B},
  volume       = {106},
  number       = {7},
  date         = {2022},
  eid          = {075147},
  doi          = {10.1103/PhysRevB.106.075147},
  eprint       = {2110.10400v1},
  eprinttype   = {arxiv},
  eprintclass  = {quant-ph},
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations of a numbered statement and the files that contain them. The
pinned sources are the batches \texttt{B0031} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, \texttt{\crossbatch} at
commit \href{https://github.com/clareLab/math/tree/\crossrev}{\texttt{\StrLeft{\crossrev}{8}}},
\texttt{\flowbatch} at commit
\href{https://github.com/clareLab/math/tree/\flowrev}{\texttt{\StrLeft{\flowrev}{8}}},
\texttt{\condbatch} at commit
\href{https://github.com/clareLab/math/tree/\condrev}{\texttt{\StrLeft{\condrev}{8}}},
\texttt{\chainbatch} at commit
\href{https://github.com/clareLab/math/tree/\chainrev}{\texttt{\StrLeft{\chainrev}{8}}} and
\texttt{\lambatch} at commit \href{https://github.com/clareLab/math/tree/\lamrev}{\texttt{\StrLeft{\lamrev}{8}}}
of \cite{clarelab2026math}, and the Lake projects \texttt{papers/P0009/lean},
\texttt{papers/P0009/lean-crossing}, \texttt{papers/P0009/lean-flow},
\texttt{papers/P0009/lean-conditional}, \texttt{papers/P0009/lean-chain} and
\texttt{papers/P0009/lean-marginal} of \cite{li2026math}, which require these six batches in this
order, each project one batch at one commit and no other batch. A path such as
\path{B0098/Verify.lean} denotes the file \path{batches/B0098/B0098/Verify.lean} of the pinned batch
of that name, and the names in it are relative to the namespace \texttt{B0098}; the same holds for
the other batches. Some batches include internal versions of earlier developments. These versions can
differ in file organisation, declaration names and proofs. Each paper project uses the dependencies
of its own pinned batch: in a row that names a file of a project pinned to a batch $X$, a path that begins with the
name of another batch $Y$ denotes the version of that file which batch $X$ contains if $X$ contains a
version of $Y$, for instance
\path{B0031/Data.lean} denotes \path{batches/B0085/B0031/Data.lean} in a row of
\texttt{papers/P0009/lean-chain}. Every other path \path{Y/F.lean} denotes the file
\path{batches/Y/Y/F.lean} of the pinned batch $Y$. A path such as
\path{P0009Chain/Theorems.lean} denotes the file \path{papers/P0009/lean-chain/P0009Chain/Theorems.lean}
of \cite{li2026math}, and the names in it are relative to the namespace \texttt{P0009Chain}; in the
same way \path{P0009/}, \path{P0009Crossing/}, \path{P0009Flow/}, \path{P0009Conditional/} and
\path{P0009Marginal/} belong to the projects \texttt{papers/P0009/lean},
\texttt{papers/P0009/lean-crossing}, \texttt{papers/P0009/lean-flow},
\texttt{papers/P0009/lean-conditional} and \texttt{papers/P0009/lean-marginal}.

\input{leanmap}

\end{document}